\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=26mm,right=26mm,top=24mm,bottom=25mm,headheight=15pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx}
\usepackage{enumitem,microtype,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{14344A}
\definecolor{link}{HTML}{0D5965}
\definecolor{mid}{HTML}{425968}
\definecolor{light}{HTML}{A9BBC1}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 pdfdisplaydoctitle=true,bookmarksnumbered=true,
 pdftitle={Spectral heights and descent for the strong Fermat--Catalan conjecture},
 pdfsubject={Conditional results for perfect powers and twelve-full integers},
 pdfauthor={Hao Lu},
 pdfkeywords={Fermat--Catalan conjecture, spectral heights, arithmetic descent, Mordell curves}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\renewcommand{\arraystretch}{1.10}
\newcommand{\runningsection}{}
\renewcommand{\subsectionmark}[1]{}
\renewcommand{\sectionmark}[1]{%
  \ifdim\pagetotal>.62\textheight
    \markboth{\runningsection}{\runningsection}%
  \fi
  \xdef\runningsection{\thesection\noexpand\quad\unexpanded{#1}}%
  \markboth{\runningsection}{\runningsection}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hyp}[theorem]{Hypothesis}

\newtheorem{comp}[theorem]{Computation}
\theoremstyle{remark}

\newcommand{\PP}{\mathbf P}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\mathcal G}
\newcommand{\Prim}{\mathcal P}
\newcommand{\full}[2]{\mathcal F_{#1}(#2)}
\newcommand{\file}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\indic}{\mathbf 1}

\newcommand{\link}[2]{\href{#1}{#2}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\capline}[1]{\par\smallskip{\small\color{mid}\noindent #1\par}\smallskip}
\newcommand{\isogain}[1]{G^{\rm iso}_{#1}}
\title{Spectral heights and descent\\[3pt]for the strong Fermat--Catalan conjecture}
\author{Hao Lu}
\date{21 December 2026}
\makeatletter
\newcommand{\printtitle}{\@title}
\newcommand{\printauthor}{\@author}
\newcommand{\edition}{\@date}
\makeatother
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Spectral heights and descent}{title}
\noindent{\small\color{link}\textsc{Research manuscript}\hfill\hyperref[sec:records]{Verification files}\qquad\textcolor{ink}{\edition}}
\par\vspace{4pt}\hrule height .55pt
\vspace{14pt}
{\centering
{\LARGE\bfseries\color{ink}\printtitle\par}
\vspace{7pt}
{\large\color{mid}Conditional results for perfect powers and twelve-full integers\par}
\vspace{9pt}
{\large\color{ink}\printauthor\par}}
\vspace{13pt}
\begin{abstract}
Assuming a spectral height inequality on the projective line, we prove
by a computer-assisted descent that the only primitive solution of
$a^2+b^3=N$ with $a>0$, $bN\ne0$ and $v_p(|N|)\ge12$ for every
prime $p\mid N$ is $(a,b,N)=(3,-2,1)$. The hypothesis on $N$ allows
either sign and requires no common exponent. Two covers give separate
bounds for $|N|$ and for the largest term. The first bounds the
discriminants of the binary cubic forms in the descent and the second
bounds the lattice vectors to be tested. Assuming in addition Beal's
conjecture for positive bases and modular results at exponent seven,
we recover the ten triples of power values in the strong
Fermat--Catalan conjecture without invoking the complete classifications
for the seven small signatures treated separately. Lean verifies
selected reductions and conditional implications. The exhaustive
searches are separate computations.
\end{abstract}
\medskip
\begin{mainthm}[Strong Fermat--Catalan]\label{thm:strong}
Assume Hypothesis~\ref{hyp:g}, the Beal and modular inputs in
Section~\ref{sec:inputs}, and the finite checks for this theorem
in Appendix~\ref{sec:records}. As positive integers $x,y,z$ and
integers $i,j,k\ge2$ vary subject to $\gcd(x,y,z)=1$,
$1/i+1/j+1/k<1$ and $x^i+y^j=z^k$, the triples $(x^i,y^j,z^k)$
are exactly the following up to exchange of the summands.
The displayed exponents give one realization of each triple.
\end{mainthm}
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r@{${}={}$}l@{\qquad\quad}r@{${}={}$}l@{}}
\toprule
$1^7+2^3$&$3^2$ & $33^8+1549034^2$&$15613^3$\\
$2^5+7^2$&$3^4$ & $1414^3+2213459^2$&$65^7$\\
$7^3+13^2$&$2^9$ & $9262^3+15312283^2$&$113^7$\\
$2^7+17^3$&$71^2$ & $17^7+76271^3$&$21063928^2$\\
$3^5+11^4$&$122^2$ & $43^8+96222^3$&$30042907^2$\\
\bottomrule
\end{tabular}
\end{center}
\begin{mainthm}[Signed twelve-full values]\label{thm:tail}
Assume Hypothesis~\ref{hyp:g} and the finite checks for twelve-full
values in Sections~\ref{sec:covers}--\ref{sec:cubic}.
Let $a,b,N$ be integers with $a>0$, $bN\ne0$, $\gcd(b,N)=1$ and
$a^2+b^3=N$. If $v_p(|N|)\ge12$ for every prime $p$ dividing $N$,
then $(a,b,N)=(3,-2,1)$.
\end{mainthm}
\noindent
This includes negative integers and both units. For example,
$-2^{12}\cdot3^{17}$ satisfies the order condition and is not a
perfect power. Neither Beal's conjecture nor level lowering enters this proof.

\begin{mainthm}[Varying local orders]\label{thm:gen}
Assume Hypothesis~\ref{hyp:g} and the four-map computations
in Appendix~\ref{sec:general}. Let $R\ge1$ be an integer. Let $A,B,C$
be pairwise coprime positive integers with one the sum of the other
two. Suppose that, outside the primes dividing $6R$, their positive
orders are at least $i,j,k$, respectively, where the integers
$i,j,k\ge2$ satisfy $1/i+1/j+1/k<1$. Then
\[
                 \max(A,B,C)<2^{7713}R^{397}.
\]
\end{mainthm}
\par\vfill
\noindent\rule{.27\linewidth}{.4pt}\par
\vspace{2pt}
{\footnotesize
\par}
\clearpage
\pdfbookmark[0]{Contents}{toc}
\tableofcontents
\medskip
\noindent\textbf{How to read the proof.}
For Theorem~\ref{thm:tail}, begin with \eqref{eq:den} and
\eqref{eq:square}. The worked example in Section~\ref{sec:sharp}
explains the first entry of Table~\ref{tab:twelve}. Follow
Proposition~\ref{prop:represent}, Lemmas~\ref{lem:directions}
and~\ref{lem:farey}, and Computation~\ref{comp:crec} for the
descent. The estimates for the cube and the two reductions specific
to exponent eleven in Sections~\ref{sec:root} and~\ref{sec:early}
can be skipped. Sections~\ref{sec:geom}--\ref{sec:covers} justify
the local estimates. 

For Theorem~\ref{thm:strong}, start with the partition in
Section~\ref{sec:partition} and the assembly in Section~\ref{sec:assembly}.
Each row leads back to its own arithmetic argument. For
Theorem~\ref{thm:gen}, begin in Appendix~\ref{sec:general}, using
Sections~\ref{sec:geom}, \ref{sec:costs} and \ref{sec:degree9}
for the common estimates and the degree-nine map.
For denominators, Sections~\ref{sec:mt}--\ref{sec:orbits}
apply Theorem~\ref{thm:tail} directly. Sections~\ref{sec:mordell}--\ref{sec:primitive}
use separate comparisons.
Appendix~\ref{sec:records} describes the computations and Lean proofs.
\medskip

\noindent\textbf{Conventions.}
We write $\log$ for the natural logarithm. A bound of $h$ bits means a strict upper
bound of $2^h$. A finite decimal used as a bound denotes a rational
number. Throughout, the valuation of $p$ at a place over $p$ is one.
In a primitive additive relation each pair of terms is coprime.
We write $\Prim(A,B,C)$ when the three terms are
positive, pairwise coprime and one is the sum of the other two.
We write $\full{r}{n}$ for $n\ne0$ if each positive prime order of
$|n|$ is at least $r$. The condition is vacuous for $n=\pm1$.
\clearpage

\section{The arithmetic of the classification}\label{sec:intro}

Which height makes a descent effective? Consider the family
\[
 \begin{gathered}
  a^2+b^3=N,\qquad A=a^2,\quad B=|b|^3,\quad C=|N|,\\
  M=\max(A,B,C),\qquad H=\log M,\qquad\lambda=\log C .
 \end{gathered}
\]
The size of a list of binary cubics in our proof is controlled by
$C$. The number of vectors to test for a given cubic also depends
on $H$. To see the distinction, write $N=dm^2$ with $d$ signed
and squarefree. The polynomial
\[
                 X^3+3bX-2a
\]
has discriminant $-108N$. An integral substitution followed by
division gives a binary cubic of discriminant $-108d$. For
twelve-full $N$ any prime dividing $d$ occurs in $N$ to odd order
at least thirteen. Thus $|d|^{13}\le C$.

We obtain $H<179$ and $C<2^{222}$. Bounding $C$ by $e^{179}$
instead would enlarge the upper bound on $|d|$ by a factor of
$\exp((179-222\log2)/13)$, nearly seven. There is a further saving
if we retain the orders at two and three. Among the
$94\,863\,023$ twelve-full positive integers below $2^{222}$,
the separate bounds leave $4\,043\,640$. Both counts include $1$
and precede the choice of sign and of a cubic.

Two covers of the line with coordinate $j=b^3/N$ give the two
bounds. The first measures the denominator. If $H$ is large,
this comparison forces $|j|$ to be large, so $A$ and $B$ are close
relative to their size. A second cover measures $A$ in this range
and rules out large $H$. We then return to the first comparison
with the resulting upper bound on $H$ to bound $C$. At exponent
eleven a different second cover measures $B$. A rational root of
the cubic gives a factorization of $4N$ which makes it possible
to apply the comparison again on a smaller fibre.

The choice of what to bound changes with the arithmetic. At
exponent seven it is the largest coordinate of a primitive point
of a plane quartic that limits the search on a real arc. A bound
for a ratio of two terms is effective away from a flex. Near a
flex we use the other covariant and the bound for the largest term.
For $(2,5,6)$ a bound of $145$ bits on the sixth power suffices.
Factoring the difference of two squares then leaves two fifth-power
bases of fewer than $2^{15}$ possible positive values each. These
examples explain why we keep several inequalities from the spectral
comparison, even in cases where one can already bound $H$.

\subsection{Inputs and scope}\label{sec:inputs}

Our common input is Hypothesis~\ref{hyp:g}, with the local construction
in Section~\ref{sec:columns}. Proposition~\ref{prop:common} derives
it from \cite[Lemma~2.2 and Theorem~3.3]{H} and the period ring
facts specified there. We use this implication in one direction.
Throughout the paper finite verifications are part of the proof.
The dependencies of the three statements differ as follows.
\begin{itemize}
\item Theorem~\ref{thm:tail} needs the estimates for twelve-full
values and the corresponding cubic search. It does not require the
exclusion of rational roots at eleven, the other small exponents
or the extra comparison in Appendix~\ref{sec:four}.
\item Theorem~\ref{thm:strong} uses Theorem~\ref{thm:tail} and the
other branches of Section~\ref{sec:partition}. We assume the statement
of \cite[Theorem~1.1]{B} that for $i,j,k\ge3$ a positive solution
of $x^i+y^j=z^k$ has a prime divisor common to all three bases.
This includes unit bases. It concerns the specified exponents,
even if a value happens to be a square. Reference~\cite{O} gives
the corresponding external Lean sources.
Only for $(2,3,7)$ do we use modularity and level lowering in
the form of \cite[Theorem~3 and Proposition~5.1]{Sik}, the theory
of weight-two modular symbols, and the moduli interpretation and
equations of twists of $X(7)$ in \cite{PSS,Fisher}.
\item Theorem~\ref{thm:gen} uses the local and summation rules,
the degree-nine map and its nonrationality argument in
Section~\ref{sec:degree9}, and the estimates in
Appendix~\ref{sec:general}. It is independent of the modular
reduction and the search on the quartics.
\end{itemize}

We also use standard results on local fields, reduction of elliptic
curves, ideals, units and the geometry of numbers. We take the indicated statements in \cite{H,B} as hypotheses
and do not assess their proofs. Proposition~\ref{prop:common}
explains the specialization of \cite{H}.

For the large searches, the default check in the companion reads
saved records. At exponent eleven one must start from the initial
progressions to repeat the early exclusions. At seven a verifier
checks supplied certificates on real arcs. The Lean development
proves, among other steps, the containment in
Computation~\ref{comp:quint} and a conditional implication giving
the final classification. Appendix~\ref{sec:records} lists its
remaining hypotheses and describes how to reproduce the computations.

\subsection{Which signatures remain?}\label{sec:partition}

Call $i,j,k$ \emph{hyperbolic} when they satisfy the inequalities in
Theorem~\ref{thm:strong}. If one exponent is two, the other two are strictly larger. Order the other exponents as $p\le q$ and
keep track of which term is the sum. The condition is $1/p+1/q<1/2$.
Thus $p=3$ requires $q\ge7$, and $p=4$ requires $q\ge5$.
The following partition also specifies how the proof can be checked
one exponent at a time.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Other exponents & Arithmetic reduction & Section\\
\midrule
$3,\ q\ge12$ & Signed twelve-full values and binary cubics & \ref{sec:cubic}\\
$3,\ 11$ & The same cubics with a different order at the poles & \ref{sec:cubic}\\
$3,\ 8$ or $3,\ 10$ & Two coordinates in rings of degree at most three & \ref{sec:proj}\\
$3,\ 9$ & Two coordinates after a further cube extraction & \ref{sec:nine}\\
$4,\ 5$ or $5,\ 5$ & A rational descent and a quintic field & \ref{sec:fifth}--\ref{sec:quint}\\
$3,\ 7$ & Twists of a plane quartic and lattices near real arcs & \ref{sec:seven}--\ref{sec:arcs}\\
$p\ge4,\ q\ge6$ & Direct comparisons and differences of squares & \ref{sec:mixed}\\
\bottomrule
\end{tabularx}
\end{center}

For $p=3$ use $a^2+b^3=N$, with $a>0$, $bN\ne0$ and $(b,N)=1$.
If $q$ is odd take $N=c^q$ with $c$ signed. If $q$ is even
use $N=\pm c^q$, $c>0$. The signed parameter
$c_*=\sgn(N)|N|^{1/q}$ records both choices in the final table.
For $N<0$ we must have $b<0$, giving
$a^2+|N|=|b|^3$. These choices exhaust the three possible positions
of the largest term. For $(p,q)=(4,5)$ we need both $a^2+b^4=c^5$
and $a^2-b^4=z^5$ with $z$ signed. At $(5,5)$ we can move both
fifth powers to the same side of the square by changing signs.
The final conversion to triples of values is in
Section~\ref{sec:assembly}.

\subsection{Relation to existing work}

For the classical list and known signatures see \cite{RG}.
Hotta \cite{Hotta} announces the same classification using spectral
bounds, a trace sieve and existing classifications. The summation
over a complete fibre with six rational directions also occurs in
that work. For $a^2+b^3=N$, Pineda Montoya
\cite[Theorems~1.3 and~1.4]{PM3} gives conditional height bounds
for $n$-full values from $n=13$ onwards and a classification for
$N=z^n$ from $n=14$ onwards. Theorem~\ref{thm:tail} treats
twelve-full values with either sign. The comparison with
\cite{PM4} is particularly close in Lemmas~\ref{lem:six}
and~\ref{lem:four27}. The classification of sums fourth-full
outside two and three there would give both exclusions. We give
direct proofs of just the exclusions used here. For bounds on
squares with high multiplicities on the other two terms, see the
rational Kummer construction in \cite{Pham}.

An earlier manuscript from this project \cite{Earlier} used
individual classifications for small exponents and a trace sieve
for large prime exponents. We make no priority claim for the list.
Here the discriminant argument treats the entire range from
twelve onwards, without requiring a common divisor greater than one
for the positive prime orders.
The question for the remaining exponents is how far the arithmetic
can be organized by local orders and by the coordinates needed in
the descent.

For seven the modular curve is the one used by Poonen, Schaefer and
Stoll \cite{PSS}. We use a finite search from height inequalities on
its twists in place of a rank computation and a determination of all
rational points. For eight, nine, ten and the two fifth-power
signatures, the factorizations overlap with work on the individual
equations, including \cite{Br99,Br03,Br09,Brown,Dahmen,Poo}.
In particular the fourth-degree factors at nine come from a familiar
descent. The bounds on their two projected coordinates are what make
the search here possible. For eleven the argument uses the same cubic
as at seven but works directly on its discriminant. It requires no
residual representation at eleven and no list from \cite{Jaswal}.
For each of
\[
  (2,3,q)\quad(7\le q\le11),\qquad (2,4,5),\qquad (2,5,5)
\]
the corresponding argument uses no theorem giving the full solution
list for that signature.

Theorem~\ref{thm:gen} gives a separate application of the same choice
of local directions. Its estimate is deliberately uniform. The
smaller, directed bounds in the proof of the classification are
essential for the stated finite searches. A further illustration
comes from the denominator of $x$ on $y^2=x^3+D$. In
Section~\ref{sec:mt} the signed theorem is equivalent to an
exclusion for a family of such points. In
Sections~\ref{sec:mordell}--\ref{sec:minus2} two of the covers
used for different exponents are paired to give an explicit bound
with no restriction on the primes in $D$.

\section{From the spectral comparison to local columns}\label{sec:geom}

We use arithmetic tensor geometry at the level of its spectral height
inequality on the projective line \cite{ATG,H}. This section specifies
the precise specialization. The choices at different frequencies
matter even if the mark is constant. We describe the order of the
quantifiers before estimating a single local contribution.

Let $K\subset\C$ be finite Galois over $\Q$. At a finite place $v\mid p$
normalize $v(p)=1$ and put $n_v=[K_v:\Q_p]/[K:\Q]$. For a row vector
$X\in K^2\setminus\{0\}$, write
\[
 h_L([X])=\frac{1}{[K:\Q]}\sum_{\sigma:K\hookrightarrow\C}
     \log\|\sigma(X)L\|_2
      -\sum_p\sum_{v\mid p} n_v\min_i v(X_i)\log p.
\]
We use $L=1$ or the determinant-one metric with
$LL^{\mathsf t}=\frac2{\sqrt3}
\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)$.
The \emph{mark} is the point $P=[X]$ to which we apply the comparison.
We require $P\notin\PP^1(\Q)$. A \emph{flag} at $v$ specifies a
rational direction $[\alpha_v]$ and a local coordinate $y_v$.
Choose rows $\alpha_v,\beta_v$ forming a basis of $\Z^2$, so that
\[
       P=[\alpha_v+y_v\beta_v],\qquad v(y_v)\ge0 .
\]
The order $v(y_v)$ measures contact with the chosen direction.
A second order $v(\partial y_v)$, defined below, controls the next
layer. Assign the flag a weight $w_v\log p$, with $w_v\ge0$ of
finite support. The cost per unit of weight is the height
$S_v=h_L([\alpha_v])$ of the direction.

Let $m(z)$
be a step function with values $0,1,2$ on positive frequencies, given
by disjoint rational intervals in $[1,5]$. Write $d\mu=dz/z^2$ and
$R=\int m\,d\mu>0$.

\subsection{A single system of columns}\label{sec:columns}

For each $v$ choose once an embedding in $\C_p$. We take the period
ring facts of \cite[Section~2]{H} as given. In particular
\[
 \mathcal A=W(\mathcal O_{\C_p^\flat}),\quad
 \theta([b])=b^\sharp,\quad \mathcal F[b]=[b^p],\quad
 \xi=p-\pi,\quad \ker\theta=\xi\mathcal A
\]
where $\pi$ is a bracket over $p$. A bracket is a Teichm\"uller
representative of a compatible system of $p$-power roots. Brackets
are multiplicatively closed. Coordinatewise division shows that a
bracket of smaller or equal valuation divides a bracket of larger
valuation. Equal-valued nonzero brackets differ by a unit of
$\mathcal A$. Choose brackets $s_y$ for all integral $y$ in the
embedded field, $s_p=\pi$, $s_1=1$, and shift brackets $\rho_t$ of order
$t$ for all nonnegative rationals $t$, with $\rho_0=1$.
Use inverses for negative shifts. The section $y\mapsto s_y$ need have no additivity
or multiplicativity.

Put $\xi_k=\mathcal F^{-k}\xi$. The algebraic lift of $y$ in
$\mathcal A[1/p]/(\xi_k^2)$ with evaluation $y$ under
$\theta\mathcal F^k$ is unique. Indeed the kernel of evaluation has
square zero, so lifting a primitive element with minimal polynomial
$f$ amounts to correcting any lift $z$ by $-f(z)/f'(z)$. Transport
by $\mathcal F^k$ therefore gives the lift at zero, which we write
$s_y+\xi\partial y$. In this expression the multiple of $\xi$ is
identified with its coefficient in $\C_p$. Set
$\ell y=\partial y/y$ for $y\ne0$, and $\ell0=\partial0=0$.
For nonintegral $y$ one can use the inverse of a bracket over $y^{-1}$.
The following are precisely the mod-integral rules we shall need
from \cite[Lemma~4.1]{B}.
\begin{equation}\label{eq:jetlaw}
 \ell(xy)\equiv\ell x+\ell y,\qquad
 \partial(u-v)\equiv\partial u-\partial v
                            \pmod{\mathcal O_{\C_p}}
\end{equation}
The first formula concerns nonzero $x,y$, the second integral $u,v$.
To see the first, use compatible systems for a product, then note
that changing systems multiplies the bracket by a unit in
$1+\xi\mathcal A$. For the second use $s_u-s_v-s_{u-v}\in\xi\mathcal A$.
In particular $\partial$ on integral elements induces a derivation
modulo the valuation ring. For rational $r\ne0$,
$\ell r\equiv v(r)/p$ because $\partial p=1$ and rational units
have integral first coefficient. Integers in unramified fields have
integral first coefficient as well, by lifting simple roots.
When a positive lower bound is needed we keep the factors in
$y\ell y$. A congruence modulo integral elements alone gives no
positive precision.

For $1\le z<p$, put $m_k=m(p^kz)$ for $0\le k\le2$.
There are no other nonzero orders. For rational $x\ge0$ take
$a,b\in\mathcal A$ with $\rho_x\mid a$. Write $s=s_y$ and $D=\partial y$. In slot $k$ put
$R_k=\mathcal F^k(a)+s\mathcal F^k(b)$. Read the first $m_k$
entries of
\[
        \theta R_k,\qquad
        \theta(R_k/\xi)+D\,\theta(\mathcal F^k b),
\]
in increasing slot order, from left to right in each slot.
The second entry is evaluated only after the first has vanished.
For each entry minimize the valuation of its nonzero values over
columns for which \emph{all} preceding entries vanish. Subtract
$p^k x/2$ from that minimum. Denote the result by
$\mu_{k,i}(z,x)$ for $0\le i<m_k$.
The minimizing column may vary. Section~\ref{sec:joint} uses the
earlier zero conditions across slots, which \eqref{eq:gain} drops.

The general rational shifts $(r,t)$ of the local presentation
impose $\rho_{r-\min(r,t)}\mid a$, $\rho_{t-\min(r,t)}\mid b$ and add
$p^k\min(r,t)$ to the valuation. The displayed prescription is
the case $(r,t)=(x/2,-x/2)$.
The minima are required for every pattern in $\{0,1,2\}^3$.
Increasing either shift can only increase a minimum, and adding
$h$ to both translates it by $p^k h$. Comparison in both directions
gives a $p^k/2$-Lipschitz extension in $x$. With this extension
the integrated minimum is
\[
 \frac{D_v^0}{\log p}=
    \int_1^p\sum_{k=0}^2p^{-k}\sum_{i=0}^{m_k-1}
          \mu_{k,i}(z,w_vz)\,\frac{dz}{z^2}.
\]

\begin{hyp}[Single-mark comparison $\G$]\label{hyp:g}
For each finite Galois field $K$ one can fix the local data just
described, before choosing the mark, flags, weights or profile, so that
for every such choice with $P$ nonrational,
\begin{equation}\label{eq:global}
 \sum_{p}\sum_{v\mid p}n_vg_v\log p\le h_L(P)+\Phi_m,\qquad
 g_v=\frac{D_v^0/\log p-w_v S_v}{R},\qquad S_v=h_L([\alpha_v]).
\end{equation}
The constant $\Phi_m$ is given below. The sums on the left have
finite support.
\end{hyp}

Equivalently, one may choose the auxiliary local data separately
for each instance of \eqref{eq:global}. The coupling of the slots
comes from the successive vanishing conditions within that instance.

\begin{prop}[Compatibility]\label{prop:common}
For fixed rational directions, the minima $\mu_{k,i}(z,x)$ with
$x\ge0$ are independent of the completing rows, brackets and
embeddings inducing the given places.
The pivot lemma and the unrestricted nonrational-mark theorem of \cite[Lemma~2.2 and Theorem~3.3]{H},
with the period ring facts above, imply Hypothesis~\ref{hyp:g}.
\end{prop}
\begin{proof}
Two choices of brackets give $s'=s+\xi h$ and $\xi'=u\xi$,
where $h\in\mathcal A$ and $u\in\mathcal A^\times$ since
$(\xi')=(\xi)=\ker\theta$. Uniqueness of the algebraic lift gives
$\theta(u)D'=D-\theta h$. The first reading is unchanged. On its
kernel, with $R'_k=R_k+\xi h\mathcal F^k b$, we have
\[
 \theta(R'_k/\xi')+D'\theta(\mathcal F^k b)
 =\frac{\theta(R_k/\xi)+D\theta(\mathcal F^k b)}{\theta u}.
\]
Thus every preceding zero condition and every valuation is preserved.
The shift ideals depend only on their orders. Two embeddings at
the same place are conjugate over $\Q_p$, and the induced map on
$\mathcal A$ respects $\theta$, Frobenius and valuations.

Negating both flag rows leaves $y$ unchanged. With $\alpha$ fixed,
replacing $\beta$ by $n\alpha+\epsilon\beta$ for $n\in\Z$,
$\epsilon=\pm1$, sends the column to
$(a,na+\epsilon b)$ and $y$ to $y'=y/(\epsilon-ny)$.
Here $\epsilon-ny$ is a unit since both charts are integral.
The new pairing is the old one multiplied by the algebraic
lift of $\epsilon/(\epsilon-ny)$. This preserves orders, including
the second order on the kernel of the first. The column change
is bijective for $\rho_x\mid a$ and commutes with Frobenius.
Continuity gives the assertion for real $x$.

In \cite{H} use the flag rows as basis. The representative $(1,y)$
is primitive. Removing $\rho_{\min(r,t)}$ from the column gives
the stated divisibilities. Restoring it adds $p^k\min(r,t)$ to
the current order and preserves all earlier zeros, since the
bracket is invertible in the truncated quotient. In the second
reading its first coefficient multiplies the vanishing first reading.
After $\mathcal F^k$ the pairing is $R_k+\xi D\mathcal F^k b$.
The row uses $s_y$ in every slot.
The pivot lemma gives the minima for all rational shifts and patterns
with one rank-one row per occupied slot.

Use the weight $w_v\log p$ in \cite[Theorem~3.3]{H}. Each valuation
there is our valuation times $\log p$ and the factor $p^{-k}$ comes
from the change of measure. Both metrics give length at least one to
a primitive integer row, so the negative cutoff on the flag height is
inactive. For a constant mark the signs in the interaction of
distinct intervals on the same side are all $+1$. The reflection
sign may be increased to $+1$ throughout, since the kernel and
the orders are nonnegative. In our units the resulting inequality,
before division by $R$, is
\[
 \sum_p\sum_{v\mid p} n_v
 \left(D_v^0-\tfrac12 C_p^0-w_v(\log p)S_v\right)
 \ \le\ R h_L(P)+\tfrac12(C+D_+).
\]
Here $D_v^0$ includes the factor $\log p$. The scalar contact
$C_p^0$ is independent of $v$ over $p$, and
$\sum_{v\mid p}n_v=1$. Transferring the contact term to the
right gives the numerator of the constant in \eqref{eq:global}.
The pivot lemma gives finite support.
\end{proof}

\subsection{The gain and the fixed constant}
If $v(y)\ge c\ge0$, $v(\partial y)\ge e$, $e\le c$, set
\[
 I_0(x)=0,\qquad I_1(x)=\min(x/2,c-x/2),\qquad
 I_2(x)=\min(x,e,2c-x).
\]
Deleting the vanishing conditions from other frequencies only enlarges
the space over which the minimum is taken. The isolated-column estimate
gives the usable lower bound
\begin{equation}\label{eq:gain}
 g_v\ge G_m(c,e,w_v;S_v)
 =\frac{\int I_{m(z)}(w_vz)\,d\mu-w_v S_v}{R}.
\end{equation}
\begin{proof}[Derivation of \eqref{eq:gain}]
Write $u_+=\max(0,u)$. At one slot set $t=p^k x$, $C=v(y)$, $L=\min(t,C)$.
Before the shift correction the first minimum is at least $L$.
For a second entry we have $\theta R_k=0$ and hence
$v(\theta(\mathcal F^k b))\ge(t-C)_+$. Replace $\mathcal F^k b$
by a bracket with the same evaluation. The difference is in
$(\xi)$, so the change to $\theta(R_k/\xi)$ has order at least $C$.
After replacement both summands of $R_k$ are divisible by the
shift bracket of order $t$. Indeed $\mathcal F^k(a)$ is divisible
by $\mathcal F^k(\rho_x)$ and the second summand is a bracket of
order at least $t$. Divisibility by this shift persists on dividing
the sum by $\xi$, since its evaluation vanishes and the shift has
nonzero evaluation. Hence $v(\theta(R_k/\xi))\ge L$ before
replacement as well. For two entries the corrected sum is at least
\[
 L+\min\{L,e+(t-C)_+\}-t=\min\{t,2C-t,e\}.
\]
For one entry use $L-t/2$. Both inequalities pass to real weights
by continuity. Now substitute $z'=p^kz$ in each slot and sum.
The factor $p^{-k}$ is exactly the change in the measure, giving
\eqref{eq:gain} after subtraction of the flag cost.
\end{proof}

The expression $I_2$ already includes the first layer. The
dependence on $e$ distinguishes charts with the same contact depth $c$.
For example, for $c=13/6$ and $x=2$ one has $I_1=1$, while $I_2$
is $7/6$ for $e=7/6$ and $1/6$ for $e=1/6$. In particular a second
layer can reduce the bound. At $2,3$ the conditions at frequencies
$z,pz,\ldots$ can improve on the isolated estimate.

Here are finite expressions for all constants of \eqref{eq:global}.
In the reciprocal coordinate $1/z$ write the intervals as
$I=(a,b,k)$ and $J=(c,d,h)$, with $k,h$ their orders. Put
$F(x)=x\log x$ for $x>0$, $F(0)=0$ and $\Gamma=\gamma+\log(2\pi)$.
Use the following definition of $\Phi_m$ in Hypothesis~\ref{hyp:g}.
\begin{align*}
 C={}&\tfrac12\sum_I k^2
     \big[F(b)-F(a)-F(b-a)-(b-a)\Gamma\big]\\
 &-\tfrac12\sum_{I,J:\,b\le c} kh
       \big[F(d-a)-F(c-a)-F(d-b)+F(c-b)\big],\\
 D_+={}&\tfrac14\sum_{I,J} kh
       \big[F(b+d)-F(b+c)-F(a+d)+F(a+c)\big],\\
 C_p^0={}&\log p\sum_{I,J}kh
       \sum_{j\ge1}\big[\min(b,d/p^j)-\max(a,c/p^j)\big]_+,\\
 \Phi_m={}&(C+D_++\textstyle\sum_p C_p^0)/(2R).
\end{align*}
Only $p^j=2,3,4$ can give a nonzero overlap.

For the compatibility calculation we use the archimedean terms of
\cite[Section~2.1]{H}, specifically
\link{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/build/main.tex\#L806-L885}{the single-interval normalization and reciprocal change of variable}.
The interval corresponding to $(a,b,k)$ has mass $b-a$ and
endpoint ratio $T=b/a$. Its contribution to $C$ is prescribed by
\[
 \frac{k^2}2(b-a)
 \left(\frac{F(T)-F(T-1)}{T-1}-\Gamma\right)
 =\frac{k^2}2\{F(b)-F(a)-F(b-a)-(b-a)\Gamma\}.
\]
The ordinary integral of $1/|s-t|$ on an interval times itself
diverges. We integrate this kernel only over pairs of distinct
intervals, counting each unordered pair once. For reflection we
integrate $1/(s+t)$ over all ordered pairs, including the diagonal.
Both evaluations follow from $F''(s)=1/s$ for $s>0$, with $F(0)=0$
at a common endpoint. A contact at $4$ carries $\log2$. Even when the two slots
improve a local bound, the contact cost is still due.

\subsection{Local parameters and changes of coordinates}

\begin{lemma}[Degree bound for a first coefficient]\label{lem:jet}
Let $y\ne0$ lie in a number field of degree at most $d$, with
ramification index $e$ at the place in question. Under the local
rules in Section~\ref{sec:geom},
\[
 v(\ell y)\ge-1-v_p(e)\ge-K_p(d),\qquad
                   K_p(d)=1+\lfloor\log_p d\rfloor .
\]
The degree here is that of a field containing the coordinate, even
when the comparison uses a larger Galois field.
\end{lemma}
\begin{proof}
Localize the ring of integers at the prime and call the resulting
ring $O$. The derivation modulo integral elements has a uniform
lower bound on $O$. Indeed, first take an integral basis, then
use the quotient rule for unit denominators. Thus for some $N$
the first coefficient on $p^NO$ is integral. Each residue class
has a representative $\theta$ with integral first coefficient.
Raise a lift to $p^a$, taking $a$ sufficiently large and divisible
by the residue degree. This fixes the residue and the factor $p^a$
in the derivative clears the lower bound. Use zero for the zero class.

Choose a uniformizer $\pi$ of valuation $1/e$. By cancelling
successive residues at orders $j+i/e$, write any element of $O$
modulo $p^NO$ as $\sum_{i=0}^{e-1} b_i\pi^i$, with $b_i$ sums of
$p^j\theta_{ij}$. Each nonzero $b_i$ has integral valuation and
integral first coefficient. Apply the expansion to $\pi^e$ and
differentiate. Then
\[
 \left(e\pi^{e-1}-\sum_{i=1}^{e-1} i b_i\pi^{i-1}\right)\partial\pi
                                  \equiv0\pmod{\mathcal O_v}.
\]
The nonzero summands in parentheses have distinct valuations modulo
one. Hence its valuation is at most $v_p(e)+(e-1)/e$. The expansion
now bounds $\partial$ on $O$ below by $-v_p(e)-(e-1)/e$. Write $y$
as an integral power of $\pi$ times a unit and apply the logarithmic
product rule. This proves the assertion.
\end{proof}

\paragraph{Good reduction.}
At a prime of good reduction for the indicated fibres, let a local
parameter $b$ on the target have order $m>0$ and
$v(\ell b)\ge-1$. Above it write $b=y^e U(y)$, where $y$ measures
distance to a branch centre, $U$ is a rational function which is a unit there, and
$p\nmid e$. The centre and coefficients have integral first
coefficients, by separability of the reduced centre and the implicit
equation. Then $v(y)=m/e$ and $v(\ell y)\ge-1$. Indeed if
$l=v(\ell y)<-1$, differentiation in the integral chart gives
$v(\ell U(y))\ge\min(0,v(y)+l)>l$, a contradiction.
Thus a branch with $m\ge e$ allows zero weight without loss.
At a rational direction the flag coordinate differs from $y$ by a
unit factor with the same estimate. At a nonbranch value use implicit
differentiation. This argument also applies to a reciprocal chart.
There are $e$ points counted with multiplicity in the cluster, by
factorization over the residue field followed by lifting, or by the
Newton polygon in that chart.

Two further rules will be used at bad places. If $v(h)>0$, then
$\ell(1+h)\equiv h\ell h/(1+h)$ modulo integral elements. In
particular a term of positive relative order cannot cancel a strictly
smaller logarithmic order coming from a linear factor, provided the
other logarithmic orders in the term are no smaller. A leading power
divisible by $p$ requires its own estimate. For
$f(T)=\sum a_iT^i$ with coefficients in an unramified field, set
$u=\min_i v(a_iT^i)$. Dividing first by a monomial of order $u$ gives
\begin{equation}\label{eq:diff}
 v\bigl(\partial f(T)-Tf'(T)\ell T\bigr)
 \ \ge \ \min_i\bigl(v(a_iT^i)-\indic_{p\nmid v(a_i)}\bigr).
\end{equation}
Zero coefficients are omitted. Indeed the relative monomials are
integral. The error in differentiating their sum has order at least
zero, hence after multiplication back it has order at least $u$.
The other errors come from $\ell a_i$ and have the orders on the
right, since $\ell a_i\equiv v(a_i)/p$. The same proof holds at a
root, with the first term on the left set equal to zero. For a
coefficient $a_i$ in a ramified field replace
$-\indic_{p\nmid v(a_i)}$ by $\min(0,v(\ell a_i))$.
If $w=w(T)$ is an integral parameter with $w'$ a unit, one may
use $D=\partial w/w'$ for $\partial T$ in an integral chart. In
$\sum p^{r_i}q_i(T)w^i$ with unramified integral coefficients and
$q_i(T)$ units, the terms from $q_i$ then have error of order at
least $r_i+i v(w)$. The error from $w$ has disappeared by this
choice of $D$. After changing back, a mod-integral equality is used
only up to order zero.

\subsection{Two sets of rational directions}\label{sec:flags}

Put $\zeta^2+\zeta+1=0$ and $\delta=\zeta-\zeta^2$.
For the hexagonal metric take the marks
\[
 P_Z=[X:Y]=[1-Z:\zeta-\zeta^2 Z].
\]
Their squared norm is $\sqrt3(1+|Z|^2)$. The six roots of unity
$s^6=1$ give six rational directions. Those with $s^3=1$ have cost
$S_0=\tfrac12\log2-\tfrac14\log3$, and those with $s^3=-1$ cost
$S_1=\tfrac12\log2+\tfrac14\log3$. Call these short and long.
Multiplication by $\zeta$ on $Z$ acts by $(X,Y)\mapsto(Y,-X-Y)$,
an integral isometry. Thus it suffices to compute at $1,-1$.
For the Euclidean metric we also use
\[
 P_Z^\square=[1-Z:i(1+Z)],\quad i^2=-1,\qquad
 \|P_Z^\square\|^2=2(1+|Z|^2).
\]
Here $s=\pm1$ give the two axes of cost zero and $s=\pm i$ the
directions of slopes $\pm1$ of cost $\frac12\log2$.

For either representative put
$b_Z=\min(0,vZ)$ and $d_Z=\min(vX,vY)-b_Z$. Call $d_Z$ the
extra content. It is nonnegative. In the hexagonal case it is zero
away from three, and equals $\min(v(1-Z),1/2)$ at three when $vZ=0$.
For the square it is zero away from two, and equals
$\min(v(1-Z),1)$ at two when $vZ=0$. These assertions follow by
subtracting a unit multiple of the first coordinate from the second.
When $vZ\ne0$ the extra content is zero in both cases.

Here are more precise rules for the hexagonal chart.
When $Z=\omega(1+u)$, after rotation take $\omega=1$ or $-1$.
At the former use $X/Y$, at the latter the flag rows
$(2,-1),(-1,0)$ and the coordinate $(X+2Y)/Y$. The two expressions
are
\begin{equation}\label{eq:flags}
 -\frac{u}{\delta-\zeta^2u},\qquad
 -\frac{\delta u}{-1+\zeta^2u}.
\end{equation}
If $v(u)>v(\delta)$ their depths are $v(u)-v(\delta)$ and
$v(u)+v(\delta)$. When $v(\ell u)\ge-k$, $k\ge1$, each first
coefficient has order at least its depth minus $k$, by factoring
out $\delta$ in the first denominator. Indeed $\delta^2=-3$ and
$\ell\zeta$ is integral away from three, while
$v(\partial\zeta)\ge-1/2$ at three by the quadratic equation.
For $W=Z^6$ with $D=v(W-1)>2v(2)$ and at three also $D>3/2$,
there is one root near each $\omega$ and
$v(u)=D-v(2)-v(3)$. Take a square root and then a cube root,
or factor $(1+u)^3-1=3u(1+u+u^2/3)$ in the corresponding
disc. If $v(\ell(W-1))\ge-k$, the same lower bound holds for
$\ell u$ by the positive relative orders after factoring the
linear terms. For $W=Z^3$ use the cube step alone.
At three with $0<D\le3/2$ the three roots in a cluster have
distance of order $D/3$ from the centres of that sign.

For later reference the slope is
$Y/X=\zeta^2+\delta/(1-Z)$. At three if $d=v(1-Z)\ge0$
and $vZ=0$, one may take the following lower bound on the order
of the first coefficient in an integral chart,
\begin{equation}\label{eq:inv}
 \begin{cases}
 \min(-1/2-d,\,1/2-2d+v(\partial Z)),&0\le d\le1/2,\\
 \min(d-3/2,\,v(\partial(1-Z))-1/2),&d>1/2 .
 \end{cases}
\end{equation}
For the first line differentiate the slope. The error in replacing
$\partial(1-Z)$ by $-\partial Z$ has order at least zero, and
$1/2-2d\ge-1/2-d$. For the second line write the inverse slope as
$u/(\delta+\zeta^2 u)$ with $u=1-Z$. In its logarithmic derivative
the term from $\delta$ has order at least $-1$ and
$v(\zeta^2u/\delta)>0$. Multiplication by the inverse slope
adds $d-1/2$ to the order. If only $v(\partial Z)$ is known, use
\[
 \min\{0,d-3/2,v(\partial Z)-1/2\}\qquad(d>1/2).
\]
This suffices for the loss estimates. Positive orders near a
short direction are obtained from the actual difference, as in
\eqref{eq:flags}.
Near an axis use $z=Z$ or $1/Z$ of positive order. In the direction
$[1:1]$ the depth is at least $1/2$, and the derivative order at least
$\min(-1/2,1/2+v(z)+v(\ell z))$, by the same slope formula
and conjugation.

\subsection{Summing over a fibre}\label{sec:fibre}

Fix a splitting field and add \eqref{eq:global} once for each
nonrational mark, with multiplicities. A common profile on $d$
marks costs $d\Phi_m$. At each embedding use the entire fibre once
and average over embeddings. Write
$F(Z)=a_d\prod_{\nu=1}^d(Z-Z_\nu)$ for a defining polynomial
with $a_d\ne0$, and let $f_v$ be the minimum of the orders of
its coefficients. The Gauss norm gives
\[
       v(a_d)+\sum_\nu b_{Z_\nu}=f_v.
\]
Thus in the sum of heights the finite part is the average of
$\log|a_d|$ at infinity minus
$\sum_{p,v\mid p}n_v(f_v+\sum_\nu d_{Z_\nu})\log p$.
In all the local tables we explicitly indicate when content is
added to the left-hand side in this way.

For the ordinary height of the roots the sum at infinity, including
this leading coefficient, is the logarithmic Mahler measure. By
Jensen it is at most the log of the Euclidean coefficient norm.
For the Euclidean norms of the vectors $(1,Z_\nu)$ representing
the roots there is a useful alternative. Homogenize $F$ and let $u$ be uniform on the unit sphere
in $\C^2$. Unitary invariance and uniformity of $|u_1|^2$ on $[0,1]$
give
\[
 \log|a_d|+\tfrac12\sum_\nu\log(1+|Z_\nu|^2)
       =\frac d2+\int\log|F(u)|\,d\mu(u).
\]
In fact a linear form of coefficient norm one contributes $-1/2$.
Average first in the phases and apply Jensen on each piece $I$
of a partition of $[0,1]$. For $F=\sum a_j X^jY^{d-j}$ this gives
the upper bound
\begin{equation}\label{eq:sphere}
 \frac d2+\frac12\sum_I |I|
 \log\left(\sum_{j=0}^d |a_j|^2\,
             \frac{\int_I s^j(1-s)^{d-j}\,ds}{|I|}\right).
\end{equation}
Add $d\log3/4$ for $P_Z$ and $d\log2/2$ for $P_Z^\square$.
If $F=C N-bD$ with $C,b\in\R$, $M>0$ and
$|C|,|b|,|C-b|\le M$, then $F/M$ belongs to
the convex hull of $\pm N,\pm D,\pm(N-D)$. Thus the squared norm
in each interval may be bounded at just the three forms. This gives
an upper bound with leading term $\log M$, uniform in the ratio $b/C$.

\Needspace{9\baselineskip}
\section{Using adjacent frequencies}\label{sec:joint}

A prime of small residue characteristic occurs in several slots of
one column problem. We give the joint lower bound used in the
computations. The point of summing the slots before replacing the
local orders by lower bounds is that a negative slope in one pivot
can then be absorbed by an earlier pivot.

\subsection{Two slots}

Let $d=v(y)$, $e=v(\partial y)$, $t=wz$ for $1\le z<p$ and let
$k=m(z)$, $j=m(pz)$. In this subsection only, put
\[
 R'=p\min(t,d),\quad S=\min(pt,d),\quad T=pt+d,\quad
 Y=p(t+e),\quad U=pt+e,\enspace L=\min(2R',Y).
\]
\begin{lemma}\label{lem:joint}
The contribution before integration, including the factors $1,p^{-1}$
and the balanced shifts, is at least
$Q_{kj}/p-(k+j)t/2$, where
\[
\begin{array}{r@{\;}l@{\hspace{14pt}}r@{\;}l@{\hspace{14pt}}r@{\;}l}
 Q_{00}&=0,& Q_{01}&=S,& Q_{02}&=\min(2S,U),\\
 Q_{10}&=R',& Q_{11}&=\min(T,R'+S+1),& Q_{20}&=L,
\end{array}
\]
\vspace{-12pt}
\begin{align*}
 Q_{12}&=\min(T+S,R'+2S+2,R'+U+1),\\
 Q_{21}&=\min(R'+T,Y+S+1,2R'+S+2),\\
 Q_{22}&=\min(2T,2R'+2S+4,R'+T+S+1+v_p(2),Y+2S+2,L+U+2).
\end{align*}
One may substitute simultaneous lower bounds for $d,e$ in this list.
\end{lemma}

\begin{proof}
First use rational $t$. Empty slots use the isolated bound. Write
$\rho=[t]$, $s=s_y$, $D=\partial y$, $r=\min(t,d)$. For $k>0$
the first minimum before subtraction is $r$. After its vanishing
the two free variables $u,v_0\in\mathcal A$ give
\[
\begin{array}{c|cc}
 &a&b\\ \hline
 t\le d&\rho\xi v_0-su&u\\
 t>d&\rho u&\xi v_0-(\rho/s)u .
\end{array}
\]
In the first line divide $a+sb$ by $\rho$ before applying
$\ker\theta=(\xi)$, and in the second by $s$. The second readings
are $\theta(\rho v_0)+D\theta u$ and
$\theta(sv_0)-D\theta((\rho/s)u)$. Put $\eta=e+t-2r$.
The sum of the first two raw orders is $\min(2r,e+t)$.
If $k=2$ set the second reading equal to zero. For $\eta\ge0$
this gives $v_0=b_0u+\xi v'$ and for $\eta<0$ it gives
$u=b_0v_0+\xi u'$, with a suitable bracket $b_0$ of order
$|\eta|$ determined by the evaluation equation. Use $b_0=0$
when $D=0$.

Write $\epsilon=\mathcal F\xi=p-\pi^p$. Its evaluation has order
one. After the first elimination the next row is
$M\mathcal F u+N\epsilon\mathcal F v_0$, with the following
divisibilities by brackets of orders $m_0,n_0$.
\[
\begin{array}{c|cccc}
 &M&N&m_0&n_0\\ \hline
 t\le d&s-s^p&\rho^p&d&pt\\
 t>d&\rho^p-s(\rho/s)^p&s&d+p(t-d)&d
\end{array}
\]
After all lower-slot eliminations write the two upper coefficients
as $A(\epsilon)$, where $A$ is a polynomial row in $X$.
Use $b_*=b_0^p$ and abbreviate $m_0,n_0$ by $m,n$.
\[
\begin{array}{c|cc}
 &A(X)&a_*\\ \hline
 k=1 &(M,NX)&\min(m,n+1)\\
 k=2,\ \eta\ge0 &(M+Nb_*X,NX^2)&\min(m,n+1+p\eta,n+2)\\
 k=2,\ \eta<0 &(NX+Mb_*,MX)&\min(m-p\eta,n+1,m+1)
\end{array}
\]
Let $B_1$ be the coefficient row of $\mathcal F b$ in the same
free variables after Frobenius. Since each elimination contributes
a determinant $\pm\xi$,
$\det(A(\epsilon),B_1)=\pm\rho^p\epsilon^k$.
At $X_0=\pi-\pi^p$ the entries of $A(X_0)$ are divisible by
a bracket of order $a_*$. As $\epsilon-X_0=\xi$, the actual first
upper minimum $a'_*$ is at least $a_*$. This minimum is the smaller
order of the two evaluated entries by surjectivity of
$\theta\mathcal F$.

When the first upper reading vanishes, $A(X_0)$ applied to the
free column also has zero evaluation. After division by the common
bracket this remains true. Thus its quotient by $\xi$ contributes
order at least $a_*$. The rest of the second reading has row
$\theta A'(\epsilon)+D\theta B_1$. The evaluated column is an
integral multiple of the perpendicular to $\theta A(\epsilon)$
divided by a common factor of order $a'_*$. Adding the first
order back gives the lower bound $\min(2a_*,L_*)$ for the two
upper orders, with
\[
L_*=\begin{cases}
 \min(m+n,U+1),& k=1,\\
 \min(m+n+1+v_p(2),2n+p\eta+2,U+2),& k=2,\ \eta\ge0,\\
 \min(2m-p\eta,U+2),& k=2,\ \eta<0 .
\end{cases}
\]
Indeed the determinants $\det(A,A')$ are respectively $MN$,
$2MNX+N^2b_*X^2$ and $M^2b_*$. Only the displayed $X$ is
differentiated.

Finally $R'+m=T$, $\min(m,n)=S$ and $p\eta=Y-2R'$.
For example, setting $X=2R'$, the combined bound for $k=j=2$
before shifts is the minimum of
\[
 X+2m,\ X+2n+4,\ X+m+n+1+v_p(2),\
 Y+2n+2,\ Y+2m+2,\ L+U+2 .
\]
For $\eta\ge0$ the fifth term is redundant. For $\eta<0$ the
second is bounded below by the fourth and the third by the mean
of the first and fourth. The two cases give exactly the stated
minimum. For $k=2,j=1$ the common list is
$X+m,Y+n+1,Y+m+1,X+n+2$.
For $k=1$ replace $n$ by $\min(m,n)$ in the upper-slot minimum,
which leaves it unchanged. This proves the table. Its expressions
are minima of affine forms nondecreasing in $d,e$. Take limits
for real shifts and infinite orders.
\end{proof}

\subsection{A third slot at two}

We use the following refinement only when $p=2$, $k,j\ge1$ and
$m(4z)=1$. In other cases a third slot, if present, can be read
in isolation. Let $c\le d$ be nonnegative and $e_0\le e$.
\begin{lemma}\label{lem:three}
To the estimate of Lemma~\ref{lem:joint} one may add
$(T_0-2t)/4$, where
\[
 T_0=\max(1,\min(c,2+4t)).
\]
For $(k,j)=(1,2)$ and $2t\le c,\ e_0\le0,\ c\ge3/2+e_0$ one
may instead use, in the sum with the preceding estimate at $c,e_0$,
\[
                    T_*=\min(2+4t,c+1,c+4t-2e_0).
\]
\end{lemma}
\begin{proof}
The first vanishing gives $a=-sb+\xi v'$. The next first
vanishing gives $(y-y^2)\theta\mathcal F b\equiv0\bmod 2$.
Use $\theta\mathcal F u\equiv(\theta u)^2\bmod2$ and
$y-y^2\mid y-y^4$ to see that the third first order is at
least one. When $t>d$ the shift and the coefficient $s$ give
at least $d$. For $t\le d$ let $\alpha=\theta\mathcal F v_0$ and
$\beta=\theta\mathcal F u$ in the first elimination above. Then
\[
 (\theta\rho)^2\theta(\epsilon)\alpha+(y-y^2)\beta=0,\qquad
 v(\alpha)\ge d-1-2t+v(\beta).
\]
The third raw order is at least
\[
 \min\{1+4t+\min(1,2v(\alpha)),\
                  d+\min(1,2v(\beta))\}.
\]
This gives $T_0$ directly if $d\le1+4t$ and by the bound on
$\alpha$ otherwise.

Under the extra conditions the two parts of the middle row are
divisible by a bracket of order $2t$. Its zero reading preserves
this divisibility after division by $\xi$. The second vanishing
therefore implies $e+v(\beta)\ge2t$ and
$v(\alpha)\ge c-1-e$. Write $[x]_0^1=\max(0,\min(1,x))$.
The last order is at least
\[
 \min\{1+4t+[2(c-1-e)]_0^1,\ c+[4t-2e]_0^1\}.
\]
At $e=e_0$ this equals $T_*$. As $e$ increases it falls with
slope at worst $-2$. At depth $c$ the weighted middle contribution
after subtraction is $\min(2+2t,c,e+1)/2$. It rises with slope
$1/2$ until saturated, enough to offset the loss after weighting
by $1/4$. At saturation the rise is at least $1/4$, and
$T_*-\min(c,2+4t)\le1$, so the first bound suffices thereafter.
\end{proof}

\subsection{Exact integration and notation for the tables}\label{sec:costs}

For $1\le l\le h\le r\le5$ with $r>1$ write
$m(l,h,r)=\indic_{[1,r)}+\indic_{[l,h)}$ and
$\Delta=(1/l-1/h)/R$. Use the disjoint intervals cut out by
$1,l,h,r$, omitting any of length zero, in the formula for $\Phi_m$. The functions $I_0,I_1,I_2$ in
\eqref{eq:gain} count layers at a single frequency. We use a
different notation for gains after integration. For the short
and long directions $i=0,1$ put
\[
 \isogain{i}(c,e;w)=G_m(c,e,w;S_i).
\]
The two charges depend on the metric. We use
\[
\begin{array}{c|cc}
 & S_0&S_1\\ \hline
 P_Z^\square\ \text{(L24)}&0&\tfrac12\log2\\
 P_Z\ \text{(including L36)}&
 \tfrac12\log2-\tfrac14\log3&\tfrac12\log2+\tfrac14\log3 .
\end{array}
\]
Write $G_{p,i}(c,e;w)$ for the joint bound obtained by
Lemmas~\ref{lem:joint} and~\ref{lem:three}. Both gains include the
flag charge $-wS_i/R$ and division of the integral by $R$.
Coefficient and coordinate contents enter only in the sum over
a fibre. We abbreviate $G_{p,i}(c,e;0)$ to $G_p(c,e)$ since the
choice of type then drops out. A loss is the negative of a gain,
so an upper bound on a loss can itself be negative. At zero weight
the isolated gain is at least $-h\Delta$ for $e\ge-h$, $h\ge0$.

The isolated bound is superadditive in the triple $(c,e,w)$,
by the minimum of linear forms at each frequency. In particular
two valid increments of these three quantities may be added before
using that bound. This observation is used only with isolated
estimates. Whenever a joint estimate is used at one depth and an
isolated one at a larger depth, the latter is evaluated separately.

For clarity, here is a finite procedure for verifying every local
entry with rational data.
\begin{enumerate}
\item Cut $[1,p)$ at the endpoints of the profile divided by
$p^k$ for $k=0,1,2$. On each piece use the orders of its midpoint.
Substitute $t=wz$ in the formulas. Split also at the extra conditions
in Lemma~\ref{lem:three}.
\item Split at all intersections of the resulting affine forms.
Equivalently, for a minimum, intersect the intervals where a given
line is at most each of the others, deleting exact duplicates.
Use the indicated maximum or minimum on each open piece. Check
that the lengths sum to the original length.
\item For a line $\alpha+\beta z$ on $[a,b]$ use
$\alpha(1/a-1/b)+\beta\log(b/a)$. Sum before subtracting the
flag cost and dividing by $R$. Evaluate the fixed constant of
Section~\ref{sec:geom} separately. In particular the coefficient
of the contact term for orders $k,j,h$ on one piece of base
frequencies is $kj/p+(kh+jh)/p^2$, times its mass and $\log p$.
\end{enumerate}
The resulting bounds need no optimality assertion for a chosen
weight. Comparisons close to an endpoint can be checked with the
following rational enclosures. Scale a logarithm by powers of two to
$1\le x\le2$. Put $u=(x-1)/(x+1)$. Use
\[
 0\le \log x-2\sum_{j=0}^{30}\frac{u^{2j+1}}{2j+1}
       \le\frac{9}{8}\,\frac{2u^{63}}{63}.
\]
In the second evaluation of the height tables in
Section~\ref{sec:bounds} we scale by $10^{25}$ and round each
successive odd power down. The total error in a power is less than
two units since $u^2\le1/9$. Round every summand outwards with this
allowance. Integer powers verify both endpoints of root enclosures.
For the constant $\Gamma$ the bound $\Gamma>2.41509$ follows from
the inscribed regular $4096$-gon and
$\gamma>\sum_{j=1}^{32768}1/j-\log(32768)-1/65536$.
For the latter inequality use the trapezoid bound for $1/x$ on
each unit interval and pass to the limit. This precision suffices
even in the closest of the 65 local cases for eleven and twelve.

\section{Covers for a square and a cube}\label{sec:covers}

Throughout this section $a^2+b^3=N$ is primitive with $abN\ne0$.
Use the $A,B,C,M,H,\lambda$ of Section~\ref{sec:intro}. Set
\[
 j=b^3/N,\qquad 1-j=a^2/N,\qquad
 2r=v_p(A),\quad m=v_p(B),\quad n=v_p(C).
\]
The letter $m$ with arguments will still denote a frequency profile.
At most one of $r,m,n$ is positive. At two exactly one is positive.
The first comparison in each pair
measures $C$. Its slope $\tau$ is the coefficient of $v_p(C)$
in the target gain at $p$. The second measures $A$ or $B$ with
target $\sigma v_p(A)$ or $\sigma v_p(B)$. These are local
targets. At infinity the two inequalities interact through $|j|$,
as we show in Section~\ref{sec:bounds}.

\begin{table}[htbp]
\centering\small
\caption{Covers and local targets. The number in a name is the
degree. The indices at the chosen directions and the largest pole
index are denoted by $e$ and $e_\infty$.}
\label{tab:covers}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcccccl@{}}
\toprule
Condition & Term & Cover & $e$ & $e_\infty$ & Profile $m(l,h,r)$ & Slope\\
\midrule
$\full{8}{N}$ & $C$ & L24 & 2 & 8 & $(1.12,2.8,3)$ & $1.08874$\\
              & $B$ & B60 & 1 & 8 & $(1.28,3.51,4.8)$ & $1.18334$\\
$N=c^{11}$ & $C$ & L36 & 2 & 12 & $(1.372,3.886,4.26)$ & $1.25322$\\
              & $B$ & B60 & 1 & 8 & $(1.303,3.556,4.897)$ & $1.18119$\\
$\full{12}{N}$ & $C$ & L36 & 2 & 12 & $(1.5,4,4.75)$ & $1.31304$\\
              & $A$ & A18 & 1 & 12 & $(1.15,2,5)$ & $1.03564$\\
\bottomrule
\end{tabular*}
\end{table}

Here is the sign convention for the tables. Let $g_p$ be the
total gain, averaged over places and including any contents
transferred to the left. For a comparison measuring $C$ put
$g'_p=g_p-\tau v_p(C)$. If the archimedean upper bound with fixed
costs is $U$, then
\[
                 \tau\log C\le U-\sum_p g'_p\log p .
\]
Thus a positive residual gain reduces the cost. The same rule
applies to the other terms.

At good primes an order $n$ at a pole of index $a$ gives depth
$n/a$. At $n=12$ all poles of A18 therefore allow zero weight
without loss. At eleven this argument leaves a shortfall on the
axis of index twelve, and A18 measures a term which is a unit
there. We use B60 instead. L36 can still measure $C$ at eleven
because the gains at its other poles pay for the loss on the axes.
The four maps and their flags are described below.

For an arbitrary eight-full value the proof uses the small additional
calculation in Appendix~\ref{sec:four}. For the perfect powers
needed in Theorem~\ref{thm:strong} the following lemma suffices.

\subsection{A short obstruction for rational marks}

\begin{lemma}\label{lem:six}
Assume $\G$. Let $U+V=W$ be a relation between pairwise coprime
nonzero integers. If every positive order of $UVW$ at $p\ge5$ is at
least six, then $27\nmid UVW$.
\end{lemma}
\begin{proof}
Suppose $27\mid UVW$. Change signs and permute to make $U,V>0$
and $W$ the largest term. Put $H_0=\log W$.
The equality $U=V$ would force $U=V=1$. Take all six roots
$Z^6=-U/V$ and their marks $P_Z$. Rationality would force
$Z\in\Q(\zeta)$ and $\bar Z=1/Z$ by inversion of the fractional
linear transformation. This is impossible since $U\ne V$.
Use the profile $m(1.372,3.886,4.26)$. By
Section~\ref{sec:fibre}, moving extra content to the left, the sum
of the six right sides is
\[
 H_0+K+3\log\frac{U^{1/3}+V^{1/3}}{2W^{1/3}},
                 \qquad K=6(S_1+\Phi_m)<1.658733 .
\]
The last term is at most $-\log2$ by concavity, and at most
$-3\log(2q/(q+1))$ if $\min(U,V)\le W/q^3$.
We must allow the multiple of three to occur in any position.

Our target at a prime is $s v_p(W)$ with $s=1.3326$. At $p\ge5$
dividing $W$ to order $n$ use depth $n$, derivative order $n-1$
and short and long weights $(2.614,1.986)n/6$. The isolated sum
exceeds $sn$. If $p\mid UV$ the coordinate $Z$ or $1/Z$ has
order at least one and integral derivative. All other good places
allow zero weight without loss.

For $p=2,3$ the following table gives upper bounds on the shortfall
from the target, in units of $\log p$. Here $n$ is the order in
the indicated factor. A pair of weights means three short and three
long marks. The letters $I,G$ stand for the isolated and joint rules
of Section~\ref{sec:costs}. A single nonzero weight uses a short flag.
The depth and derivative order in each entry are lower bounds.
\begin{center}
\small
\begin{tabular}{@{}llllr@{}}
\toprule
$p$ & Factor and order & Rule & $(c,e)$ and weights & Shortfall\\
\midrule
2 & $UV,\ n\ge1$ & $G$ & $(0,-11/6)$, zero & $2.39$\\
  & $UV,\ n\ge5$ & $G$ & $(0,-7/6)$, zero & $.863$\\
  & $W,\ n=1$ & $G$ & $(0,-1)$, zero & $1.90$\\
  & $W,\ n=2$ & $G$ & $(1,0)$, $.30$ & $1.90$\\
  & $W,\ n=3$ & $G$ & $(2,1)$, $.765,0$ & $1.90$\\
  & $W,\ n\ge4$ & $I$ & $(3,2)$, $1.25,.876$ & $1.90$\\
\midrule
3 & $UV,\ n=4,5$ & $G$ & $(1/2,-5/6)$, zero & $1.463$\\
  & $UV,\ n=3$ or $\ge6$ & $G$ & $(1/2,-1/2)$, zero & $.701$\\
  & $W,\ n=3$ & $G$ & $(1.5,.5),(2.5,1.5)$, $.416,.650$ & $.701$\\
  & $W,\ n\ge4$ & $I$ & $(2.5,1.5),(3.5,2.5)$, $1.013,1.095$ & $.701$\\
\bottomrule
\end{tabular}
\end{center}
For $n>4$ in either isolated row add $n-4$ increments of $(1,1)$
with weights $.442,.336$. The sum of the six increments exceeds
$1.38543$. In the last two rows add $3/2$ to the gain for the
content of the three short marks.

Here are the local justifications. At a prime dividing $UV$ choose
the axis of positive order $n/6$. The logarithmic order there is at
least $-2$, improved to $-1$ at three if $3\mid n$ because the
rational logarithmic coefficient of the sixth power is integral.
Apply the axis rule of Section~\ref{sec:flags}. If $2\mid W$ just
once, $Z^6$ is a rational unit and $6\ell Z$ is integral.
At order two write a square root as $1+2u$, where $u^2+u$ has
a prescribed integral value. Its derivative is a unit modulo two,
so this root and its cube roots are unramified and have contact at
least one with the short directions. At order $n\ge3$ over either
small prime write $Z=\omega(1+u)$ with $u\in\Q_p$ of order $n-1$.
Substitute $u=p^{n-1}v$ in $(1+u)^6-1$ and divide by $p^n$.
The reduced equation is linear with unit coefficient. Hensel's
lemma gives the required root. Equation~\eqref{eq:flags} gives the
remaining entries, using that $\ell u$ has order at least $-1$.

Write $D_2,D_3$ for the shortfalls. We have proved
\[
 (s-1)H_0\le K+D_2\log2+D_3\log3-L,
 \qquad L=\log2\quad\text{or}\quad L=3\log(2q/(q+1))
\]
under the respective size conditions above. Let $T$ be the term
divisible by three and $\beta=v_3(T)$. Call the case $T\ne W$ and
$\beta=4,5$ exceptional. Only this case needs $D_3=1.463$.

The coarsest upper bound is $H_0<12.717<\log(27\cdot5^6)$.
Hence $T=2^i3^\beta$. Suppose $W\ge5^6$. If $32\mid UV$ the
bound is $H_0<9.535<6\log5$. If $W$ is even the ordinary bound
is $9.179$, while in the exceptional case $T\le3^5$ and $q=4$
gives $9.540$. Both are impossible. Thus $W$ is odd and $32\nmid UV$.
If $W\ge7^6$, use the ordinary bound $10.200$ or, since
$T\le16\cdot3^5$ in the exceptional case, take $q=3$ to get
$11.144$. Both are less than $6\log7$. Thus only $2,3,5$ can
occur. The odd number $W$ uses at least one of $3,5$, so at least
one addend is a power of two, possibly one, and at most $16$.
Now $9^3\cdot16<5^6$ gives $q=9$ and $H_0<9.499<6\log5$.
This proves $W<5^6$. Coprimality leaves
$|3^\beta-2^j|=1$ with $\beta\ge3$. Reduction modulo eight forces
$\beta$ even and $3^\beta-1=2^j$. The two powers of two
$3^{\beta/2}\pm1$ differ by two and must be $2,4$, a contradiction.
\end{proof}

\subsection{The maps and their rational exceptions}\label{sec:maps}

For the two Legendre covers write
\begin{equation}\label{eq:legendre}
 P=T^2-T+1,\quad j=\frac{4P^3}{27T^2(T-1)^2},\qquad
 G=\frac{(T+1)(2T-1)(T-2)}{T(T-1)} .
\end{equation}
Then $G^2=27(j-1)$ and $G'=2P^2/(T^2(T-1)^2)$.
The six $T$ are the distinct cross-ratios obtained by permuting
$0,1,\infty$, since $j\ne0,1$. For L24 take $T=Z^4$ and
$P_Z^\square$. For L36 take $T=Z^6$ and $P_Z$. To measure
the square use A18, given by
\begin{equation}\label{eq:a18}
 W=Z^6,\qquad j=\frac{(4W-1)^3}{27W},\qquad
 j-1=\frac{(W-1)(8W+1)^2}{27W}.
\end{equation}
In A18 the simple point over one has been placed at $W=1$ and
the poles on the axes. Indeed, requiring a double root in the
remaining quadratic of $(uW-1)^3-(u-1)^3W$ gives $u=4$
after excluding degenerate factors. The six simple points survive
the last extraction. The two poles acquire indices six and twelve.

For the cube use B60. The
degree-ten map occurs, after a coordinate change, in
\cite[Eq.\ (31)]{Vid}. We record the identities used here. Set
\begin{align*}
 P&=x^3+6x^2+15x+12,\qquad Q=3x^2+14x+27,\\
 D_0&=2x^5+18x^4+72x^3+144x^2+135x+27,\qquad
 f(x)=-\frac{4xP^3}{27Q}.
\end{align*}
Then
\[
 4xP^3+27Q=D_0^2,\qquad (xP^3)'Q-xP^3Q'=12P^2D_0 .
\]
Let $\xi^2=-2$, $\alpha=-7+4\xi$, $\beta=-7-4\xi$,
$r_+=\alpha/3$, $r_-=\beta/3$. The numbers $r_\pm$ are the
roots of $Q$, and $\alpha\beta=81$. For each of the ten roots of
$f(x)=j$ take
\[
 W=\frac{1-x/r_+}{1-x/r_-},\qquad Z^6=W,\qquad P_Z=[1-Z:\zeta-\zeta^2Z].
\]
Substitution of $x=27(1-W)/D(W)$ gives
\begin{align}
 D(W)&=\beta-\alpha W,\notag\\
 H_0(W)&=(-17-56\xi)+(-3213+1080\xi)W\notag\\
       &\qquad +(3213+1080\xi)W^2+(17-56\xi)W^3,\notag\\
 j&=\frac{(1-W)H_0(W)^3}{4WD(W)^8}.\label{eq:jten}
\end{align}
The poles upstairs have indices six and eight. There are six simple
points over zero, at $Z^6=1$, and eighteen points of index three.
There are thirty points of index two over one. These data remain
valid away from $2,3$, as is checked by the resultants in
\file{sixty-check.py}.

\begin{lemma}\label{lem:irr}
The marks for A18 and B60 are nonrational for rational $j\ne0,1$.
This also holds for L36 if $\full{11}{N}$, and for L24 if
$\full{8}{N}$. For L24 at powers of exponent $8,9,10$ only
Lemma~\ref{lem:six} is needed in addition to elementary arithmetic.
\end{lemma}
\begin{proof}
A rational hexagonal mark would give $Z\in\Q(\zeta)$ and
$\bar Z=1/Z$. In A18 equating the values at $W,1/W$ gives
$(W^2-1)(64W^2-47W+64)=0$. The quadratic has discriminant
$-7\cdot45^2$. The values $1,-1$ would force $j=1$ or a primitive
fourth root in $\Q(\zeta)$. In B60 the prime above three is unique,
so $Z$ is a unit there and $W=Z^6\equiv1$. Since $W\ne1$,
$(W-1)/(W+1)$ is a nonzero rational multiple of $\sqrt{-3}$.
Thus $v_3(W-1)$ is a nonintegral half-integer. But
$H_0(1)=2048\xi$ and $D(1)=-8\xi$ are units there. Equation
\eqref{eq:jten} would give $v_3(j)=v_3(W-1)$, impossible.

For L36 write $Z=U/\bar U$ with
$U=x+y\sqrt{-3}$, $x,y$ coprime integers. This follows by
clearing denominators in $1+Z$, as $Z=-1$ is excluded.
If $3\mid x$ replace $(x,y)$ by $(-y,x/3)$, changing only the
sign of $Z$. Thus $3\nmid x$. Set
\[
 L=xy(x^2-y^2)(x^2-9y^2),\quad h=x^2+3y^2,\quad R_0=h^6-432L^2 .
\]
The identity $U^6-\bar U^6=12\sqrt{-3}L$ gives
$R_0^3N=-4\cdot3^6 h^{12}L^2 b^3$.
All six factors of $L$ are nonzero. At $p\ge5$ dividing one,
the remaining five, $h$ and $R_0$ are units. Hence
$v_p(N)=2v_p(L)$ and the order in that factor is at least six.
At three, $h,R_0$ are units and
$v_3(N)=6+2v_3(y(x^2-y^2))\ge11$.
Exactly one of $y,x-y,x+y$ is divisible by three and that one is
divisible by $27$. Use $x\pm y$ with the appropriate sign in
Lemma~\ref{lem:six}.

For L24 rationality similarly gives $Z=U/\bar U$,
$U=x+iy$ primitive, with $xy(x^2-y^2)\ne0$. Here
\[
 j=\frac{4(U^8-U^4\bar U^4+\bar U^8)^3}
          {27(U\bar U)^8(U^4-\bar U^4)^2},\qquad
 U^4-\bar U^4=8i\,xy(x^2-y^2).
\]
At every odd prime dividing the product of these four linear
factors just one factor vanishes modulo $p$ and the norm and
numerator are units. Three must divide the product, so its order
in $C$ is $3+2v_3(xy(x^2-y^2))$. This is odd and at least eight.
The even exponents are excluded immediately. The factor divisible
by three is a multiple of $27$. At $p\ge5$ the order in any
factor divisible by $p$ is at least four. If $C$ is a ninth
power, that order is a multiple of nine and Lemma~\ref{lem:six}
applies. In the general case use Lemma~\ref{lem:four27} on the
same choice of three terms.
\end{proof}

\subsection{The finite places of the Legendre covers}\label{sec:leglocal}

In the next tables $g_p$ denotes the sum of the local gains over
the fibre, averaged over $v\mid p$, plus the specified coefficient
and coordinate contents. For a target $\tau n$ put
$g'_p=g_p-\tau n$. We specify lower bounds for the inputs
$(c,e)$, and give the weights needed to reproduce the numerical
comparisons. A zero weight is understood for unmarked entries.
All uses of a lower bound on a logarithmic coefficient apply
\eqref{eq:jetlaw}, with positive orders recovered by multiplication.

\smallhead{Good places.}
For $p\ge5$ the branch indices at zero and one are three and two.
The centres remain separate by \eqref{eq:legendre} and $G'$.
Only poles require discussion. If $n>0$, the parameters
$S=T,1/T,1-T$ have order $n/2$ in their respective clusters
of two roots. The first two groups have axis depth $n/(2k)$
for $T=Z^k$. The third gives $2k$ flags of depth $n/2$,
half of each type, with derivative order at least $n/2-1$.
The following isolated inputs give $g'_p\ge0$.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & Base $n_0$ & Short and long weights & Axis loss at $n_0$ & Continuation\\
\midrule
L24 & 8 & $2.211,1.86$ & 0 & scale by $n/8$\\
L36, twelve-full & 12 & $2.470,1.877$ & 0 & scale by $n/12$\\
L36, eleventh powers & 11 & $2.390,1.816$ & $2\Delta$ & increment $.221,.168$\\
\bottomrule
\end{tabular}
\end{center}
At $n=11$ each of the 24 axis marks can cost $\Delta/12$.
For $n\ge22$ this loss disappears. For instance, the slope at order eleven is bounded below by
\[
 \frac6{11}\left(\isogain{0}(11/2,9/2;2.390)
           +\isogain{1}(11/2,9/2;1.816)\right)
              -\frac{2\Delta}{11}>1.253234.
\]
The last term charges all $24$ axis marks at depth $11/12$.
For each unit of order beyond eleven add $(1/2,1/2)$ on each
of the twelve flags with weights $.221,.168$. Superadditivity
gives an increment greater than $1.38543$ for the sum.

\smallhead{The $T$-level calculation at two.}
When $m=n=0$, $r\ge1$ and $v(S)=1$. Put $S=2t$. Since
\[
 G(S)=\frac{(t-1)(2t+1)(4t-1)}{t(2t-1)},\qquad v(G(S))=r,
\]
we get $v(t-1)=r$. The square relation gives $v(\ell G)\ge-1$
as $2\ell G$ is integral. After removing the unit factors
$v(\ell(t-1))\ge-1$ and $v(\ell S)\ge-1$.
For $m>0$ the distance to a simple root of $P$ has order
$(m-2)/3$. Logarithmic differentiation at that root gives
$v(\ell P)\ge-1$ and $v(\partial T)\ge-2/3$. The coefficient
content of $4NP^3-27b^3T^2(T-1)^2$ is two.
When $n>0$, $v(S)=1+n/2$. The coefficient of $\ell S$ in
$\ell j$ is $-2$ plus terms of order at least $v(S)>1$.
As $\ell4$ is integral, $v(\ell S)\ge-k_2$ with $k_2=1$
for even $n$ and $k_2=2$ otherwise.

\smallhead{The $T$-level calculation at three.}
For $n>0$, $v(S)=(n-3)/2$ and $v(\ell S)\ge-1$.
The coefficient content is three. For $n=0$, $T,T-1$ are units,
$T\equiv-1$ in the residue field and
\begin{equation}\label{eq:T3}
                        v(\partial T)\ge-1/2 .
\end{equation}
Indeed if $m>0$, then $v(P)=1+m/3\ge2$. Since
$T(T-1)=P-1$, $(P-3)\ell P/(P-1)\equiv0$.
Thus $\partial P$ is integral and $(2T-1)^2=4P-3$ has order one,
proving \eqref{eq:T3}. If $m=0$, put $S=T+1$, $w=v(S)$.
The order of $S(2S-3)(S-3)$ is $3/2+r$. For $r=0,1$
we have $w=1/2,5/6$, respectively. With $U=3/S$ the expression
$G=S^3(2-U)(1-U)/(T(T-1))$ gives
\[
 \ell G\equiv\frac{SG'}G\ell S
             -\frac{U(3-2U)}{(2-U)(1-U)}\ell3 .
\]
The first coefficient on the right has order $2-2w$, and the
second at least $2-2w$. The left side has order at least $0,-1$,
respectively, by the square relation. In either case
$v(\partial S)\ge-1/2$. For $r\ge2$ one difference $q$ from
the three centres has order $r-1/2>1$, the other two order one.
Factor the latter about the nearest centre. Their relative errors
have positive order, whence $v(\ell q)\ge-1$ and $\partial T$
is integral.

\smallhead{Fourth roots.}
At two use $Y=i(1+Z)/(1-Z)=-i+2i/(1-Z)$ or the expression
obtained by inversion. Here $v(i-1)=1/2$ and $v(\partial i)\ge-1$.
When $v(1-Z)\le1/2$ the distance from a long direction has order
at least $1/2$. If $m=n=0$, sixteen marks on the axes have
$v(Z^{\pm1})=1/4$ with the sign chosen for positive order and
logarithmic order at least $-3$. Thus $v(\partial Y)\ge-7/4$.
The eight remaining marks have $v(1-Z)=1/4$,
$v(\partial T)\ge0$, $v(\partial Z)\ge-2$ and
$v(\partial Y)\ge-3/2$. The extra content is two in total.
For $m>0$ we have $1-Z$ a unit and $v(\partial Z)\ge-8/3$,
so $v(\partial Y)\ge-5/3$.

For $n\ge8$ the sixteen axis marks have derivative order at least
$\min(-1,(n+2)/8-1-k_2)$. Near $T=1$ write
$Z=\omega(1+u)$, $\omega^4=1$. We have
\[
 v(u)=n/2-1,\quad 1-T=-4u(1+3u/2+u^2+u^3/4),\quad
 v(\ell u)\ge-k_2.
\]
For a short flag use a unit multiple of $u/(2+u)$, for a long
one a unit multiple of $u/(1-iu/(1-i))$ or its conjugate.
Since $(1-i)^2=-2i$, $v(\ell(1-i))\ge-2$, and the relative
denominator error has order at least $5/2$. The depths are
$n/2-2,n/2-1$ and the derivative orders are at least the depths
minus $k_2$. The four short marks have content one each, the four
long ones $1/2$ each.

Write $Z_2(h)=G_2(1/2,-h)$, $Z_3(h)=G_3(0,-h)$, and
$J(c,e;u,v)=\isogain{0}(c,e;u)+\isogain{1}(c,e;v)$ for the L24 profile and
the square metric. Directly from these estimates and
\eqref{eq:T3} the following are lower bounds for $g'_p$.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
$p$ & Case & Lower bound\\
\midrule
2 & $m=n=0$ & $2+16Z_2(7/4)+8Z_2(3/2)$\\
 & $m>0$ & $2+24Z_2(5/3)$\\
 & $n=8$ & $6+16Z_2(1)+4(\isogain{0}(2,1;1.095)+\isogain{1}(3,2;1.291))-8\tau$\\
 & $n\ge9$ & $6+16Z_2(13/8)+4(\isogain{0}(2.5,.5;1.643)+\isogain{1}(3.5,1.5;1.037))-9\tau$\\
3 & $n=0$ & $24Z_3(1/2)$\\
 & $n\ge8$ & $3+16Z_3(3/8)+4J(2.5,1.5;1.308,.968)-8\tau$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the axis depth before the change to flags is
$(n-3)/8$, with derivative order at least $-3/8$. The flag
depth is $(n-3)/2$ and the derivative order at least $(n-5)/2$.
In both unbounded rows
$4J(.5,.5;.28,.22)>1.19368>\tau$ pays for each further order.
With $\tau=1.08874$ the table gives
$g'_2>-10.713$ and $g'_3>-5.347$.

\smallhead{Sixth roots.}
At two if $m=n=0$, the axis marks have derivative order at least
$1/6-2=-11/6$. For the remaining twelve,
$v(Z^3-1)=1/2$, $v(\partial Z)\ge-1$, and we may choose short
directions since the signs coincide modulo two. For $m>0$
the derivative order is at least $-5/3$ for all marks.
For $n>0$ the axes give $(0,\min(0,(n+2)/12-3))$ and near
one we have $(n/2,n/2-2)$ by \eqref{eq:flags}. At three if
$n=0$, $1-Z$ is a unit and \eqref{eq:T3} gives
$v(\partial Z)\ge-3/2$. The slope at $[1:1]$ yields
$(1/2,-1)$. If $n>0$, use $[1:1]$ for the axes with
\[
 \left(1/2,\min(-1/2,(n-3)/12-3/2)\right).
\]
The other twelve have depths $(n-6)/2,(n-4)/2$ and derivative
orders at least the depths minus one. Six short flags contribute
content three and the coefficient content gives another three.

Here are the precise weights used on the twelve flags. For a
row marked $G$ integrate the joint estimate. For $I$ the base
order is in parentheses when it differs from the start of the range.
For each order beyond that base add $(.5,.5)$ with weights
$.221,.168$ for eleven and $.209,.159$ for twelve. The sum over
twelve flags exceeds the appropriate $\tau$ per order. Axis bounds
may be frozen at the smallest order in the range.
\begin{center}
\refstepcounter{table}\label{tab:L36}
\textbf{Table \thetable.} Weights for L36 at two and three.\par\smallskip
\small
\begin{tabular}{@{}clll@{}}
\toprule
$p$ & Orders & Rule & Weights in order, short then long\\
\midrule
2 & $m=n=0$ & $G$ & all short, $.234$ for eleven, $.210$ for twelve\\
  & $n=11$ & $G$ & $(2.39,1.095)$\\
  & $n\ge22$ at eleven & $I$ (12) & $(2.5,1.752)$\\
  & $n=12,13,14$ & $G$ & $(2.440,1.208),(2.65,1.35),(2.88,1.55)$\\
  & $n=15,16$ & $G$ & $(3.05,1.72),(3.28,1.91)$\\
  & $n\ge17$ at twelve & $I$ (12) & $(2.362,1.610)$\\
3 & $n=11$ & $G$ & $(.879,.993)$\\
  & $n\ge22$ at eleven & $I$ (11) & $(1.013,1.095)$\\
  & $n\ge12$ at twelve & $I$ & $(1.181,1.208)$\\
\bottomrule
\end{tabular}
\end{center}
At three for $n\ge12$ in the last row we can use $-3/4$
throughout on the axes. At two for $n\ge22$ we use $-1$.
At zero weight throughout the two small primes use the joint
bound, regardless of the rule for the flags.

\subsection{Measuring the square with eighteen marks}\label{sec:local18}

For A18 set $\sigma=1.03564$, $g'_p=g_p-2r\sigma$ and assume
$\full{12}{N}$. For $p\ge5$ the point $W=1$ in
\eqref{eq:a18} gives six flags at $(2r,2r-1)$ if $r>0$.
The weights $.741r,.563r$ give $g'_p\ge0$. All other clusters
admit zero weight without loss by good reduction. At order eleven
the twelve marks above the double pole would have depth $11/12$.
This explains the restriction on this particular use of A18.

\smallhead{At two.}
The following list gives all inputs, including multiplicities.
\begin{enumerate}
\item If $m=n=0$, there is one unit root $W$ and two of order
$-3$ by the Newton polygon. For the unit root
$v(W-1)=2r$ and $v(\ell(W-1))\ge-1$ from the second identity of
\eqref{eq:a18}. At $r=1$ this simple root lies in $\Z_2$ and is
$5\bmod8$. Taking a square root by $1+2t$ gives an unramified
extension, as does the subsequent cube root. Use six short inputs
$G_{2,0}(1,0;.274)$. For $r\ge2$ use $(2r-1,2r-2)$, three
of each type. At $r=2$ use joint weights $1.372,.317$.
Start the isolated estimate at $r=3$ with weights $2.343,1.584$,
and add $(2,2)$ with weights $1.048,.634$ per further unit of $r$.
The six increments sum to more than $2\sigma$.

For each large root set $w=1/(8W)$. Then $w$ is a unit and
$j-1=(1-8w)(1+w)^2/(27w^2)$, with $v(1+w)=r$.
The coefficient of $\ell(1+w)$ is
$-2/w-8(1+w)/(1-8w)$, of order one. The rational logarithmic
contribution and $\ell(j-1)$ are integral. Thus
$v(\ell(1+w))\ge-1$ and $v(\ell W)\ge-1$.
Add $12G_2(0,-3/2)$ for the inverse-axis coordinates.
\item For $m>0$, all three roots have $x=4W-1$ of order
$(m-2)/3$. The equation $x^3/(x+1)=27j/4$ gives
$v(\ell x)\ge-1$. Since $\ell4$ is integral,
$v(\ell W)\ge\min(0,(m-2)/3-1)$. Thus the eighteen marks
have zero-weight inputs $(0,-4/3)$ at $m=3$ and $(0,-2/3)$
at $m\ge6$.
\item For $n>0$ the root of order $n$ has $v(\ell W)\ge-1$.
Its six integral first coefficients give $6G_2(0,0)=69/269$ at
zero weight, since only the third slot contributes, with $T_0=1$
on $1\le z<5/4$ and $R=269/230$. The other two roots have
$vW=-(n+6)/2$. In $j=64W^2(1-1/(4W))^3/27$ the logarithmic
multiplier has order one and $\ell64$ is integral. Thus
$v(\ell W)\ge-k$ with $k=1,2$ for even and odd $n$.
Add $12G_2(0,\min(0,(n+6)/12-1-k))$, using $n=12$ for even
orders and $n=21$ for odd orders at least $21$.
\end{enumerate}
No coefficient content is needed at two. These estimates give
$g'_2\ge-1068/269$.

\smallhead{At three.}
When $n=0$ put $W=1+3t$. All $t$ are integral, and
\[
 j=\frac{(1+4t)^3}{1+3t},\qquad
 j-1=\frac{t(3+8t)^2}{1+3t}.
\]
Write $Z(c,e)=G_3(c,e)$ for this paragraph.
\begin{enumerate}
\item If $r=0$ then $t$ is a unit. If $m>0$ use
$x=1+4t$ and $j=4x^3/(1+3x)$. The multiplier of $\ell x$
has order one, so $v(\ell x)\ge-1$. If $m=0$ use the
multiplier $3t(3+8t)/((1+4t)(1+3t))$ of $\ell t$, also of
order one. In either case $\ell j$ is integral,
$\partial W$ is integral and $v(\partial Z)\ge-1$ for $Z^6=W$.
The differences from $1$ or $-1$ have order $1/3$.
The slope minus one for the first cluster, and $(X+2Y)/Y$ for the
second, give a total lower bound
$3+9(Z(1/6,-7/6)+Z(5/6,-1/2))$, including three from content.
\item If $r=1$, $v(t)=2/3$ and the multiplier
$3(1+4t)^2/((3+8t)(1+3t))$ of $\ell t$ in $\ell(j-1)$
has order $1/3$. Thus $v(\ell t)\ge-4/3$.
With $v(W-1)=5/3$ the contribution is at least
$9/2+9(Z(1/6,-7/6)+Z(7/6,-1/6))$.
\item If $r\ge2$, one root has $v(t)=2r-2$ and two have
$v(t+3/8)=r-1/2$ and $v(t)=1$. Compare orders in the second
identity and use the product of the three roots. At their respective
centres the exponents one and two are units, so the differences
have logarithmic order at least $-1$. Hence $v(\ell(W-1))\ge-1$.
For the latter pair use $6(Z(1/2,-1/2)+Z(3/2,1/2))$.
For the former start with
$3(\isogain{0}(1.5,.5;.473)+\isogain{1}(2.5,1.5;.771))$ at $r=2$ and add
the isolated increments at two specified above, which depend only
on the metric and profile. Add $9/2$ for content.
\item If $n>0$ return to \eqref{eq:a18}. The three orders of
$W$ are $n-3,-(n-3)/2,-(n-3)/2$. Factor out the dominant
powers $W^{-1},W^2$. The logarithmic order of $W$ is at least
$-1$, improving to zero at $n=12$ since $\ell j,\ell27$ are
then integral and the relative errors have order greater than one.
The lower bound is
$3+6Z(1/2,-1/2)+12Z(1/2,e)$,
where $e=(n-3)/12-3/2$ at $n=13,14$, and $e=-1/2$ otherwise.
The initial three is the content of $N(4W-1)^3-27b^3W$.
\end{enumerate}
After subtracting $2r\sigma$ the minimum is at least $-6/269$.
Use the separate bounds whenever $n$ is known.

\subsection{Measuring the cube with sixty marks}\label{sec:local60}

Use the polynomials $P,Q,D_0$ defining B60 in
Section~\ref{sec:maps}. Put
\[
 F=4xP^3+27jQ=D_0^2-27(1-j)Q,\qquad
 e=v(x),\qquad p_0=v(P),\qquad d_0=v(W-1).
\]
At a root of $F$ we have $F'=48P^2D_0/Q$. For a polynomial
$L=\sum a_i z^i$ with rational coefficients vanishing at $z$,
\eqref{eq:diff} gives
\begin{equation}\label{eq:logjet}
 v(\ell z)\ge s_0-1-v(zL'(z)),\qquad s_0=\min_i v(a_i z^i).
\end{equation}
Use either expression for $F$ before taking the minimum.
We again write $g'_p$ for the sum less the target, now $\sigma m$.
At $p\ge5$ the six points of index one above zero have
$(m,m-1)$ for $m>0$. Use isolated weights
$(1.266,.833)m/3$ for eight-full $N$ and $(1.250,.823)m/3$
for eleventh powers. These give $g'_p\ge0$ since the other
derivatives are integral and no pole index exceeds eight.

\smallhead{The table at two.}
Letters $\mathsf A$ through $\mathsf G$ denote the mean of one
short and one long joint gain at two. Each entry in the last two
columns gives the short weight followed, if nonzero, by the long
weight. Row $\mathsf J$ uses only a short flag.
\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
 & $(c,e_{\rm jet})$ & Eight-full & Eleventh powers\\
\midrule
$\mathsf A$ & $(5/2,-1/4)$ & $.641$ & $.636$\\
$\mathsf B$ & $(5/2,0)$ & $.641$ & $.636$\\
$\mathsf C$ & $(11/4,0)$ & $.705$ & $.700$\\
$\mathsf D$ & $(9/4,-1/4)$ & $.577$ & $.573$\\
$\mathsf E$ & $(3/2,-1/2)$ & $.385$ & $.382$\\
$\mathsf F$ & $(2,0)$ & $.513$ & $.509$\\
$\mathsf G$ & $(7/2,3/2)$ & $1.097,.347$ & $1.083,.338$\\
$\mathsf J$ & $(1/2,-1)$ & $.128$ & $.127$\\
\bottomrule
\end{tabular}
\end{center}

If $m>0$ then $F/4$ reduces to $x^4(x+1)^6$. There are
four positive-order roots and six near $-1$. Here
\[
 v(r_\pm)=0,\qquad v(r_\pm+1)=2,\qquad v(r_+-r_-)=7/2 .
\]
The logarithmic coefficients of $r_\pm,r_\pm+1,r_+-r_-$ have
order at least $-2$, using $\xi^2=-2$ and
$r_\pm+1=4(-1\pm\xi)/3$.

First let $e=v(x)>0$. Here $Q,D_0$ are units and $m=2+e+3p_0$.
If $e<2$ then $p_0=e$ and $(m,e)$ is one of
$(3,1/4),(6,1),(9,7/4)$. In \eqref{eq:logjet} we have
$s_0=m$ and $v(xF')=4+3e$, hence $v(\ell x)\ge e-3$.
If $e>2$ then $p_0=2$ and $e=m-8$. Now $s_0=v(xF')=m$,
so $v(\ell x)\ge-1$. If $e=2$, then $m=4+3p_0\ge10$, hence
$m\ge12$ and $p_0>2$. Since $P'$ is a unit,
$l=v(\ell x)<-2$ would imply $v(\partial P)=2+l$.
But $v(\ell Q)\ge\min(0,2+l)$, so taking logarithmic coefficients
of $4xP^3=-27jQ$ gives $v(\partial P)\ge p_0+l>2+l$.

Using $W-1=(r_+-r_-)x/(r_+(r_--x))$ gives $d_0=7/2+e$ and
$v(\ell(W-1))\ge\min(-2,v(\ell x))$. Thus the flag depth is
$5/2+e$ and the first coefficient is integral in all three cases.
For $m\ge12$, exactly one root has $e=m-8$, since the four
positive orders sum to $m-2$ and each is $2$ or $m-8$. Its six
marks have depths at least
$(m-11/2,m-15/2)$, which dominate $(m-9,2(m-9)/3)$.

Now let $Y=x+1$, $t=v(Y)>0$. We have
\[
 P=Y^3+3Y^2+6Y+2=(Y+1)(Y^2+2Y+2)+2Y,\quad Q=3Y^2+8Y+16.
\]
If $t\ge2$ then $p_0=1$, $v(Q)\ge4$, impossible since
$m=2+3p_0-v(Q)\ge3$. Thus $v(Q)=2t$, $v(D_0)=t$.
If $t<1/2$ then $p_0=2t$ and if $t>1/2$ then $p_0=1$.
The possibilities are therefore
\[
 \begin{array}{c|cc}
        &t&p_0\\ \hline
   m=3 &1/4\text{ or }1&1/2\text{ or }1\text{ respectively}\\
   m\ge6&1/2&(m-1)/3 .
 \end{array}
\]
At $m=3$ apply \eqref{eq:logjet} in $Y$.
Here $s_0\ge 2+3p_0$, $v(YF')=4+2p_0$, giving
$v(\ell Y)\ge p_0-3$.
For $m\ge6$ we have $p_0\ge5/3$. The second expression for $P$
shows $v(P')=v(3(Y^2+2Y+2))=3/2$. If $l=v(\ell Y)<-2$ then
$v(\partial P)=2+l$. On the other hand
$v(\ell x)\ge1/2+l$, and the same bound holds for $\ell Q$
by writing
$Q=Y^2(3+8/Y+16/Y^2)$. The two nonconstant terms in parentheses
have orders $5/2$ and $3$, and $v(2\ell Y)=1+l$.
The equation for $P^3$ now yields
$v(\partial P)\ge p_0+1/2+l>2+l$, a contradiction.

Since $r_--x=(r_-+1)-Y$, we obtain $d_0=7/2-t$ and
$v(\ell(W-1))\ge\min(-2,v(\ell Y))$.
For $t=1/4,1,1/2$ the flag depths are $9/4,3/2,2$ and the
derivative lower bounds are $-1/4,-1/2,0$, respectively.
At $m=3$ the multiplicities of $t=1/4,1$ are four and two
since the sum of the orders is $v(F(-1)/4)=3$.
This accounts for every root when $m>0$.

For $m=0$ there are eight roots with $e=-(n+2)/8$ and two
units. Indeed a negative order forces $vP=3e,vQ=2e$ and that
value of $e$, and the product gives the number of negative
orders. A positive order is impossible. A unit root satisfies
$v(x+1)\ge2$ by the preceding formulas in $Y=x+1$,
since $2+3vP-vQ$ would otherwise be positive. Thus $vP=1$
and $vQ=n+5$.

On the eight outer roots,
\[
 d_0=7/2,\qquad
 v(\ell(W-1))\ge\min(-2,-e+v(\ell x)).
\]
For $n>0$ one has $vD_0=e-n/2$, $s_0=2+10e$,
$v(xF')=5+10e$ and hence $v(\ell x)\ge-4$. Use $(5/2,e_*)$
where $e_*=\min(0,(n+2)/8-3/2)$. At $n=8$ improve $e_*$ to
zero by writing
\[
           4x^8(P/x^3)^3/(Q/x^2)=-27j .
\]
The two normalized polynomials are units, and every nonconstant
term has order greater than one. The rational contributions are
integral, including $\ell j$ and $\ell4$. The coefficient of
$\ell x$ has order three by $v(xF')-(2+10e)$. Thus
$v(\ell x)\ge-3$ as required.
At $n=0$ put $R_0=D_0/x$, $S=Q/x^2$. All monomials are
integral and $vR_0=r\ge1$, $vS=0$. With a dot for $x\,d/dx$,
\[
 R_0^2=27(1-j)S,\qquad 2S\dot R_0-R_0\dot S=48P^2/x^2 .
\]
The first relation gives $2S\partial R_0-R_0\partial S$ integral.
The factors $2,R_0$ absorb the possible order-one loss from
rational coefficients in the monomial expansions. The right side
of the second identity has order three, so $v(\ell x)\ge-3$.
Use row $\mathsf A$.

For the two units if $n>0$, the orders of the differences from
$r_\pm$ are $7/2,n+3/2$. Substitute $x=r_{\rm near}+u$ in
$4xP^3=-27jQ$. The constant $P(r_{\rm near})$ has order one
and logarithmic order at least $-2$, as is seen by setting
$z=x+7/3$ in $P=z^3-z^2+10z/3-82/27$. If $v(\ell u)<-2$,
only the factor $u$ in $Q$ could have this low order, a
contradiction. Hence $|vW|=n-2$ and $v(\ell W)\ge-2$.
Here the polynomial in $W$ in \eqref{eq:jten} after clearing $N$
has content at least two.

For the units at $n=0$ write $z=x+7/3$ and
$\rho=4\xi/3$ of order $5/2$. Then
\[
 Q=3z^2+32/3,\quad
 D_0=2z^5-\tfrac{16}3z^4+\tfrac{116}9z^3
          -\tfrac{704}{27}z^2+\tfrac{1681}{81}z-\tfrac{5696}{243}.
\]
Since $vQ=5$ and $vD_0=r+5/2$, we have $vz\ge7/2$.
Now $R_0=D_0/4$ and $S=Q/16$ have monomial orders at least
$3/2,1$, respectively. Again $R_0^2=27(1-j)S$, so
$2S\partial R_0-R_0\partial S$ has order at least $3/2$.
The mod-integral errors multiplied by $2S,R_0$ retain at least
this order, as do the rational logarithmic contributions.
Since $2SR_0'-R_0 S'=48P^2/64$ is a unit, we have
$v(\partial z)\ge3/2$. Thus $u=z/\rho$ has order at least one
and derivative order at least $-1$. In
$W=-(r_-/r_+)(1-u)/(1+u)$ the constant ratio differs from
one by order $7/2$, with integral derivative. The derivative
of the remaining quotient has a factor two, so $\partial W$
is integral. Here $d_0=1$ and $v(Z^3-1)=1/2$, giving
$\mathsf J$.

For example, at $m=3$ the four roots with $v(x)=1/4$ give row
$\mathsf C$. Of the six near $-1$, four have $v(x+1)=1/4$ and
two have $v(x+1)=1$, giving rows $\mathsf D,\mathsf E$.
Each root gives three short and three long marks. Since a table
entry is the mean of the two gains, the three groups contribute
$24\mathsf C,24\mathsf D,12\mathsf E$. We then subtract $3\sigma$.
For $m=6$ we can overcharge by using the same target $9\sigma$
as for $m=9$. For $m\ge12$ the six marks with $e=m-8$ pay
for the increment $\sigma(m-9)$ and are omitted from the base
contribution.
The resulting lower bounds for $g'_2$ are
\begin{equation}\label{eq:B2}
\begin{array}{c|l}
 m=n=0&48\mathsf A+12\mathsf J\\
 m=3&24\mathsf C+24\mathsf D+12\mathsf E-3\sigma\\
 m=6,9&24\mathsf G+36\mathsf F-9\sigma\\
 m\ge12&18\mathsf G+36\mathsf F-9\sigma\\
 n>0&2+48\mathsf B_n+12G_2(0,\min(-3/2,(n-2)/6-3)).
\end{array}
\end{equation}
In the last line $\mathsf B_n$ uses the weights of $\mathsf B$
and the derivative input $e_*$ just proved, including the improvement
at eight. For the eight-full profile
the minimum in \eqref{eq:B2} exceeds $12.507$.

\smallhead{At three.}
Take $v(r_+)=3,v(r_-)=-1$ by switching labels and inverting
$Z,\zeta$ if necessary. Let $z(h)=G_3(1/2,-h)$ and use the
axis rule of Section~\ref{sec:flags}.
When $n=0$ the reduction of $F$ is a multiple of $x^{10}$.
Apart from ties $vQ=\min(e,3)$ and $p_0=\min(3e,1)$.
Suppose $m\ge3$. From $e+3p_0=3+m+v(Q)$ there are two possibilities.
If $e=3+m$, then $p_0=1$, $v(D_0)=v(Q)=3$ and
$s_0=v(xF')=6+m$ in \eqref{eq:logjet}. Thus $v(\ell x)\ge-1$,
$d_0=v(W-1)=m$ and $v(\ell(W-1))\ge-1$. For the six marks, three of each type, the depth
and first-coefficient bounds dominate $(m-3,2(m-3)/3)$. Exactly one such root occurs, since the sum of all ten orders is $6+m$.
The other possibility is $e=1/3$, $p_0=1+m/3$.
Here $v(P')=1$. If $l=v(\ell x)<-4/3$ then
$v(\partial P)=4/3+l$. Since $Q/x=14+3x+27/x$ we get
$v(\ell(Q/x))\ge4/3+l$. We also have $v(\ell j)\ge0$ since the
numerator is a cube and the denominator a unit. The coefficient
of $\ell(27)$ in the logarithmic relation causes no loss since
$27=3^3$. Hence $v(3\ell P)\ge4/3+l$, contrary to
$v(3\ell P)=1+4/3+l-p_0<4/3+l$.
The nine roots with $e=1/3$ give $54z(25/18)$.
The distinguished six have base pairs $(1.5,.5),(2.5,1.5)$
at $m=3$ and contribute content $3/2$. Use isolated weights
$.40,.68$ or $.383,.650$ for the two profiles. The further
increase $(m-3,m-3)$ pays at least $\sigma(m-3)$.

For $m=n=r=0$, $j\equiv-1\bmod3$. One root has $e=3$:
indeed $F(27t)/729$ reduces to $-t-1$. Both $W,W-1$
are unramified units there, so $z(1/2)$ applies.
The other nine have $e=1/3$ by comparing $e+3p_0=3+vQ$
with $2vD_0=3+vQ$. At these roots $vP=1$, $vQ=1/3$.
Use $P^3/27=-j(Q/x)/4$, where $3/P$ is a unit and
$Q/x=14+3x+27/x$ has integral terms. The rational coefficients
give no loss in this equation. The coefficient of $\ell x$ has
order $v(xF')-(3+e)=4/3$, so $v(\ell x)\ge-4/3$
and $z(25/18)$ applies.

For $m=n=0$ and $r>0$ proceed as follows.
Write $v(1-j)=2r$, $r\ge1$. We have
\[
  2v(D_0)=3+v(Q)+2r,\qquad v(D_0)=\min(5e,3)
                                    \quad(e\ne3/5).
\]
Comparing gives $e=5/9$ or $1$ when $r=1$ and $e=3/5$ when
$r\ge2$. In particular $e\ge3$ is impossible. At $r=1$, use
the second expression for $F$ in the definition of $F$.
Then $s_0\ge5+e$ and $v(xF')=3+(5+e)/2$, giving
$v(\ell x)\ge-11/9$ or $-1$ respectively.
For $r\ge2$ we have $v(D_0)=r+9/5>3$. In $D_0/27$ only the
constant and leading terms are units. If $l=v(\ell x)<-1$,
differentiating the integral terms gives
$v(\partial(D_0/27))=l$, since five is a unit.
Yet $v(\ell Q)\ge l$ and $D_0^2=27(1-j)Q$ imply
$v(\ell(D_0/27))\ge l$. Multiplication by the positive-order
factor $D_0/27$ gives a contradiction.

For $e=1/3,5/9,1,3/5$ we have $v(W)=e-3$ and
\[
 W^{-1}=(-r_+/x)\frac{1-x/r_-}{1-r_+/x},
             \qquad v(\ell W)\ge\min(-1,v(\ell x)).
\]
Thus for $r=1$ take $54z(71/54)+6z(7/6)$, the counts following
from the product of the roots. For $r\ge2$ take $60z(11/10)$.

Finally let $n\ge8$. There is a root near $r_+$ with $e=3$,
$vQ=3+n$, $vW=n$. For $8\le n\le12$ the other nine have
$e=(3-n)/9$, $vW=e-3$. In fact $vQ=e$ also at the endpoint
$e=-1$, by $e+3p_0=3-n+vQ$. We have $s_0=10e$,
$v(xF')=1+11e$ and $v(\ell x)\ge-2-e$.
For $n\ge13$ there are eight roots with
$e=(4-n)/8$, $s_0=v(xF')=10e$, $vW=-4$ and
$v(\ell x)\ge-1$. The remaining one near $r_-$ has
$e=-1$, $vQ=n-13$ and $vW=8-n$. These multiplicities follow
by the same order comparison and the sum $6-n$ of the orders.
At the two poles $P(r_\pm)$ has order $1,-3$, respectively.
On factoring out the value at the pole, the remaining relative
terms have positive order. Thus the argument with the nearest
difference gives $v(\ell W)\ge-1$ there. Elsewhere use
$v(\ell W)\ge\min(-1,v(\ell x))$.
For the eight-full comparison take $54z(73/54)+6z(1/2)$.
For eleventh powers use $60z(26/27)$, since $n=11$ or $n\ge22$.

The minimum of these bounds after subtracting $\sigma m$ for
the eight-full profile exceeds $-24.806$. For the other profile
we use the individual rows. The root counts above can also be checked
by taking the lower convex hull of the orders of the coefficients
of the displayed polynomials and their translates. Each segment of
slope $-e$ counts its horizontal length in roots of order $e$.

\section{From local orders to integer bounds}\label{sec:bounds}

\begin{theorem}\label{thm:heights}
Assume $\G$ and the numerical checks below. For a primitive
$a^2+b^3=N$ with $abN\ne0$ the following strict bounds hold.
\[
\begin{array}{ll}
 \full{8}{N}& H<279.5,\\
 N=c^{11}& H<277.3,\quad |b|<2^{134},\quad |c|<3\,175\,000\,000,\\
 \full{12}{N}& H<179,\quad C<2^{222}.
\end{array}
\]
The separate bounds in Tables~\ref{tab:twelve} and~\ref{tab:eleven}
hold with the local conditions specified there. For the first
assertion restricted to $N=\pm c^q$ with $q=8,9,10$ the additional
computation in Appendix~\ref{sec:four} can be omitted.
\end{theorem}

We first use two distinct starting assumptions. Section~\ref{sec:onechain}
shows how to combine them for twelve-full values. To prove $H<h$
we suppose $H\ge h$. The denominator estimate \eqref{eq:den}
then forces $|j|$ to be large. In that range the comparison for
the square or the cube yields a contradiction. To prove the sharper
bound $\lambda<X$ we start over with $\lambda\ge X$, which gives
only $H\ge X$. We use the new lower bound for $|j|$ in
\eqref{eq:den}, now together with the proved upper bound $H<h$.

\subsection{The denominator and the size of the ratio}

Let $k=4$ or $6$ for L24 or L36, and put
$S=\log2$ or $S_1$ respectively. Define
\[
 Q=\max(1,|j|),\quad
 z(J)=3/2+\sqrt{27J/4},\quad
 E_k(J)=2k\log\cosh\left(\frac{\log z(J)}k\right)-\log J .
\]
With the profile and slope $\tau$ from Section~\ref{sec:covers},
let $g'_2,g'_3$ denote the proved lower bounds for the chosen
cases of the Legendre comparison. Then
\begin{align}
 \tau\lambda&\le H+D+E_k(Q),\label{eq:den}\\
 D&=6k(S+\Phi_m)+\log4-g'_2\log2-g'_3\log3 .\notag
\end{align}
Indeed, the leading coefficient in \eqref{eq:legendre} after clearing
denominators is $4N$. Its contribution is $\lambda+\log4$.
Among the six cross-ratios choose $t$ with
$x=|t|\le y=|1-t|\le1$ by permuting the three side lengths
$1,|t|,|1-t|$. Since $|P|\ge1-x$,
\[
 |j|\ge\frac{4(1-x)^3}{27x^2},\qquad 1/x\le z(Q)
\]
using $(1-x)^{3/2}\ge1-3x/2$. Let $u=-\log x$, $v=-\log y$.
After pairing inverses, the archimedean excess above $6kS$ is
\[
 k\bigl(\log\cosh(u/k)+\log\cosh(v/k)+\log\cosh((u-v)/k)\bigr)
 \le 2k\log\cosh(u/k)
\]
by convexity on $0\le v\le u$. Now $\lambda+\log Q\le H$,
giving \eqref{eq:den}. The function $E_k$ is decreasing, since the
derivative of the first term with respect to $\log z$ is less
than two and $d\log z/d\log J<1/2$.

This last dependence on $Q$ is useful. Suppose $H\ge h$ and
$Q\ge J$, initially $J=1$. Since $\tau>1$,
\begin{equation}\label{eq:raise}
 \log(1+|j|)\ge H-\lambda\ge h-\frac{h+D+E_k(J)}{\tau}.
\end{equation}
If the right side exceeds $\log(1+J')$, we may repeat with $J'$.
The two uses of this procedure below start from different $h$.

\subsection{The square at infinity}

Assume $\full{12}{N}$. In this paragraph use the profile, slope
$\sigma$ and local excesses $g'_p$ of A18. For $|j|>J\ge100$
set $v=1/(25J)$. On both circles of radii $v,1$ the term $27jW$
dominates $(4W-1)^3$ in \eqref{eq:a18}. By Rouch\'e's theorem
one root has $(1-4v)^3/(27|j|)\le|W_s|\le v$.
Both other roots have modulus at least $(27J/125)^{1/2}$ and
the product of their moduli is $1/(64|W_s|)$. The finite part,
before the content transferred to $g'_p$, is $\lambda+\log64$.
The infinite part is
$\tfrac{18}4\log3+3\sum_W\log(1+|W|^{1/3})$.
Extracting $\log|W|$ for each of the two large roots yields
\begin{align}
 \sigma\log A&\le\log B+K_A+e_A(J),\label{eq:square}\\
 K_A&=\tfrac{15}2\log3+18\Phi_m-g'_2\log2-g'_3\log3,\notag\\
 e_A(J)&=3\log(1+v^{1/3})+
 6\log\big(1+(125/(27J))^{1/6}\big)-3\log(1-4v).\notag
\end{align}
Here $\log A\ge H+\log(1-1/J)$ since $|A-B|\le C$.
For twelve-full values the unrestricted constants satisfy
$D<28.429$ and $K_A<6.244$. We give the calculation, since these
are the only costs needed for the first entry in
Table~\ref{tab:twelve}.

\smallhead{From the local rows to the two costs.}
Write $\mu(l,h)=1/l-1/h$. For L36 the profile has $R=275/228$.
At two with $n=0$, the two alternatives $m=0$ and $m>0$ give
the respective lower bounds
\begin{align*}
 24G_2(0,-11/6)+12G_{2,0}(1/2,-1;.210)&>-7.92804,\\
 2+36G_2(0,-5/3)&=-7.6 .
\end{align*}
The $2$ is the coefficient content. The two zero-weight gains are
$-107/330$ and $-4/15$. For the short direction of weight $w=.210$
the three successive integrands before flag cost, with measure
$dz/z^2$, are $3/8,wz/2,-1/2$. Hence
\[
 R\,G_{2,0}(1/2,-1;w)
 =\tfrac38\mu(1,19/16)+\tfrac w2\log(24/19)
                  -\tfrac12\mu(3/2,2)-wS_0.
\]
At three with $n=0$ use $36G_3(1/2,-1)=36(-421/1650)>-9.18546$.
For $n>0$, Table~\ref{tab:L36} gives lower bounds exceeding
$-6.351$ at two and $-5.869$ at three. Thus the first alternatives
at both primes suffice for the unrestricted cost.

For A18, $R=269/230$. At two the smallest lower bound occurs at
$m=3$. The first two slots contribute $-5/6$ on $[23/20,2)$
and zero elsewhere. The third adds $1/4$ on $[1,5/4)$. At three
the minimum occurs at $r=n=0$. The two calculations give
\begin{align*}
18G_2(0,-4/3)
  &=\frac{18}{R}\{\tfrac14\mu(1,5/4)-\tfrac56\mu(23/20,2)\}
       =-\frac{1068}{269},\\
3+9\{G_3(1/6,-7/6)+G_3(5/6,-1/2)\}
  &=3+9\left(-\frac{461}{1614}-\frac{27}{538}\right)
       =-\frac6{269}.
\end{align*}
For example, the four intervals at three have endpoints
$1,23/20,5/3,2,3$. The integrands on them are
$(1/18,-5/6,-7/6,0)$ and $(5/18,-1/6,-1/2,0)$, respectively.
The initial $3$ is the extra coordinate content.
With $\Gamma>2.41509$ the fixed constants satisfy
$\Phi_m<-.30302110$ for L36 and $\Phi_m<-.26516925$ for A18.
Using the local gains before rounding in
\eqref{eq:den} and \eqref{eq:square} gives
$D<28.428244$ and $K_A<6.243025$.

\subsection{The cube at infinity}

For B60 denote the corresponding excesses by $g'_p$ and put
\[
 K_B=60(S_1+\Phi_m)-6\log2+\log(4\cdot9^8)-g'_2\log2-g'_3\log3 .
\]
The outer coefficients of $H_0$ in \eqref{eq:jten} have modulus
$81$ and the two others have modulus less than $3560$.
We have $|\alpha|=|\beta|=9$. For positive $x\ne1$ set
\[
 \mathcal R(x)=\frac{(1+x)(81+3560x+3560x^2+81x^3)^3}
                          {4x(9|1-x|)^8}.
\]
If $0<u<1/r<1<r<1/u$ and $\mathcal R$ at the four endpoints
$u,1/r,r,1/u$ is less than $J<|j|$, then on the corresponding
circles $4jWD(W)^8$ dominates $(1-W)H_0(W)^3$.
Thus there is one small root, one large root, and eight in the
middle annulus. The rationality of $j$ makes the root set invariant
under $W\mapsto1/\bar W$. The two outer roots are exchanged and the
eight middle moduli have product one.

The leading coefficient contributes $\lambda+3\log81$.
The small and large roots contribute at most
$6\log(1+u^{1/3})+\log|W_{\rm large}|$ in the variable part of
the infinite norm. Divide \eqref{eq:jten} for the large root
by the leading powers of $W$. It gives
\begin{align*}
 |W_{\rm large}|&\le\frac{4\cdot9^8|j|}{81^3}
            \frac{(1+u)^8}{(1-u)(1-3560(u+u^2)/81-u^3)^3},\\
 e_{\rm out}(u)&=6\log(1+u^{1/3})+
 \log\frac{(1+u)^8}{(1-u)(1-3560(u+u^2)/81-u^3)^3}.
\end{align*}
The denominator factors used here are positive for the chosen $u$.
After extraction of the eight constant terms $3\log2$ the middle
contribution is
\[
 e_{\rm mid}=3\sum_{\rm middle}\log\cosh(\log|W|/6)
                           \le(\log r)^2/3.
\]
Consequently
\begin{equation}\label{eq:largeB}
 (\sigma-1)\log B\le K_B+e_{\rm out}(u)+e_{\rm mid},\qquad
 H\le\log B+\log(1+1/J).
\end{equation}
At eleven we can use $u=1/(100J)$ and the circle bound alone.
The estimates hold at all complex embeddings, since conjugating
$\xi$ exchanges the two poles and inverts $W$.

\smallhead{Keeping all eight branches at once.}
For the eight-full bound we use the common analytic expansion of
the middle roots. Under $H\ge279.5$ we have $D<20.593$.
The successive values in \eqref{eq:raise} can be taken as
$1,27,190,380,450$. For $J=450$ take $u=1/144000$.
Then $\mathcal R(u)=\mathcal R(1/u)<444.880$.
Put $y=1/x$ in the degree-ten map and let
\[
 t^8=-4/(81j),\qquad
 y=t\left(\frac{(1+6y+15y^2+12y^3)^3}
                      {1+14y/3+9y^2}\right)^{1/8}.
\]
Take the branch $y=t+O(t^2)$ at zero. The only branch values
of the rational map are $0,1,\infty$ by its derivative.
On $0<|t|\le .67$ we have $|j|>1$. Continuation is single valued
because the substitution kills the order-eight monodromy at zero.
Moreover
$4/(81\cdot .67^8)>\max(1,\mathcal R(.01),\mathcal R(100))$.
All eight branches tend to $W=r_-/r_+$ as $t\to0$, a point of
modulus one. The same circle argument, valid also for complex $j$,
therefore keeps these branches in $.01<|W|<100$. In particular
\[
 L(t)=\log\frac{1-r_+y(t)}{1-r_-y(t)}=\sum_{k\ge1}c_kt^k,\qquad
 L(0)=0,\qquad \Re L(t)=\log|W|
\]
is analytic on this disc. The constant $r_-/r_+$ in $W$ has
modulus one. Fourier coefficients of $\Re L$ on the boundary give
$|c_k|\le2\log(100)/.67^k$. For $1\le k\le15$ Lagrange inversion
gives the exact expression
\[
 c_k=\frac{-8\sqrt{-2}}{3k}
 [y^{k-1}](1+6y+15y^2+12y^3)^{3k/8}
                    (1+14y/3+9y^2)^{-1-k/8}.
\]
For $0\le i<8$ let $d_i$ be the sum of the absolute values
$|c_kt^k|$ for $k\le15$, $k\equiv i\bmod8$, plus
$2\log(100)(|t|/.67)^{16+i}/(1-(|t|/.67)^8)$.
Use the eight arguments $\omega t$, $\omega^8=1$.
Orthogonality of these characters and $\log\cosh x\le x^2/2$ give
\[
 e_{\rm mid}\le\frac1{24}\sum_{\omega^8=1}(\Re L(\omega t))^2
 \le\frac{2d_0^2+2d_4^2+\sum_{i=1}^3(d_i+d_{8-i})^2}{6}.
\]
With $|t|\le(4/(81J))^{1/8}$ the two errors sum to less than
$.36834$, of which the middle part is less than $.253969$.
Equation~\eqref{eq:largeB} gives $H<279.497$, a contradiction.
It is the starting value $279.5$ that bounds all solutions.

\subsection{The sharp cutoffs used in the searches}\label{sec:sharp}

\smallhead{A worked entry.}
Take the first cell of Table~\ref{tab:twelve}. In fact the rounded
bounds $D<28.429$ and $K_A<6.244$ suffice for this cell even
without conditions at two or three. Suppose first that $H\ge179$.
Starting with $J=1$, the right side of \eqref{eq:raise} exceeds
$\log(1+2^{29})$. Use $J=2^{29}$ in the same inequality to obtain
$|j|>2^{37}$. Equation~\eqref{eq:square} with $J=2^{37}$ gives
\[
 H\le\frac{K_A+e_A(J)-\sigma\log(1-1/J)}{\sigma-1}
      <178.201 .
\]
Thus $H<179$. The inequality $|j|>2^{37}$ was a consequence of
the discarded hypothesis.

Now suppose $\lambda\ge X=222\log2$. With $h=X$ and $J=1$,
\eqref{eq:raise} gives $|j|>2^{21}$. This already suffices, since
\[
           \tau X-179-28.429-E_6(2^{21})>.279 .
\]
It contradicts \eqref{eq:den}. This proves $C<2^{222}$, a
stronger restriction on $C$ than $H<179$ alone. The arithmetic
of both starts can be checked separately with \file{examples.py}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:heights}]
For each choice of the local conditions in the next two tables
use the indicated lower bounds for the local excesses. Take minima
only over alternatives left open by that choice. For twelve-full
values the L36 bound uses only whether $n$ vanishes at two and at
three. For instance at two use the minimum of the first two
possibilities for $n=0$ and the minimum over all positive orders
otherwise. A18 retains the indicated order, with the even orders
all charged at twelve. At eleven the order in $C$ is eleven times
the order in $c$.

Use $h$ from an entry and iterate \eqref{eq:raise}. For twelve-full
values check that $J\ge100$ and
\[
 (\sigma-1)h>K_A+e_A(J)-\sigma\log(1-1/J).
\]
For eleventh powers check $J\ge1000$ and
\[
 (\sigma-1)\bigl(h-\log(1+1/J)\bigr)>
       K_B+e_{\rm out}(1/(100J))+(\log r)^2/3 .
\]
For the middle radius, $J\ge1000$ alone does not justify
starting at $r=2$. In all thirty cases the preceding iteration
in \file{audit/rows.py} gives $J>10^{12}$, while
$\mathcal R(2)=\mathcal R(1/2)<93891$. Starting at $r=2$,
halve $r-1$ at most 24 times, stopping before any failed test.
Then bisect between one and the last valid radius twelve times,
retaining a valid upper endpoint.
Check both reciprocal radii directly. These strict tests give $H<h$.

For the second bound let $X$ be $k\log2$ for a twelve-full entry
$h/k$, or $11\log(10^6u)$ for an eleven entry $h/u/b_0$.
If $\lambda\ge X$, use \eqref{eq:raise} again starting with
$H\ge X$ and $Q\ge1$. Call the new lower bound $J_X$.
The final test is
\[
                  \tau X>h+D+E_6(J_X).
\]
The first bound $J$ need not be valid at the second start. This
second test, with \eqref{eq:den}, proves $\lambda<X$.
For eleven also check $h<3b_0\log2$ and
$8(10^6u)^{11}<2^{3b_0}$ for the lattice stage.

Here are details sufficient to repeat the numerical part.
For each use of \eqref{eq:raise} put $a=J$, $b=2J$.
Double $b$ until $\log(1+b)$ no longer lies below the lower
bound in that equation, retaining the last successful $a$.
Bisect in integers nine times and take the successful lower endpoint.
Stop after eight applications or when there is no increase.
Each update is checked with the logarithmic enclosures of
Section~\ref{sec:costs}. The least differences between $h$ and
the upper bound obtained on the branch $H\ge h$ exceed $.5752$
at twelve and $.00439$ at eleven. The least differences in the
last test for $X$ exceed $.0687$ and $.00263$ respectively.
Before combining identical columns there are $7\cdot5=35$ cases
at twelve and $5\cdot6=30$ at eleven. All $65$ cases are checked.
In Table~\ref{tab:twelve} the orders $12$ and $\ge15$ at three
give the same bounds. In Table~\ref{tab:eleven} this happens for
$j_0=0,2$. Thus the two tables display $28$ and $25$ cells. The direct circle test at eleven
avoids the power series used at eight.
\end{proof}

\begin{table}[!htbp]
\centering
\caption{Bounds on $H$ and $|N|$ for twelve-full values. A cell
$h/k$ records $H<h$ and $|N|<2^k$. Rows and columns give the
orders in $|N|$ at two and three.}
\label{tab:twelve}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
$v_2$ against $v_3$ & 0 & 12 or $\ge15$ & 13 & 14\\
\midrule
0 & 179 / 222 & 131 / 166 & 145 / 181 & 137 / 172 \\
positive even & 119 / 157 & 92 / 125 & 98 / 131 & 95 / 128 \\
13 & 158 / 198 & 116 / 149 & 127 / 160 & 121 / 154 \\
15 & 148 / 187 & 109 / 141 & 119 / 152 & 114 / 147 \\
17 & 140 / 178 & 105 / 138 & 113 / 146 & 109 / 141 \\
19 & 133 / 171 & 100 / 132 & 107 / 140 & 105 / 138 \\
odd $\ge21$ & 126 / 164 & 98 / 131 & 102 / 135 & 100 / 132 \\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Bounds for eleventh powers. Each cell $h/u/b_0$ gives $H<h$,
$|c|<10^6u$, $|b|<2^{b_0}$.}
\label{tab:eleven}
\begingroup\small\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
$i$ against $j_0$ & 0 or 2 & 1 & 3 & 4 & 5\\
\midrule
0 & 277.3\,/\,3175\,/\,134 & 276.4\,/\,2976\,/\,133 & 249.7\,/\,432\,/\,121 & 230.8\,/\,78\,/\,111 & 230.8\,/\,56\,/\,111 \\
1 & 272.2\,/\,2164\,/\,131 & 271.3\,/\,2029\,/\,131 & 244.6\,/\,295\,/\,118 & 225.7\,/\,54\,/\,109 & 225.7\,/\,39\,/\,109 \\
2 & 261.3\,/\,984\,/\,126 & 260.3\,/\,915\,/\,126 & 233.7\,/\,134\,/\,113 & 214.8\,/\,25\,/\,104 & 214.8\,/\,18\,/\,104 \\
3 & 261.9\,/\,946\,/\,126 & 260.9\,/\,880\,/\,126 & 234.3\,/\,129\,/\,113 & 215.4\,/\,24\,/\,104 & 215.4\,/\,17\,/\,104 \\
4 & 261.9\,/\,668\,/\,126 & 260.9\,/\,622\,/\,126 & 234.3\,/\,91\,/\,113 & 215.4\,/\,17\,/\,104 & 215.4\,/\,12\,/\,104 \\
\bottomrule
\end{tabular*}
\endgroup
\capline{At two, $i=0,1,2,3,4$ denotes $bc$ odd,
$2\parallel b$, $4\mid b$, $2\parallel c$, $4\mid c$, respectively.
At three, $j_0=0,1,2,3,4,5$ denotes $3\nmid abc$,
$3\mid b$, $3\parallel a$, $9\mid a$, $3\parallel c$,
$9\mid c$, respectively.}
\end{table}

\subsection{One iteration for both bounds at twelve}\label{sec:onechain}

There is a shorter way to check Table~\ref{tab:twelve}. It uses
the same spectral estimates but changes the induction. For $|N|>1$ write
$\ell=\log2$ and suppose that at least one bound fails, that is,
\[
                 H\ge h\qquad\text{or}\qquad\lambda\ge k\ell .
\]
Keep a lower bound $H-\lambda\ge q\ell$ with $q$ a nonnegative
integer, starting with zero.
Put $J_q=\max(1,2^q-1)$. Then $Q\ge J_q$. When $q>0$, we even
have $|j|>2^q-1$, since $H-\lambda\le\log(1+|j|)$ and $|j|$
has reduced denominator $|N|>1$.

Let $d_q$ bound $D+E_6(J_q)$ from above. From
$\tau\lambda\le H+d_q$ we get
\[
 H-\lambda\ge\min\left\{
       \frac{(\tau-1)h-d_q}{\tau},\
       (\tau-1)k\ell-d_q\right\}.
\]
The first term uses $H\ge h$, the second uses $\lambda\ge k\ell$.
Choose any next integer $r>q$ with $r\ell$ below this minimum.
At a final level with $J_q\ge100$ put
$a_q\ge K_A+e_A(J_q)-\sigma\log(1-1/J_q)$.
The two tests
\[
       a_q<(\sigma-1)h,\qquad h+d_q<\tau k\ell
\]
exclude both alternatives. Indeed \eqref{eq:square} gives
$(\sigma-1)H\le a_q$, hence $H<h$, and \eqref{eq:den}
then gives $\lambda<k\ell$.

For the first entry one can use
\[
\begin{array}{c|ccc}
 q & 0 & 28 & 37\\ \hline
 d_q &28.75683&22.35894&22.14093
\end{array}
       \qquad a_{37}=6.35010 .
\]
The program \file{audit/dyadic.py} uses \file{audit/rows.py}
to produce these data in at most four steps per entry.
The check in \file{cells12.py} integrates lower bounds on subintervals.
From the two comparisons at the rounded costs, Lean verifies each step
and both cutoffs using $.69314<\ell<.69315$ (Appendix~\ref{sec:records}).

\Needspace{.37\textheight}
\section{A common cubic descent}\label{sec:cubic}

We now prove Theorem~\ref{thm:tail} and its analogue for $N=c^{11}$.
Throughout this section $a>0$, $bN\ne0$ and $\gcd(b,N)=1$.
The symbol $C$ in this section denotes a cubic coefficient.
The two inputs to the descent are
\[
\begin{array}{c|cc}
 &d&m\\ \hline
 \full{12}{N}&\text{signed squarefree part of }N&\sqrt{N/d}\\
 N=c^{11}&c&|c|^5
\end{array}
\qquad N=dm^2,\quad m>0.
\]
For every solution we must exhibit at least one representative
that survives all subsequent tests. Proposition~\ref{prop:represent}
makes a shortest vector the first basis column. One of the exclusions
at eleven will require this choice. In that branch $d=c$ need not
be squarefree, and Lemma~\ref{lem:noroot} rules out a zero leading
coefficient. For twelve-full values we retain the forms with zero
leading coefficient. The searches use the same local directions in
Lemma~\ref{lem:directions}.

For the first row there is a useful equivalence. Let $k\ge2$
and let $s$ be the least odd integer at least $k$. Then
$\full{k}{N}$ holds if and only if there is a pair
$(d,u)\in(\Z\setminus\{0\})\times\Z_{>0}$ satisfying
\begin{equation}\label{eq:odd}
\begin{gathered}
 N=d^s u^2,\qquad d\text{ signed squarefree},\\
 v_p(u)=0\ \text{or}\ v_p(u)\ge\lceil k/2\rceil
                    \qquad\text{for every prime }p\nmid d .
\end{gathered}
\end{equation}
Indeed the prime divisors of $d$ are exactly the primes of odd
order in $N$. Their orders must be at least $s$. The other orders
are even. This proves both directions and uniqueness. Thus for
$k=12$ we have $m=|d|^6u$, and Table~\ref{tab:twelve} gives
\[
 |d|^{13}\le |N|<2^{222},\qquad |d|\le138250.
\]
This explains why lowering an order threshold from thirteen to
twelve keeps the same exponent in the bound on the squarefree part.

\subsection{Integral representatives}

For a binary cubic with integral polarized coefficients write
\[
\begin{aligned}
 F&=AX^3+3BX^2Y+3CXY^2+DY^3,\\
 U&=B^2-AC,\quad V=AD-BC,\quad L=C^2-BD,\\
 H_F&=UX^2-VXY+LY^2,\quad
 E_F=-\tfrac13\det(\nabla F,\nabla H_F),\qquad
 \Delta_F=V^2-4UL .
\end{aligned}
\]
Here $H_F$ is $-1/36$ times the determinant of second derivatives,
and $\disc F=-27\Delta_F$. Under a matrix $T$ acting on the right
by composition, $H_F$ and $E_F$ are composed with $T$ and multiplied
by $(\det T)^2$ and $(\det T)^3$ respectively. Expansion at the first
column, then substitution of an arbitrary column, gives
\begin{equation}\label{eq:cubrel}
 E_F(1,0)=2BU+AV,\qquad E_F^2=4H_F^3+\Delta_F F^2 .
\end{equation}
In particular $E_F$ has integral polarized coefficients.

\begin{prop}[Finite representatives]\label{prop:represent}
For each such solution of $a^2+b^3=dm^2$ there exist a binary
cubic $F$ with integral polarized coefficients and $\Delta_F=4d$,
and a primitive column $z\in\Z^2$, such that
\begin{equation}\label{eq:target}
    F(z)=m,\qquad H_F(z)=-b,\qquad |E_F(z)|=2a.
\end{equation}
They may be chosen with
\begin{align}
  &27A^4\le256|d|,\qquad 3U^2\le4|d|,\label{eq:cubreduce}\\
  &\text{either }\quad A>0,\quad 0\le 2B\le A,\qquad
    \text{or }\quad A=0,\quad B>0,\quad 0\le C\le B.\notag
\end{align}
The first basis column may at the same time be taken shortest for
the real quadratic form $Q$ constructed below.
\end{prop}

\begin{proof}
Choose $r\equiv a/b\bmod m^2$, possible since $(b,N)=1$. Set
\[
 f=X^3+3bXY^2-2aY^3,\qquad F(X,Y)=m^{-2}f(mX+rY,Y).
\]
Before changing the basis the coefficients are
\[
 A=m,\quad B=r,\quad C=(r^2+b)/m,\quad
 D=(r^3+3br-2a)/m^2 .
\]
We have $m\mid C$. At $p\mid m$ substitution of $a/b$ into $f(X,1)$
and its derivative gives $aN/b^3,3N/b^2$. Taylor expansion shows
$D\in\Z$ and $D\equiv ad/b^3\bmod m^2$. The discriminant of $f$ is
$-108N$, so that of $F$ is $-108N/m^2$. We have $U=-b$ and
$2BU+AV=-2a$. The three conditions in \eqref{eq:target} persist
under any unimodular substitution, with the inverse substitution on $z$.

Here is a real reduction valid even for reducible $f$. Write
$\epsilon=\sgn d$, $t=|d|^{1/6}$. Take any real root $\rho$ of
$f(X,1)$. Put $D_*=\rho^2+b$. Then
$D_*^2(\rho^2+4b)=4N\ne0$. Put
\[
 L_*=mX+(r-\rho)Y,\qquad T_*=Y+\rho L_* /(2D_*),\qquad
 P=\left(\frac{\epsilon t^2L_*}{D_*},\frac{D_*T_*}{mt}\right).
\]
Completing the square gives
\[
 F=\frac{dL_*^3}{D_*^3}+\frac{3D_*L_*T_*^2}{m^2}
   =F_\epsilon\circ P,\qquad
 F_\epsilon(X,Y)=X^3+3\epsilon XY^2,\quad |\det P|=t .
\]
Write $P_*=tP$ and $Q(l)=\|P_*l\|^2$. We continue to use these
letters after composing with an integral change of basis. Thus
$|\det P_*|=\sqrt{|d|}$. In the coordinates $(X,Y)=P_*l$,
\begin{equation}\label{eq:metricC}
 H_F(l)=Y^2-\epsilon X^2,\qquad
 \sqrt{|d|}\, F(l)=X^3+3\epsilon XY^2,\qquad
 Q(l)\le |H_F(l)|+2(|d|F(l)^2)^{1/3}.
\end{equation}
For the last bound use $Q=H_F$ if $d<0$, and
$|X^3+3XY^2|\ge|X|^3$ otherwise.

A shortest nonzero vector of $P_*\Z^2$ is primitive in this lattice.
Complete it to a basis and reduce the projection of the second
vector onto the first to at most half the length of the first.
By the area formula its first squared length is at most
$2\sqrt{|d|/3}$. Choose this first column. We have $|U|\le Q(e_1)$
and $|d|A^2\le2Q(e_1)^3$, since for the positive sign
$\max_{0\le v\le1}v(3-2v)^2=2$, and for the negative sign one can
use the triple angle identity. This gives \eqref{eq:cubreduce}.
If $A\ne0$, change signs and shear the second column to reduce $B$
modulo $A$. If $A=0$, then $B\ne0$ and a shear adds $2B$ times
the shear parameter to $C$. The signs can be chosen to give the
second range. Neither operation changes the length of the first column.
\end{proof}

\subsection{A rational root and a second comparison}\label{sec:root}

If $A=0$, the first basis vector is a projective root of $F$.
The invertible rational substitution in Proposition~\ref{prop:represent}
takes it back to a root of $f$. This possibility leads to a second
application of the spectral comparison. For any root $s$ of $f(X,1)$ put
\[
 P_1=s^2+b,\qquad S_1'=s^2+4b,\qquad W=S_1'/(4P_1).
\]
Then
\begin{equation}\label{eq:ps}
 P_1^2S_1'=4N,\qquad 4P_1-S_1'=3s^2,\qquad
 \frac{(4W-1)^3}{27W}=\frac{b^3}{N},\qquad
 s=\frac{2a(4W-1)}{b(8W+1)} .
\end{equation}
All denominators are nonzero since $abN\ne0$. Thus the three points
of the map before the sixth root in A18 correspond equivariantly to
the three nonzero points of order two on $Y^2=f(X,1)$. Also
\[
 w(T)=-\frac{(T-1)^2}{4T},\qquad
 \frac{(4w(T)-1)^3}{27w(T)}
       =\frac{4(T^2-T+1)^3}{27T^2(T-1)^2}.
\]
This last expression occurs in L36. A rational $W$ need not give a
rational mark. It does let us choose between $W$ and $1/W$ over the
ground field and apply the comparison to a smaller fibre.

\begin{lemma}\label{lem:noroot}
Assume $\G$ and let $N=c^{11}$. The cubic $f$ has no rational
projective root. In particular the case $A=0$ of
Proposition~\ref{prop:represent} does not occur.
\end{lemma}
\begin{proof}
The monic polynomial would have an integral root $s\ne0$.
If $b$ were even, $s$ would be even and $a$ odd, contradicting
$2a=s(s^2+3b)$ modulo four. Thus $b$ is odd and $(s,b)=1$.
From $S_1'-P_1=3b$ we have $h=(P_1,S_1')=1$ or $3$. Put
\[
 k=\begin{cases}4&2\mid s,\\1&2\nmid s,\end{cases}\qquad
 I=4P_1/(kh),\qquad J=S_1'/(kh),\qquad I-J=(3/h)R^2,\quad R=s/\sqrt k.
\]
The integers $I,J$ are coprime. Order $I,-J$ as $U_0,V_0$ with
$|U_0|>|V_0|$. Equality would give two units with sum two, impossible.
Set $W_0=U_0+V_0$. At $p\ge5$ the positive orders in $U_0,V_0$
are multiples of eleven by \eqref{eq:ps}, and those in $W_0$ are
at least two. At two, if $k=4$ then $I$ is odd and
$v_2(J)=11v_2(c)$. If $k=1$ then $J$ is odd and
$v_2(I)=3+11v_2(c)/2$. At three, if $h=1$ both are units.
If $h=3$ the smaller order in $P_1,S_1'$ is one. The positive
order after division is either $(11v_3(c)-3)/2$ in $I$ or
$11v_3(c)-3$ in $J$.

Use the twelve marks $P_Z$ given by
\begin{equation}\label{eq:12cover}
 V_0(Z^6-1)^2=4U_0 Z^6,\qquad
 Z^3=T=t+u,\quad t^2=W_0/V_0,\quad u^2=U_0/V_0 .
\end{equation}
The four sign choices give $2t=T+T^{-1}$ and $2u=T-T^{-1}$.
In the two orientations $w(Z^6)$ is $W$ or $1/W$. A rational
mark would give $|Z|=1$ and $U_0/V_0\in[-1,0]$, excluded.
Take the profile $m(1.372,3.886,4.26)$. Put $r_0=|U_0/V_0|$,
$K_0=729/125>3+2\sqrt2$. We have
$|\log|Z||\le\log(K_0r_0)/6$ since
$|T|^{\pm1}\le\sqrt{1+r_0}+\sqrt{r_0}$. The product of the
twelve roots is one. The sum of the archimedean terms is at most
$12S_1+6\log\cosh(\log(K_0r_0)/6)$. Use
$|(\log\cosh)'|\le1$ for the part involving $\log r_0$, then
$\log\cosh x\le x^2/2$. After adding $\log|V_0|$ the bound,
including the fixed spectral constants, is
\[
  \log|U_0|+A_0,\qquad
  A_0=12(S_1+\Phi_m)+\log^2(K_0)/12<3.57659 .
\]
We include the coefficient content $\min(v_2(V_0),2)$ in the gain
at two, and the coordinate contents at three.

Take $\sigma=1.32255$. At $p\ge5$ with $n=v_p(U_0)>0$ we obtain
six short and six long flags with depth $n/2$ and derivative order
at least $n/2-1$. For $n=11$ use the isolated weights $2.390,1.816$.
The sum exceeds $11\sigma$. For every further unit of order add
$(1/2,1/2)$ with weights $.221,.168$, gaining more than $1.38543$.
If $p\mid V_0$ the small axis has depth at least $11/6$, and in
the remaining cases $u$ is unramified and the derivative of $t$
is integral. All these cases cost zero at zero weight.

For the precise local argument, when $v(U_0)=n>0$ we have
$n/2>v(2)$. There are two $T$ near each $\epsilon=\pm1$.
Writing $D=T-\epsilon$, we have $u=D(1-D/(2T))$,
$v(D)=n/2$. The factor in parentheses has a positive-order
correction. A bound $v(\ell u)\ge-j$ with $j\ge1$ gives
$v(\ell D)\ge-j$. Indeed if it failed, the coefficient of the
correction would have strictly greater order than $\ell D$.
For $v(V_0)=n>0$ take the small one of $T,T^{-1}$, say $T_0$.
It has order $n/2-v(2)$, and $2u=\pm(1-T_0^2)/T_0$ gives
$v(\ell T_0)\ge-j$ by the same reasoning.
Here $j=1$ at odd primes and $j=2$ suffices at two.

The following are upper bounds for the shortfall from
$\sigma v(U_0)$ after including contents, calculated by
Section~\ref{sec:costs}. The last row uses six of each type with
the two indicated depths, and derivative order one less.
\begin{center}
\small
\begin{tabular}{@{}llcllr@{}}
\toprule
$p$ & Condition & Rule & $(c,e)$ or depths & Weights & Shortfall\\
\midrule
2 & $U_0,V_0$ units & $G$ & $(0,-1)$ & $0$ & $.963$\\
  & $v(V_0)\ge3$ & $G$ & $(0,-11/6)$ & $0$ & $2.775$\\
  & $v(U_0)=3$ & $G$ & $(1.5,-.5)$ & $.704,0$ & $2.267$\\
  & $v(U_0)\ge11$ & $I$ & $(5.5,3.5)$ & $2.264,1.533$ & $2.039$\\
3 & $U_0$ unit & $G$ & $(0,-1)$ & $0$ & $3.758$\\
  & $v(U_0)\ge4$ & $I$ & $.5,1.5$ & $.379,.240$ & $2.766$\\
\bottomrule
\end{tabular}
\end{center}
In the isolated rows add the increments above for higher orders.
At two with both units, $R$ is even and $t$ is $R$ times a square
root of a unit. Thus $t$ has integral derivative and $u$ has
derivative order at least $-1$. At the small axis over two use
$(n-2)/6-2\ge-11/6$. Over three the corresponding axis bound in
the hexagonal chart is $\min(-1/2,n/6-3/2)\ge-1$.
With both units at three, $u$ is unramified and the derivative of
$t$ has order at least $-1/2$. Now $1-Z$ is a unit by
$T^2-1=2Tu$, so \eqref{eq:inv} gives $-1$.
For $v_3(U_0)\ge4$ use \eqref{eq:flags} after taking the cube
root of $T$ near its centre. This gives depths $n/2-3/2,n/2-1/2$
and total extra content three. The same argument at two has no
loss of depth on taking cube roots.

It follows that
\[
 \log_2|U_0|\le
 \frac{A_0+2.775\log2+3.758\log3}{(\sigma-1)\log2}<44 .
\]
The orders already determined give
\[
 I=\eta D_0 x^{11},\qquad J=E_0 y^{11},\qquad
 (h,D_0,E_0)\in\{(1,1,1),(3,81,1),(3,1,6561)\},
\]
where $\eta=1,8$ for $k=4,1$ respectively. In particular
$1\le |x|,|y|\le15$. There are 886 pairs of magnitudes below the
bound. Requiring $(I,J)=1$, $I$ odd when $\eta=1$ and $J$ odd
when $\eta=8$ leaves 331.
Try the sum and the absolute difference of the two magnitudes.
Multiplication by $h/3$ gives 383 positive integral candidates
for $R^2$, counted with multiplicity. Keeping square residues
modulo $16,9,5,7,11,13,17,29$ in succession leaves
$74,36,20,9,5,3,1,0$ cases. This proves the lemma.
\end{proof}

The $886$ pairs of magnitudes correspond to $3544$ signed inputs
before the elementary restrictions. How much does the second
comparison save here? Use the uniform bounds of
Theorem~\ref{thm:heights}, including the bound on $|c|$. They imply
$|b|<2^{134}$ and $a<2^{201}$. If $|s|\ge2^{68}$ then the root
equation gives
\[
         1\le 3|b|/|s|^2+2a/|s|^3<3/4+1/4,
\]
which is impossible. Thus $|P_1|,|S_1'|<2^{137}$. In the same six
families as above, impose just these bounds and the product constraint
\[
 \frac{kh\eta D_0}{4}|x|^{11}<2^{137},\qquad
 khE_0 |y|^{11}<2^{137},\qquad
 h|x|^2|y|=|c|<3\,175\,000\,000 .
\]
This gives $29\,125\,864$ pairs of positive magnitudes. For each
$|x|$ sum the smaller of the last two integer upper bounds on $|y|$.
Replacing the first two restrictions by $|I|,|J|<2^{44}$ gives
the $886$ pairs, with the product constraint now automatic.
The short calculation in \file{examples.py} uses the same conventions
in both counts. This saving concerns only the rational-root case.
The new bound itself required no initial bound on $|b|$.

\subsection{Enumerating the cubics}\label{sec:ccatalog}

Suppose $A>0$ and $0<|d|\le X$. Bound $A$ and $U$ by
\eqref{eq:cubreduce} with $X$ in place of $|d|$. Loop over the
specified $B$, then over $C$ with $|B^2-AC|\le\lfloor\sqrt{4X/3}\rfloor$.
Put
\[
 b_*=\max(1,\lceil27 A^4/256\rceil,\lceil3 U^2/4\rceil),
 \qquad K=BU+AV/2 .
\]
Require $V$ even. For a fixed $D$ modulo an even integer $j$,
$K$ runs through a progression of difference $jA^2/2$.
The remaining condition is
\begin{equation}\label{eq:kinterval}
 K^2\in U^3+A^2\big([-X,-b_*]\cup[b_*,X]\big),\qquad
 d=(K^2-U^3)/A^2 .
\end{equation}
This follows from \eqref{eq:cubrel}. In each nonempty square interval
$[l,h]$ take the two signs from $\lceil\sqrt{\max(0,l)}\rceil$
through $\lfloor\sqrt h\rfloor$, including zero only once.
Intersect with the progression by ceiling and floor, also for negative
endpoints. Any later reduction of $X$ must preserve the initial
lower bound $b_*$.

\smallhead{Twelve-full values.}
With $X=138250$ this gives $1\le A\le33$, $|U|\le429$,
and $16653$ triples $(A,B,C)$ before testing parity.
Keeping only squarefree $|d|$ leaves $241686$ forms with $d>0$
and $76603$ with $d<0$. There is a convenient separate check.
If $A$ is even require $BC$ even and write $D=t$. Otherwise
write $D=(BC\bmod2)+2t$. Now $q(t)=V^2/4-UL$ is an integral
quadratic of positive constant second difference $h_0$. Put
$j_0=-\lfloor(q(1)-q(0))/h_0\rfloor$. Both
$q(j_0-1-i)$ and $q(j_0+i)$, $i\ge0$, are nondecreasing to
infinity. Search the two intervals for $d$ on each half by integer
bisection, keeping equal endpoints. This reproduces all $318289$
records individually.

If $A=0$, then $4d=B^2(4BD-3C^2)$ and squarefreeness gives
$B\in\{1,2\}$. For $B=1$ parity gives $C=0,D=d$. For $B=2$ we have
$d=8D-3C^2$, hence $C=1,d\equiv5\bmod8,D=(d+3)/8$.
The latter case requires $|d|\ge12$ by \eqref{eq:cubreduce}.
The two formulas give $196107$ eligible additional forms.
The search also checks the latter formula for $d=-11,-3,5$,
so its full catalogue has $318289+196107+3=514399$ entries.

For each row of Table~\ref{tab:twelve} take the actual orders
$v,w$ at two and three from $0,12,\ldots,222$, meaning zero
or any integer from twelve to 222. Write
\[
 |N|=2^v3^w r^{12}D_0 t^2,\qquad
 |d|=2^{v\bmod2}3^{w\bmod2}D_0 .
\]
Here $r$ is squarefree, $(r,6)=1$, $D_0\mid r$, and all primes
of $t$ divide $r$. This is unique by taking $r$ to be the product
of the primes other than two and three in $N$ and $D_0$ the product
of those of odd order. Use the integer ceiling on the search in
the form $2^k-1$. For each of the $540266$ starts with $t=1$,
multiply by squares of primes dividing $r$ in nondecreasing order
with repetition up to this bound. This gives $4\,043\,640$ distinct
absolute values. A second enumeration by increasing primes with
arbitrary exponents at least twelve gives the same sets for all $3321$
nonempty $(v,w)$ ranges. Use both signs and all forms for each signed $d$.
For comparison, reducing orders modulo twelve writes every positive
twelve-full integer uniquely as $x^{12}T$ with $x,T\in\Z_{>0}$ and all positive
orders of $T$ between $13$ and $23$. For $U=2^{222}-1$ the count is
$\sum_{T\le U}\lfloor(U/T)^{1/12}\rfloor=94\,863\,023$, including
$T=1$ (\file{sum12.py}).

\smallhead{Eleventh powers.}
Use $X=3\,175\,000\,000-1$ initially and exclude $A=0$ by
Lemma~\ref{lem:noroot}. Here $A\le416$. To use
Table~\ref{tab:eleven} before traversing \eqref{eq:kinterval}, take
$j=72$. Work modulo eight and nine separately, with $c=V^2/4-UL$.
Since $V$ is even, a change by a multiple of eight does not change
$V^2/4$ modulo eight. To use $c^5$ in place of $|c|^5$ when
$c<0$, negate $z$. This negates $F$ and $E_F$, fixes $H_F$ and
preserves the order of $E_F$. The following tests are necessary.
\begin{enumerate}
\item At two use every primitive column modulo eight. Require
$F(z)=c^5$ there, allowing a change of sign of the whole column.
Reject simultaneous evenness of $H_F(z)$ and $c$, and require
$c^{11}+H_F(z)^3$ to be a square residue. Determine the possible
rows $i$ using $b=-H_F(z)$.
\item If $3\mid c$, require $3\mid A,D$ and that $B,C$ are not both
multiples of three. Indeed the cubic before the change of basis
vanishes identically modulo three and $H_F(z)$ is a unit. Use
$c\bmod9$ to select $j_0$. Otherwise try all four directions over
$\F_3$ and require $F(z)\equiv\pm c^5\bmod9$. Use $H_F(z)\bmod3$
and $E_F(z)\bmod9$ to determine $j_0$. The two cubics modulo nine
are determined by the column modulo three because their mixed
coefficients are multiples of three.
\end{enumerate}
Use the widest possible row and column. This is safe for both
bounds by inspection of Table~\ref{tab:eleven}. At two the parity
of $c$ is already fixed, and for odd $c$ the order of preference
is $0,1,2$. At three with $3\nmid c$ the order is $0$ or $2$, then
$1$, then $3$. Use $X=10^6u-1$ of the selected entry in
\eqref{eq:kinterval}. The tests may overcount since the columns tried
at the two primes need not be related.

A further restriction uses the shortest column in
Proposition~\ref{prop:represent}. If $c<0$, $Q=H_F$ and $U>0$.
Let $V'$ have least absolute value modulo $2U$ in the class of $V$.
The shortest translate of the second column by the first has
squared length $((V')^2-4c)/(4U)$, so $(V')^2\ge4(U^2+c)$.
For $c>0$, $E=Q(e_1)$ satisfies
\[
 |U|\le E\le 2\sqrt{c/3},\qquad
 2cA^2=(E-U)(2E+U)^2=4E^3-3EU^2-U^3 .
\]
The expression is nondecreasing for $E\ge|U|$. Substitution of the
upper endpoint gives, when $2cA^2+U^3>0$, the test
$27(2cA^2+U^3)^2\le4c(16c-9U^2)^2$. It would be incorrect to
impose this extra reduction on a representative chosen without the
shortest-column property.

\subsection{From directions to lattices}\label{sec:clattice}

Set $g=(3,m)$ and $M_0=m/g$. In both cases $3\mid m$ implies
$9\mid m$. We seek $F(z)=\pm m$ with $(H_F(z),m)=1$. Negation
fixes the Hessian. For $m=1$ use $\Z^2$.

\begin{lemma}\label{lem:directions}
For each $p\mid m$ take all projective directions $e$ over $\F_p$ with
\[
  F(e)\equiv0\bmod p g_p,\qquad H_F(e)\not\equiv0\bmod p,\qquad
  g_p=(p,3).
\]
Each has a unique projective lift modulo $p^{v_p(m)}/g_p$ giving
$F=0\bmod p^{v_p(m)}$. Each simultaneous choice defines a lattice
of index $M_0$. Their union covers all required columns. On a basis
$u,v$ of any such lattice the ordinary coefficients of
$J(X,Y)=F(uX+vY)/m$ are integral.
\end{lemma}
\begin{proof}
At three, adding three times a column preserves $F$ modulo nine.
In a local basis starting with $e$ we have $A'\equiv0$ and
$B'^2\not\equiv0\bmod p$. The transverse derivative is $3B'$.
In a chart fixing one unit coordinate, write $f_0$ for the cubic.
If $g_p h\mid f_0(t)$ with $h$ a positive power of $p$, take
\[
 t'=t+h\left[-\frac{f_0(t)}{g_p h}
               \left(\frac{f_0'(t)}{g_p}\right)^{-1}\right]_p .
\]
The quadratic error is a multiple of $3h^2$ and the cubic error a
multiple of $h^3$. Both are multiples of $p g_p h$ also at three.
This proves existence and uniqueness.

A lifted vector $(x_0,y_0)$ gives a primitive row $(y_0,-x_0)$.
Combine these rows by the Chinese remainder theorem into
$(r,s)\bmod M_0$. The map to $\Z/M_0$ is onto. Explicitly put
$y=(r,M_0)$, $w=M_0/y$ and $x=-s(r/y)^{-1}\bmod w$, taking zero
when $w=1$. The columns $(x,y),(w,0)$ lie in the kernel and have
absolute determinant $M_0$, hence form a basis.
Locally $uX+vY$ is the lifted direction times a linear form
plus a vector of linear forms divisible by $p^{v_p(m)}/g_p$.
The same error bounds and the factor three in the linear term
give coefficientwise divisibility of $F(uX+vY)$ by $p^{v_p(m)}$.
\end{proof}

One can verify a basis without repeating the lifts. For $z=t z_0$
with $t>0$ and $z_0$ primitive, put $q=M_0/(t,M_0)$. Then $z$
belongs to the chosen lattice if and only if
$q\gcd(3,q)\mid F(z_0)$ and $z_0$ has the chosen direction at each
$p\mid q$. Indeed, cancelling $t$ leaves precisely the unique lift
modulo $p^{v_p(q)}$ at each such prime. Two such columns with absolute
determinant $M_0$ form a basis.

For twelve-full values first require an odd value of $F$ modulo
two if $2\nmid m$, and require $m\bmod9$ in the value set on
columns modulo three if $3\nmid m$. For $p\mid m$ the following tests
replace a search over $p+1$ directions.
\begin{enumerate}
\item If $p\ne3$ divides $4d$ there is at most one suitable direction.
Taking two as basis would give $A'=D'=0$ and
$0=-3(B'C')^2\bmod p$, contradicting the two unit conditions.
Existence is equivalent to at least one of $U,L$ being a unit.
Necessity follows from $V^2=4UL+4d$. For sufficiency swap the
axes if necessary so $U$ is a unit. Substitute
\[
 z_0=(-3BU-AV,AU).
\]
Expansion gives $F(z_0)=-A^3E_F(e_1)\Delta_F$ and
$H_F(z_0)=9U^4+2\Delta_FA^2 U$. This argument includes $p=2$.
For squarefree $d$ and $p\ge5$ dividing $d$, existence is automatic,
since $p\mid U,V,L$ would give $p^2\mid d$.
\item For $p\nmid 6d$ the projective cubic is separable. Find all
finite roots by taking the gcd with $X^p-X$, then split by successive
gcds with $(X+t)^{(p-1)/2}-1$ for $t\in\F_p$. Two different
roots can be separated this way, since a proper nonempty subset
of $\F_p$ cannot be invariant under a nonzero translation.
Check infinity separately. For a check on the number of roots,
Frobenius acts on the Vandermonde product by its sign. A nonsquare
discriminant gives exactly one root. With square discriminant
there are three or zero. A known root implies three, and otherwise
one checks $X^p=X$ in the cubic quotient ring. The range needing
the last checks satisfies $|d|^{13}p^{12}\le |N|$. For $p\ge401$
and $200\le p<401$, respectively, the independent counts of
zero, one and three roots on the tested ranges were
$(87113,275505,187261)$ and $(12554,27821,15911)$.
\end{enumerate}

\smallhead{The cubic of A18 in a local calculation.}
As an alternative to digit lifting, one can lift a whole direction
at once. We give this calculation to
explain the relation between the local search and the map used for
the height. It also gives a check on the digit calculation. Let
$E=2BU+AV$. Completing the cube gives
\[
 A^2 F=(AX+BY)^3-3U(AX+BY)Y^2+EY^3 .
\]
For $AUE\ne0$ the parameter $j$ of \eqref{eq:ps} is now
$-U^3/(dA^2)$. Substitution of $W=-t/(4(1+2t))$ into
\eqref{eq:a18} gives
\[
 {\cal L}(t,q)=t(1+2t)^2+q(1+3t)^3=0,\qquad
 q=\frac{4dA^2}{27U^3}.
\]
The following polynomial identity does not require $AE\ne0$,
\begin{equation}\label{eq:lseries}
 F(-3BU-AV-3Et,AU)
   =-AE\big(27U^3t(1+2t)^2+4dA^2(1+3t)^3\big).
\end{equation}
Work in a local basis with $U$ a unit. For $p\nmid 6d$ take the
initial direction as first column, so $p\mid A$. At three take
$9\mid A$. For $p\ne3$ dividing $4d$ it suffices to take $U$ a unit.
Then $q$ has positive order or is zero. There is a unique integral
formal power series $t(q)$ with zero constant term solving this
equation, by recursion since the linear coefficient at zero is one.
Use
\[
 (X,Y)=(-BU-AV/3-Et(q),AU/3).
\]
At three both divisions are integral and the extra factor $A$ in
\eqref{eq:lseries} supplies the extra order required there.
At places with $p\mid A$ this vector reduces to $(-BU,0)$, using
$9\mid A$ at three. At the remaining places the
formula for $H_F(z_0)$ ensures the unit condition.
Consequently a truncation with $q^k=0\bmod p^{v_p(M_0)}$ suffices.
For $d=c,m=|c|^5$ we may take $k=5$ everywhere and simply use
\[
                 t=-q+5q^2-28q^3+165q^4 .
\]
Direct substitution verifies the required congruence modulo $q^5$.
In particular this use of A18 is an identity in a local ring and
costs no additional spectral comparison.

\subsection{An early elimination at eleven}\label{sec:early}

The following details justify avoiding a separate factorization
and a full lattice calculation for most of the forms at eleven.
Let $n=|c|/3^{v_3(c)}$. For $n=1$ go straight to the full calculation.
Else work temporarily modulo $n$ and omit the prime three.
In the original basis of Proposition~\ref{prop:represent}
write $C_0,D_0$ for $C,D$. At stage $i=0,\ldots,4$ a true
solution gives a form unimodularly equivalent to
\begin{equation}\label{eq:iterate}
              (m/n^i,r,n^i C_0,n^{2i} D_0).
\end{equation}
Indeed $n\mid C_0,D_0$ and $r$ is a unit modulo $n$. Thus
modulo $n$ the current $F_i,H_i$ are
$3rL_1^2 L_2,r^2 L_1^2$ for two rows of a unimodular matrix.
The true column must satisfy $L_2=0$ there.

For a column $e$ compute the row
\[
 H_i(e)\nabla F_i(e)-F_i(e)\nabla H_i(e)
          =3r^3L_1(e)^4\nabla L_2 \pmod n .
\]
At the two coordinate columns these are
$(AU,3BU+AV)$ and $(3CL+DV,DL)$ in the current coefficients.
At each $p\mid n$ at least one row is primitive. Let $l$ be the
product of the full prime powers of $n$ where the first row fails.
It can be computed by taking the gcd of both entries with $n$
and repeatedly multiplying by $\gcd(l,n/l)$ until this is one.
Add $n/l$ times the second row to the first. The result is a unit
multiple of $L_2$ modulo $n$, including at two.

Take a kernel basis $B_i$ of absolute determinant $n$ as in
Lemma~\ref{lem:directions}, and replace $F_i$ by $F_i\circ B_i/n$.
In the coordinates $L_1,L_2$ this substitutes $(X,nY)$ followed
by a unimodular change of basis. This proves \eqref{eq:iterate}
by induction, including integrality of the polarized coefficients
and persistence of the Hessian value. A failure of primitivity
of the combined row or of the required exact divisions excludes a
solution. The product of the five bases gives a lattice of index
$n^5$ containing the target. The fourth substitution may be
calculated modulo $n^2$ before division since the fifth row uses
only residues modulo $n$.

For the selected bound $|b|<2^{b_0}$ we have $Q(z)<2^{b_0+1}$
by \eqref{eq:metricC} and the last numerical check of
Section~\ref{sec:bounds}. If a basis column $l=(x,y)$ satisfies
\begin{equation}\label{eq:early}
       2^{b_0+1}\,2\big(x^2 Q(e_1)+y^2 Q(e_2)\big)<|c|n^{10},
\end{equation}
then $z=\pm l$. Indeed the second factor on the left bounds $Q(l)$,
whereas noncollinear lattice columns have
$Q(z)Q(l)\ge|c|\det(z,l)^2\ge|c|n^{10}$. Collinearity suffices
since $l$ is a basis column and $z$ primitive in $\Z^2$.
Discard the lattice only if neither sign can give $F(l)=m$
modulo $100003$. A lattice that passes this necessary test goes
on to full recovery, as does a lattice for which no such column
is found.

\smallhead{How the two columns are chosen.}
Here are the conventions of \file{steps/Steps.cs} and the
\file{Visit} procedure in \file{eleven/Shorter.cs}. They specify
which forms reach the last search.
\begin{enumerate}
\item Start with $F_0=F$ and the identity basis $T_0$. At step $i$
compute the row $(a',b')$ above in the coordinates of $F_i$,
combining the two rows only if needed. Put $d'=(b',n)$ and use
the columns
\[
           (d',-a'(b'/d')^{-1}\bmod n/d'),\quad(0,n/d'),
\]
with least nonnegative second coordinate, zero for modulus one.
\item For the two candidate columns $p,q$, compare $T_i p,T_i q$
in the ordinary Euclidean norm. Put the shorter first, divide
the inner product by its squared length and round to the nearest
integer $j$, taking the even one at a tie. Stop at $j=0$.
Otherwise replace $q$ by $q-jp$ and repeat. The real vectors
for this proposal use double precision. The columns themselves
are integral. Check $|\det(p,q)|=n$ and put $T_{i+1}=T_i(p,q)$.
\item At $i<4$ compute $F_{i+1}=F_i\circ(p,q)/n$ by trilinearity.
If the exact product is too large, only $i=3$ allows the
modular substitution described above. In that case reduce the
partial contractions modulo $n^2$, check divisibility by $n$
and use the quotient modulo $n$. At $i=4$ only $T_5$ is needed.
\item Send a form to full recovery if reduction fails to stop in
80 iterations at a step, if $|j|\ge2^{42}$, if an updated entry
of $q$ has magnitude $\ge2^{44}$ or if a size limit prevents a
required product. An impossible direction or failed exact division
has the distinct meaning proved above and excludes the form.
\item Try the two columns of $T_5$ in order. As soon as one passes
the strict smallness test and fails both congruences
$F(l)\equiv\pm c^5\bmod100003$, discard the form. Otherwise
retain it for full recovery.
\end{enumerate}
The early counts depend on the chosen bases and stopping rule.
For instance a verifier can omit this entire shortcut and compare
the recovered values.

In the complete calculation for the survivors one can still avoid
factoring $n$. Split it by gcds into coprime blocks according as
$p\nmid A$, $p\mid A$ and $p\nmid D$, or $p\mid A$ and $p\mid D$.
Keep the full powers. Use $F(X,Y)$, $F(Y,X)$, $F(X,X+Y)$ respectively.
The leading coefficient is a unit on its block by the two-row
description above. In the last case the axes are the two distinct
zeros, so $(1,1)$ is not a zero, even at two. In each new basis
$U$ is also a unit. The first row gives the direction $(x,1)$
with $x=-(3BU+AV)/(AU)$ modulo the block. Its derivative is a unit.
Use the digit formula of Lemma~\ref{lem:directions} with the block
in place of $p$ to reach its fifth power, then return to the original
coordinates. Treat three separately by that lemma.

\subsection{The last two coordinates}

For a full lattice of Lemma~\ref{lem:directions} reduce the basis
by integral shears and interchanges, using $x^2+2y^2$ as the squared
length. A reduction of the projection when the absolute inner
product exceeds half the smaller squared length strictly decreases
the other one. In any case we need only the congruence rows and the
absolute determinant to verify the basis. Write
\[
 z=xu+yv,\qquad y\ge0,\qquad \mathcal D=\sqrt{|d|}M_0.
\]
Primitivity implies $(x,y)=1$. At $y=0$ just test $u$.
The discriminant is
\begin{equation}\label{eq:jdisc}
 \disc J=(-108d)M_0^6/m^4=-108dm^2/g^6\ne0 .
\end{equation}
Take integer upper bounds $q_u,q_v,R_0$ for $Q(u),Q(v),Q(z)$
from \eqref{eq:metricC}. For negative $d$ take $H_F$ for $Q$.
For positive $d$ use upper integer cube roots, checked by cubing.
For the unknown column use $|F(z)|=m$ and $|H_F(z)|<B_*$,
where $B_*=2^{b_0}$ at eleven. For a twelve-full entry with bound
$h$ take $j$ least with $j\log2>h$, and $B_*=2^{\lceil j/3\rceil}$.
Put
\[
 Y_*=\left\lfloor\sqrt{q_u R_0/\mathcal D^2}\right\rfloor,\qquad
 R_1=\min\big(R_0,\max(64g^2,2g(1+\lfloor\sqrt{q_u}\rfloor))\big).
\]

\begin{lemma}\label{lem:farey}
Every solution with $y>0$ has $y\le Y_*$. It either belongs to
the closed rectangle
\begin{equation}\label{eq:rectC}
      x^2\mathcal D^2\le q_vR_1,\qquad y^2\mathcal D^2\le q_uR_1
\end{equation}
or satisfies $|x/y-\alpha|<1/(4y^2)$ for a finite real root
$\alpha$ of $J(X,1)$.
\end{lemma}
\begin{proof}
Areas give $y^2\mathcal D^2\le Q(u)Q(z)$ and its analogue for $x$.
This suffices if $Q(z)\le R_1$. Otherwise $R=\sqrt{Q(z)}>8g$ and
$R^2>2g\sqrt{q_u}$. In the real normal form of \eqref{eq:metricC}
let $\nu$ be a unit normal to the real zero line nearest to $P_*z$.
Then
\[
 |\nu P_*z|\le\frac{\sqrt{|d|}m}{R^2}=\frac{g\mathcal D}{R^2}.
\]
For the positive sign use $|X^3+3XY^2|\ge |X|R^2$. For the
negative sign the angle $\theta$ with the nearest zero line is at
most $\pi/6$ in absolute value, and $|\sin 3\theta|\ge|\sin\theta|$.
Resolving the determinant along this line and its normal gives
\[
 y\mathcal D\le |\nu P_*u|R+\sqrt{q_u}\,g\mathcal D/R^2,\qquad
 |\nu P_*u|> y\mathcal D/(2R).
\]
Thus $\alpha=-\nu P_*v/(\nu P_*u)$ is finite, and
$|x/y-\alpha|\le2g/(Ry^2)<1/(4y^2)$.
\end{proof}

When $R_1<R_0$ the rational approximation search must use the
full interval $1\le y\le Y_*$. A fraction with small $y$ can lie
outside the rectangle because of its numerator. Only when
\emph{both} tests in \eqref{eq:rectC} hold may it be skipped as
already checked.

Here is the exact rational search for the last inequality. Normalize the leading nonzero coefficient to be
positive. A cubic with one real root is compared to that root by
its sign. For three real roots a point is strictly to the left of
all three precisely when the signs of the polynomial and its first
two derivatives are $-,+,-$, and to the right when they are $+,+,+$.
This follows by the location of the two critical points. Between
the outer roots the sign distinguishes the two intervals. At a root
the derivatives determine its index. If the cubic term vanishes,
\eqref{eq:jdisc} leaves a quadratic. Use its vertex and sign.
Thus all comparisons at rational numbers are integral operations.

Bracket each nonintegral real root by successive integers, using
doubling and bisection, and test both endpoints. An integer root
itself suffices in its case. A fraction strictly outside the initial
interval has distance at least $1/y$ from the root. For neighbours
$a/b<c/d$ with $bc-ad=1$ any interior reduced fraction has
denominator at least $b+d$, by expanding its column in this basis.
Split at $(a+c)/(b+d)$, testing this fraction and following the side
containing the root. A candidate in the opposite open half has
distance at least $1/(y(b+d))\ge1/y^2$ from the root. Stop when the
next denominator exceeds $Y_*$ or when the root is reached. A run
in one direction has the form $(a+kc)/(b+kd)$. If one more step
in that direction is possible, the present fraction has distance
at least $1/(y(y+d))\ge1/(2y^2)$ from the root. Thus one can find
the last such step by doubling and bisection. This justifies the
accelerated search, including negative roots. 

\begin{comp}[Cubic recovery]\label{comp:crec}
The enumerations just described, with the bounds of
Tables~\ref{tab:twelve} and~\ref{tab:eleven}, give the following
counts. For twelve-full values the first two counts are of form and
modulus pairs. The third row there uses the test at primes two and three
not dividing $m$.
\begin{center}
\small
\refstepcounter{table}\label{tab:recovery}
\textbf{Table \thetable.} Counts for the two cubic searches.\par\smallskip
\begin{tabular}{@{}lrr@{}}
\toprule
Stage & Twelve-full & Eleventh powers\\
\midrule
Input to local restrictions & $25\,670\,829$ & $16\,345\,827\,054$\\
After small-prime bounds on the coefficients & $25\,670\,829$ & $2\,588\,643\,386$\\
After value tests or further real reduction & $18\,350\,492$ & $2\,401\,178\,722$\\
Submitted to full lattice construction & $18\,350\,492$ & $30\,041\,889$\\
Full lattices & $37\,794\,395$ & $29\,996\,565$\\
Lattices using the rational path search & $686\,202$ & $19\,232\,519$\\
Representatives passing recovery & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
At eleven, of $2\,401\,178\,722$ forms, the row or division
tests excluded $217\,144\,456$ and the short-column test excluded
$2\,153\,992\,377$. Of the remaining $30\,041\,889$, the algorithm
sent $620\,274$ to full recovery without trying the short-column
test. Only the group \file{full11} repeats these early exclusions.
The saved blocks begin after them.

A form and modulus can give several lattices, one for each
combination of local directions. This explains the increase in
the twelve-full column. At eleven the numbers giving zero, one
and three lattices give the two counts
\[
 \begin{aligned}
   248\,916+29\,691\,177+101\,796&=30\,041\,889,\\
            29\,691\,177+3\cdot101\,796&=29\,996\,565.
 \end{aligned}
\]
For each point test $|J(x,y)|=1$ and primitivity of $z$. Set
$b=-H_F(z)$ and $a=|E_F(z)|/2$. Check that $a$ is a positive
integer, $0<|b|<B_*$, $(b,N)=1$ and $a^2+b^3=N$ with its original
sign. In both columns the two hits come from $d=m=1$ and the
coefficient tuples $(1,0,0,\pm2)$. Indeed for
$F=X^3+2\epsilon Y^3$, $\epsilon=\pm1$, the column
$(-1,\epsilon)$ gives $(F,H_F,|E_F|)=(1,2,6)$. Both representatives
give $(a,b,N)=(3,-2,1)$.
\end{comp}

Some implementation details matter for the size of this computation.
At eleven the outer tests have $|K|\le28\,721\,115$,
$|V|\le84\,509\,270$, $|D|<10^8$. The squared inequality for
$c>0$ uses at most 107 bits and is widened before multiplication.
Here is the integer test used in place of \eqref{eq:early}.
Let $\beta(u)$ be the bit length of $|u|$, zero for $u=0$.
For $j=1,2$ put
\[
 q_j=|H_F(e_j)|+
      2^{1+\lceil(\beta(c)+2\beta(F(e_j)))/3\rceil}.
\]
By \eqref{eq:metricC} this bounds $Q(e_j)$ from above. For
$l=(x,y)$ put
\begin{align*}
 r&=\max(0,\beta(x)-21,\beta(y)-21),&
 s&=\max(0,\beta(n^2)-18),\\
 x'&=1+\lfloor|x|/2^r\rfloor,& y'&=1+\lfloor|y|/2^r\rfloor,\\
 L_0&=2(q_1{x'}^2+q_2{y'}^2),&
 R'_0&=|c|\lfloor n^2/2^s\rfloor^5.
\end{align*}
Thus $L_0 2^{b_0+1+2r-5s}<R_0'$ implies \eqref{eq:early}.
The coordinate bound even rounds exact multiples up by one.
For nonnegative exponent shift $R_0'-1$ to the right and test a
weak inequality. For negative exponent shift $L_0$ to the right
and test a strict inequality. Both sides before shifting fit in
unsigned 128 bits. Indeed $q_j<2^{36}$, $x',y'\le2^{21}$ and
$R'_0<2^{32+5\cdot18}$. A shift of at least 128 places gives
zero. For trilinear substitution with coefficient and matrix entry
bit lengths $i,j$ we use signed 128-bit arithmetic if
$i+3j+3\le127$. Otherwise in the modular case each reduced
coefficient has magnitude below $n^2<2^{64}$ and the next
contraction adds at most $45$ bits. For the cumulative matrix
product the two input bit lengths plus one must be at most $127$.

For eleven the $10326$ retained blocks were checked against their
index intervals, digests, the local restrictions and the expected
numbers of lattices. The three counts above can also be obtained from
the unit condition away from three and the four direct tests there.
The early rejections are not certified by reading the retained
blocks. For twelve-full values a second full recovery used a different
basis reduction and rational approximations followed by continued
fractions. It shared the nonzero-leading-coefficient catalogue.
The path computation quoted here is the one using the two-coordinate
test \eqref{eq:rectC}. Details of the records are in
Appendix~\ref{sec:records}.

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Theorem~\ref{thm:heights} supplies the first set of bounds.
Equation~\eqref{eq:odd} and Proposition~\ref{prop:represent} put every
solution into the twelve-full catalogue, including the case $A=0$.
Lemmas~\ref{lem:directions} and~\ref{lem:farey} cover its column.
Computation~\ref{comp:crec} leaves $9-8=1$, which indeed satisfies
all the conditions.
\end{proof}

\begin{cor}\label{cor:eleven}
Under the same spectral input and the computations for eleven, the
primitive solutions of $a^2+b^3=c^{11}$ with $a>0$, $bc\ne0$ consist
of $(3,-2,1)$.
\end{cor}
\begin{proof}
Use Table~\ref{tab:eleven}, Lemma~\ref{lem:noroot}, and the
nonzero-leading-coefficient alternative in
Proposition~\ref{prop:represent}. Sections~\ref{sec:ccatalog}--\ref{sec:early}
justify the additional restrictions. Apply Lemma~\ref{lem:farey}
and the second column of results in Computation~\ref{comp:crec}.
\end{proof}

\subsection{Powerful denominators on Mordell curves}\label{sec:mt}

There is an exact interpretation of Theorem~\ref{thm:tail} in
terms of rational points. For $D\in\Z\setminus\{0\}$ write an
affine point of $E_D:y^2=x^3+D$ as
\begin{equation}\label{eq:modelM}
  x=X/Z^2,\qquad y=Y/Z^3,\qquad Y^2=X^3+DZ^6,\qquad
  Z\in\Z_{>0},\quad X,Y\in\Z,\quad (X,Z)=1 .
\end{equation}
Indeed at any prime with $v(x)<0$ we have $2v(y)=3v(x)$.
Call $Z$ powerful if every prime dividing it occurs at least
twice. This includes $Z=1$.

\begin{cor}\label{cor:mt}
The arithmetic conclusion of Theorem~\ref{thm:tail} is equivalent
to the following assertion, even if in the latter assertion one
restricts $D$ to sixth-power-free integers. In \eqref{eq:modelM},
if $XY\ne0$, $\rad(|D|)\mid Z$ and $Z$ is powerful, then
\[
                D=Z=1,\qquad X=2,\qquad Y=\pm3 .
\]
In particular, under the hypotheses of that theorem, if
$\rad(|D|)\mid Z$ and $Z>1$, there is a prime $p$ with $p\parallel Z$.
\end{cor}
\begin{proof}
Take $(a,b,N)=(|Y|,-X,DZ^6)$. The support condition implies
$(X,D)=1$ and every prime in $N$ divides $Z$. Thus the equation
is primitive and $N$ is twelve-full. The conclusion for $N$ forces
$Z=D=1$.

Conversely, given a signed twelve-full $N$, set
$Z=\prod_{p\mid N}p^{\lfloor v_p(N)/6\rfloor}$ and $D=N/Z^6$.
Then $D$ is sixth-power-free, $Z$ is powerful and $\rad(|D|)\mid Z$.
Apply the assertion with $(X,Y)=(-b,a)$. Finally, if $X=0$ or
$Y=0$ in \eqref{eq:modelM} then $Z=1$, proving the last assertion
without these exceptions.
\end{proof}

For a fixed curve, K\"uhn and M\"uller \cite[Corollary~1.4]{KM}
deduce finiteness of the points with powerful denominator from
uniform $abc$ over number fields. Across the family in
Corollary~\ref{cor:mt}, finiteness follows from $abc$ over $\Q$. Since $\rad(|abN|)\le M^{11/12}$, take
$0<\varepsilon<1/11$ to bound $M$, then factor $N=DZ^6$.
The corollary identifies the sole exception up to sign.
Without the support restriction, $11^2=(-23)^3+3\cdot4^6$
gives $Z=4$ with $3\nmid Z$. For a bound allowing missing primes
see Section~\ref{sec:mordell}.

\subsection{A direct consequence for multiples of a point}\label{sec:orbits}

For $P\in E_D(\Q)$ of infinite order, use $X_n,Y_n,Z_n$ for
$nP$, $n>0$, in \eqref{eq:modelM}. Neither numerator vanishes,
since points with $y=0$ have order two and those with $x=0$
have order three.

\begin{cor}\label{cor:escape}
Assume the signed twelve-full conclusion of Theorem~\ref{thm:tail}.
For every finite set of primes $S$ there is a positive integer $L$
such that for \emph{every} positive multiple $n$ of $L$ there is a
prime $p\notin S$ with $p\parallel Z_n$. If $|D|>1$ is squarefree,
then no $Z_n$ with $|D|\mid n$ is powerful. For $D^2\mid n$
one can take the simple prime outside the support of $D$.

There are infinitely many primes $p\nmid6D$ with
$p\parallel Z_{N_p}$, where $N_p=\#E_D(\F_p)$.
\end{cor}

\begin{proof}
For any prime $p$ and $j\ge1$, the condition $p^j\mid Z_n$
means that $nP$ belongs to the $j$th formal subgroup at the
identity. Indeed $-x/y$ has order $v_p(Z_n)$ when $p\mid Z_n$.
These subgroups are open and of finite index by compactness.
Multiplication by $p$ carries the first into the second, by the
linear term of the formal multiplication law. We use here only
the formal group at the smooth point at infinity of the given
integral equation \cite[Chapters~IV and VII]{Silverman}.

Enlarge $S$ to include $2$ and every prime divisor of $D$. Choose $L$
divisible by the order of $P$ modulo the second subgroup for
each prime in the enlarged set. Thus $Z_n>1$ and every prime
in this set divides $Z_n$ at least twice. Now apply
Corollary~\ref{cor:mt}.

For squarefree $|D|>1$ and $p\mid D$, a point with integral
$p$-adic coordinates cannot reduce to $(0,0)$, since then $p^2$
would divide $D$. The nonsingular locus of $y^2=x^3$ over
$\F_p$ has order $p$, by the parameter $-x/y$ with value zero
at infinity. Thus $p\mid Z_p$ and $p^2\mid Z_{p^2}$.
The two assertions follow, including at two and three.

Finally include in $S$ all primes dividing $6DZ_2$. Take a prime
$p\notin S$ given by the first part and let $r$ be the order
of $P$ modulo $p$. We have $r\mid n$, $r\mid N_p$ and $r>2$.
The order modulo the second subgroup is $r$ or $pr$. Since
$p\parallel Z_n$, it is $pr$. But $N_p\le2p+1<pr$,
so $p\parallel Z_{N_p}$. This construction avoids any prescribed
finite set.
\end{proof}

Under uniform $abc$ over number fields, \cite[Theorem~1.1]{KM}
implies that every sufficiently large $n$ admits $p\notin S$ with
$p\parallel Z_n$. Otherwise $\prod_{p\parallel Z_n}p\le\prod_{p\in S}p$
for infinitely many $n$. Part~(ii) bounds $Z_n$ on this subsequence
and part~(i) bounds the height of $nP$, a contradiction.
For squarefree $|D|>1$, Corollary~\ref{cor:escape} gives the
stated guarantees from the very first multiples $|D|$ and $D^2$.

The last assertion of the corollary gives infinitely many elliptic non-Wieferich
primes to base $P$ without a growth estimate for $Z_n$.
Under $abc$ over $\Q$, Silverman \cite[Theorem~2]{Wie} gives
$\gg_{E,P}\sqrt{\log X}$ such primes up to $X$ for $j=0,1728$.
K\"uhn and M\"uller \cite[Corollary~1.6]{KM} obtain this bound
for general curves under uniform $abc$. For $E_D$, Pineda Montoya
\cite[Theorem~1.1]{PMCM} gives $\gg_{E_D,P}\log X$ such primes
split in the CM field $\Q(\sqrt{-3})$ under $abc$ over that field.

\clearpage
\section{Two coordinates for eight and ten}\label{sec:proj}

A different use of the height bound is appropriate when $|N|$ is
already a square. Factoring against that square puts a cube on two
linear factors. Taking one more root gives coordinates of size
roughly $M^{1/(6k)}$ for exponent $2k$. We will use only two of
these coordinates in the main search.

\subsection{Projecting a necessary condition}\label{sec:bits}

In this section and in Sections~\ref{sec:nine} and~\ref{sec:quint}
we bound the image of a set of solutions under projection. We then
return to the original equations on each surviving fibre. Suppose the integer vector under study includes two
coordinates $u,v$ with $|u|\le U_0,\ |v|\le V_0$. For each of a
finite set of moduli $q$, let $T_q$ be a subset of $(\Z/q)^2$
containing the images of all solutions. One can construct it
by imposing the equations modulo $q$ and allowing all values of the
other coordinates. If $\pi$ is the projection and $\rho_q$ denotes
reduction of the pair modulo $q$, the set $\mathcal S$ of solutions
satisfies
\[
  \pi(\mathcal S)\subseteq
  ([-U_0,U_0]\times[-V_0,V_0])\cap\bigcap_q\rho_q^{-1}(T_q).
\]
Different moduli may use different witnesses. This is why the
inclusion suffices and why recovery is necessary.

\begin{lemma}\label{lem:bits}
For a fixed integer $v$ define the integer
\[
 B_q(v)=\sum_{\substack{0\le j\le 2U_0\\
               ((j-U_0)\bmod q,v\bmod q)\in T_q}}2^j .
\]
All permitted $u$ occur as $j-U_0$ at set bits of the bitwise
intersection of the $B_q(v)$. If the conditions on the full system
over $\F_p$ are homogeneous, the tests for a nonzero pair can be
performed on $(t,1)$ and $(1,0)$.
\end{lemma}
\begin{proof}
An individual bit is set precisely when the corresponding pair
passes that test. For the homogeneous test rescale the entire
column, including the omitted coordinates, by the inverse of a
nonzero projected coordinate.
\end{proof}

The residue $(0,0)$ has to be retained unless there is a separate
reason to discard it. In particular, primitivity of a vector of four
coordinates does not imply primitivity of its last two. In the
computations one period of $q$ bits is repeated, starting at
$-U_0$, and cut after bit $2U_0$. With words of 64 bits, bit $j$
in word $i$ stands for $64i+j-U_0$. The pattern repeats after
$q$ words, so the short periodic tables suffice. If simultaneous
negation preserves the final answer it is enough to take $v\ge0$,
with both signs of $u$ allowed when $v=0$. For a primitive pair
on the latter axis one representative $(1,0)$ suffices.

For the cubic ring below the projection omits one coordinate and
a common divisor. The divisor ranges over the divisors of one small
coefficient. Once it is put back we solve a univariate equation.
At nine the projection in the quartic field will leave just the
origin, and for the scaled fifth powers it will leave at most two
lines. There we recover the fibres by identities in the omitted
coordinates.

\subsection{Three rings}

Consider
\[
       a^2+b^3=\epsilon c^{2k},\qquad k=4,5,\quad \epsilon=\pm1,
       \quad a,c>0,\quad b\ne0,\quad (b,c)=1 .
\]
In this and the next section $H=\log M$ is as in
Section~\ref{sec:intro}. Theorem~\ref{thm:heights} gives
$H<279.5<404\log2$. We describe the three types of parameters,
denoted by E, C and R in the computation.

\smallhead{E. Two odd factors.}
Suppose $\epsilon=1$ and $c^k-a,c^k+a$ are odd. Their gcd divides
two and their product is a cube. Write the factors as $r^3,t^3$
with $r,t$ coprime odd signed integers. Then
\[
 2c^k=(r+t)(r^2-rt+t^2),\qquad a=|r^3-t^3|/2,\quad b=rt.
\]
The quadratic factor is odd. Its gcd with $r+t$ divides three,
and its order at three equals $h=\indic_{3\mid r+t}$ by
$r^2-rt+t^2=(r+t)^2-3rt$. In the norm-Euclidean ring
$\Z[\zeta]$, $\zeta^2+\zeta+1=0$, the conjugate factors
$r+t\zeta,r+t\zeta^2$ are coprime away from $1-\zeta$.
Their other prime ideal orders are multiples of $k$. The group
of sixth roots of unity modulo $k$th powers is represented by a
subset of $\{\pm1\}$. It follows that
\begin{equation}\label{eq:typeE}
 r+t=\pm 2\cdot3^{(k-1)h}w^k,\qquad
 r+t\zeta=\pm(1-\zeta)^h(X+Y\zeta)^k .
\end{equation}
We allow both signs and test the original relation on recovery.

\smallhead{C. Two even factors.}
Suppose $\epsilon=1$ and the two factors are even. Both $a,c$ are
odd and exactly one factor has order one at two. As the sum of
these orders is a multiple of three, after interchange the factors
are $2r^3,4t^3$ with $(r,t)=1$ and $r$ odd. This gives
\[
 r^3+2t^3=c^k,\qquad a=|r^3-2t^3|,\quad b=2rt.
\]
If $3\mid c$ then $r\equiv t\not\equiv0\bmod3$, whence the
left side is $3t^3\not\equiv0\bmod9$, impossible.
Put $\theta=\sqrt[3]2$. The ring of integers of $\Q(\theta)$ is
$\Z[\theta]$. Its polynomial discriminant is $-108$, and $\theta$
and $\theta+1$ give Eisenstein generators at two and three
respectively. The Minkowski bound $(4/\pi)(6/27)\sqrt{108}<3$
and the prime $(\theta)$ of norm two give class number one.
If $p\mid c$ then $p\ge5$, and any prime above $p$ dividing
$r+t\theta$ forces $\theta\equiv-r/t$. This specifies a unique
prime of residue degree one. Thus $(r+t\theta)$ is a $k$th power
of an ideal.

The positive units are generated by $U=1+\theta+\theta^2=(\theta-1)^{-1}$.
Multiply a positive unit by a power of $U$ to arrange that its real
value $u$ satisfies $1\le u<U<4$. Its other two absolute values
are $u^{-1/2}$. Inverting the three embeddings bounds each integral
coordinate by $(u+2)/3<2$. On $\{-1,0,1\}^3$ the norm
$X^3+2Y^3+4Z^3-6XYZ$ is one only at $1,U,U^{-1}$,
of which just one is in the chosen interval. Consequently
\begin{equation}\label{eq:typeC}
       r+t\theta=U^i(X+Y\theta+Z\theta^2)^k .
\end{equation}
For $k=5$ use $-2\le i\le2$, absorbing the sign in the fifth
power. For $k=4$ the sign is positive by the real norm.
The fourth power on the right is one modulo two because its
constant term is odd and $\theta^3=0$ there. Examining the
$\theta^2$ coefficient of $U^i$ for $0\le i<4$ gives $i=0,3$
modulo four. Use $0,-1$.

\smallhead{R. The negative sign.}
Here $a^2+c^{2k}=(-b)^3$. The parities of $a,c$ differ by reduction
modulo four. The Gaussian factors are coprime, and every Gaussian
unit is a cube. Write $a+ic^k=(r+it)^3$ with $r,t$ coprime
and of opposite parities. Then
\[
 c^k=t(3r^2-t^2),\qquad a=|r(r^2-3t^2)|,\quad b=-(r^2+t^2).
\]
The second factor is odd, its order at three is
$h=\indic_{3\mid t}$, and the factors are coprime away from three.
In $\Z[\sqrt3]$ the conjugates $t\pm r\sqrt3$ are coprime
away from two and three. The ring is Euclidean for the absolute
norm, since rounding both coordinates leaves absolute norm at most
$3/4$. Norm $-1$ is impossible modulo three. The least positive
unit above one is $e=2+\sqrt3$, as the coordinates of such a unit
are at least two and one. Thus the units are $\pm e^i$, and
\begin{equation}\label{eq:typeR}
 t=\pm 3^{(k-1)h}w^k,\qquad
 t+r\sqrt3=\pm(\sqrt3)^h e^i(X+Y\sqrt3)^k .
\end{equation}
Use $-1\le i\le2$ for $k=4$, and $-2\le i\le2$ for $k=5$.

In each case the coordinates inside the $k$th power are primitive.
Indeed an integer dividing all of them has its $k$th power dividing
both $r,t$. The three cases give $2+2+8$ choices for $k=4$ and
$2+5+10$ for $k=5$. Overall signs in a powered image can be
ignored for the search since they preserve the recovered $a,b,c$.

\subsection{Bounds and recovery}

We use the following closed bounds in coordinate order.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Type & $k=4$ & $k=5$\\
\midrule
E & $182000,\ 182000$ & $16600,\ 16600$\\
C & $150000,\ 120000,\ 96000$ & $21500,\ 17200,\ 13800$\\
R & $200000,\ 116000$ & $18000,\ 11000$\\
\bottomrule
\end{tabular}
\end{center}
Here are the inequalities giving them.
\begin{enumerate}
\item For E, $|r|^3+|t|^3=2\max(a,c^k)$, so
$|r|+|t|\le2M^{1/6}<2^{69}$. Taking absolute values in
\eqref{eq:typeE} and inverting the two embeddings gives
$|X|,|Y|\le 2\cdot 2^{69/k}/\sqrt3$.
\item For C, $|r|^3+2|t|^3=\max(a,c^k)$. Every conjugate of
$r+t\theta$ has absolute value at most
$|r|+\theta |t|\le2^{2/3}M^{1/6}<2^{68}$. Inverting the
embeddings after taking roots gives, for each of
$|X|,\theta|Y|,\theta^2|Z|$, the upper bound
\[
             2^{68/k}(U^{-i/k}+2U^{i/(2k)})/3.
\]
The multiplier is at most $(2+\sqrt2)/3$ for $k=4$ by convexity
on $[-1,0]$ and $U<4$, and at most $5/3$ for $k=5$.
Use $\theta>5/4$.
\item For R, $|t|+\sqrt3|r|\le2\sqrt{r^2+t^2}\le2M^{1/6}$.
Thus $|X|,\sqrt3|Y|$ are bounded by
$2^{69/k}(z+1/z)/2$ with $z=e^{|i|/k}\in[1,2]$.
The multiplier is at most $5/4$.
\end{enumerate}

\smallhead{The two quadratic rings.}
For E and R use $(u,v)=(X,Y)$. Form the image in \eqref{eq:typeE}
or \eqref{eq:typeR}. Test whether $r+t$ or $t$ belongs to the
corresponding signed multiple of the set of $k$th powers, including
zero locally. Use $32,27,25$, rejecting pairs both divisible by the
underlying prime. At two also test oddness of $rt$ for E and
opposite parities for R. At three test the prescribed indicator $h$.
Add all primes $p>5$, $p\equiv1\bmod k$ up to 401 for $k=4$
and 241 for $k=5$, with the projective test in Lemma~\ref{lem:bits}.

\smallhead{The cubic ring.}
Let $F=[\theta^2]U^i(X+Y\theta+Z\theta^2)^k$. We require $F=0$.
Take the first variable $x$ in order $X,Y,Z$ with nonzero pure
coefficient $L=[x^k]F$. The other two cannot both vanish.
Write them as $d(u,v)$ in their original order, with $d>0$ and
$(u,v)=1$. Reducing $F=0$ modulo $d$ gives $d\mid L$ since
$(x,d)=1$. For the two fourth powers in order $i=-1,0$ the pairs
$(x,L)$ are $(Y,2),(Z,4)$. For the fifth powers in increasing
order of $i$ they are
\[
             (X,1),\ (Y,-2),\ (Y,2),\ (X,1),\ (X,3).
\]
For every prime $5\le p\le359$ at $k=4$ and $5\le p\le293$
at $k=5$, $d$ is invertible. Normalize a nonzero projection
to $(u:1)$ or $(1:0)$, take $d=1$ by scaling, and test all values
of the omitted variable modulo $p$. At $32$ and $9$ test every
$d\mid |L|$ and every omitted residue. Require local primitivity
of $(u,v)$ and $(x,d)$, and test $r$ odd at two and
$3\nmid r^3+2t^3$ at three. The witnesses $d$ need not agree
at these two moduli.

\begin{comp}\label{comp:even}
Use Lemma~\ref{lem:bits} with the given bounds, taking primitive
pairs up to sign. Of the 29 cases, seven have an empty local
set, six more give no pair after intersecting the tests in the
box, and sixteen give the 22 pairs in the table. Each
superscript is $k$ and each subscript is $(i,h)$, with a zero
for each unused parameter.
\begin{center}
\small
\begin{tabular}{@{}ll@{\qquad\quad}ll@{}}
\toprule
Case & Pairs $(u,v)$ & Case & Pairs $(u,v)$\\
\midrule
$\mathrm E^4_{0,0}$ & $(1,1)$ & $\mathrm E^5_{0,0}$ & $(0,1)$\\
$\mathrm E^4_{0,1}$ & $(1,0),(1,2)$ & $\mathrm E^5_{0,1}$ & $(1,0)$\\
$\mathrm R^4_{0,0}$ & $(1,0)$ & $\mathrm R^5_{0,0}$ & $(1,0)$\\
$\mathrm R^4_{-1,1}$ & $(0,1),(1,2)$ & $\mathrm R^5_{0,1}$ & $(1,0)$\\
$\mathrm R^4_{0,1}$ & $(1,0),(0,1)$ & $\mathrm C^5_{-1,0}$ & $(1,0),(1,1)$\\
$\mathrm R^4_{1,1}$ & $(0,1),(-1,2)$ & $\mathrm C^5_{0,0}$ & $(1,0)$\\
$\mathrm C^4_{-1,0}$ & $(1,0),(1,2)$ & $\mathrm C^5_{1,0}$ & $(2,1)$\\
$\mathrm C^4_{0,0}$ & $(1,0)$ & $\mathrm C^5_{2,0}$ & $(-1,1)$\\
\bottomrule
\end{tabular}
\end{center}
For C put back each possible $d$ within the coordinate bounds.
Solve the univariate $F=0$ first modulo 101, then over the entire
interval for $x$ in those residue classes, with $(x,d)=1$. There are
eleven lifts to primitive triples $(X,Y,Z)$ for type C, counted
separately for each model with the sign fixed by $(u,v)$. For
$k=4$ the numbers for $i=-1,0$ are $4,2$. For $k=5$ they are
$0,2,1,1,1$ in increasing order of $i$. For the quadratic cases test the exact power condition
in \eqref{eq:typeE} or \eqref{eq:typeR}. In all cases require
$rt\ne0$, $(r,t)=1$ and the prescribed parity. Use the absolute
value of the expression for $c^k$ and require a positive integer
$k$th root. Compute $a,b$ as above and check the signed equation
and primitivity. There are five hits, two giving the same solution.
A second calculation projects the cubic ring using the last possible
variable instead of the first and omits the restrictions at two and
three. It gives the same answers.
\end{comp}

\begin{prop}\label{prop:even}
Assume the indicated spectral and finite calculations. The complete
list for $a^2+b^3=\epsilon c^{2k}$ in the stated range, written
$(2k,a,b,\epsilon c)$, is
\[
 (8,3,-2,1),\quad (8,30042907,-96222,43),\quad
 (8,1549034,-15613,-33),\quad (10,3,-2,1).
\]
\end{prop}
\begin{proof}
The three alternatives exhaust the signs and parities.
Computation~\ref{comp:even} therefore applies. In particular
$\mathrm C^4_{-1,0}$ with $(X,Y,Z)=(1,-1,2)$ gives
$(r,t)=(-237,203)$, while $\mathrm R^4_{-1,1}$ with $(X,Y)=(1,2)$
gives $(t,r)=(-27,122)$. They recover respectively
$43^8$ and $-33^8$ on the right. Both unit cases follow from
$3^2-2^3=1$.
\end{proof}

\Needspace{10\baselineskip}
\section{A projection in a quartic field at nine}\label{sec:nine}

Write $x=c^3$, $y=-b$, so that $x^3+y^3=a^2$,
$a>0$, $cy\ne0$, $(c,y)=1$. Put
\[
 s=x+y,\qquad D_0=x-y,\qquad T=x^2-xy+y^2.
\]
Then $s>0$, $sT=a^2$, $4T=s^2+3D_0^2$, and $(s,T)\mid3$.
The first steps give the familiar quartic forms in the descent for
this equation, cf.\ \cite{Br09}. Our aim is to arrange that projecting
onto two coordinates loses no possible answer. The only height
input is
\begin{equation}\label{eq:nineheight}
 M^{1/36}<2400,\qquad M=\max(|x|^3,|y|^3,a^2),
\end{equation}
by Theorem~\ref{thm:heights} and $36\log2400>279.5$.

\subsection{The case of coprime factors}

If $3\nmid s$, write $s=u^2,T=v^2$ with $u,v$ positive and
coprime. If $u$ were even, $x,y$ would be odd with $x+y=0\bmod4$,
giving $T=3\bmod4$. Thus $u$ is odd. Put $\rho=\sqrt3$,
$e=2+\rho$. In the Euclidean ring used in \eqref{eq:typeR} we have
\[
 (2v+D_0\rho)(2v-D_0\rho)=u^4 .
\]
A common prime would divide both $u$ and $4v$. Both factors are
totally positive, so
\[
 2v+D_0\rho=e^j(r+t\rho)^4,\qquad u=|r^2-3t^2|
\]
with $r,t$ coprime and of opposite parities. Reduction modulo two
gives $j$ odd, since the fourth power reduces to one, $e$ reduces
to $\rho$, and $\rho^2$ reduces to one. Absorb fourth powers to
take $j=\pm1$. Expanding $c^3=(u^2+D_0)/2$ gives
\begin{equation}\label{eq:9A}
 c^3=\lambda U(U^3+J^3),\qquad
 (\lambda,U,J)=
 \begin{cases}(1,r+t,2t)&j=1,\\(4,t,r-t)&j=-1.\end{cases}
\end{equation}
We have $(U,J)=1$. The norm of $F=U+\zeta J$ is odd and coprime
to $U$, and its order at three is $h=\indic_{3\mid U+J}$.
Its other prime factors are coprime to $U+J$.
From \eqref{eq:9A} and unique factorization in $\Z[\zeta]$ we get
\begin{align*}
 U&=2^\ell R^3,\qquad U+J=2^d 9^h S^3,\\
 F&=\zeta^i(1-\zeta)^h(C+D\zeta)^3,\qquad i=0,1,2,\qquad (C,D)=1 .
\end{align*}
Indeed the two conjugates share no prime away from three. For
$\lambda=1$ the pair $(\ell,d)$ is $(0,0)$. For $\lambda=4$
exactly one of $U,U+J$ is even and its order is one modulo three,
giving $(1,0)$ or $(0,1)$.

Since $v\le\sqrt3M^{1/3}$ and $|D_0|\rho\le2v$, we have
$|r\pm t\rho|^4\le4ev<3^4 M^{1/3}$. Thus
$|U|,|J|<6M^{1/12}$, and
\[
 \max(|C|,|D|)\le\frac2{\sqrt3}|C+D\zeta|
 <\frac2{\sqrt3}\frac73\,2400<6500 .
\]
For all eighteen choices of $\ell,d,i,h$, form $U,J$ by the last
cubic. For each $7\le p\le157$ with $p\equiv1\bmod3$ require
$U$ and $U+J$ to belong respectively to $2^\ell$ and $2^d9^h$
times the cubes modulo $p$, allowing zero. Intersect the residue
sets as in Lemma~\ref{lem:bits}. With $D\ge0$ and both signs of $C$
on the axis the counts after requiring $(C,D)=1$ are
\[
\begin{array}{c|rrrrrr}
(\ell,d)\ \backslash\ (i,h)&(0,0)&(0,1)&(1,0)&(1,1)&(2,0)&(2,1)\\ \hline
(0,0)&4&4&4&0&0&3\\
(1,0)&0&0&4&0&0&3\\
(0,1)&0&4&0&0&4&0
\end{array}
\]
Test the two signed cube conditions exactly, the definition of $h$,
$(U,J)=1$ and $U(U+J)\ne0$. Up to simultaneous negation the only
$(\lambda,U,J)$ are $(1,1,0)$ and $(4,1,1)$.
The former gives $t=0$ and $y=0$. The latter gives $r=2,t=1$,
$x=8$, $s=1$, and $(a,b,c)=(13,7,2)$.

\subsection{The case of a common three}

If $3\mid s$, then $v_3(T)=1$. Write $s=3u^2,T=3v^2$,
with $u,v>0$ coprime and $3\nmid v$. This time
\[
          (2v-D_0)(2v+D_0)=3u^4 .
\]
The factors are positive and have no common odd prime. For odd
$u$ set $\lambda=4$. For even $u$, $D_0\equiv2\bmod4$ and $v$ is
odd, so both factors are divisible by four and their quotients
sum to $v$. Set $\lambda=1$ in this case. Then
\[
 (P,R)=\tfrac{\lambda}{4}(2v-D_0,2v+D_0)
\]
are coprime and their product is three times a fourth power.
Consequently for positive coprime $r,t$ we obtain
\begin{equation}\label{eq:quartics}
\begin{array}{c|cc}
 & (P,R)& \lambda c^3\\ \hline
 F_1&(r^4,3t^4)&-r^4+6r^2t^2+3t^4\\
 F_2&(3r^4,t^4)&-3r^4+6r^2t^2+t^4 .
\end{array}
\end{equation}
For $\lambda=4$ we have $u=rt$ and $r,t$ odd. The two right sides
are $8,4$ modulo 16 respectively, so only $F_2$ is possible and
$c$ is odd. For $\lambda=1$ we have $u=2rt$ and $r,t$ of opposite
parities since $P+R=v$. Again $c$ is odd. We have $3\nmid c$.

\smallhead{The field and its units modulo cubes.}
Take
\[
 \alpha=\sqrt{3+2\rho},\qquad \delta=\rho/\alpha,\qquad
 K=\Q(\alpha),\qquad \eta=(\alpha+1)/(\alpha-1).
\]
Write $(\theta,S,T')=(\alpha,r,t)$ for $F_1$ and
$(\delta,t,r)$ for $F_2$. For $\lambda=4$ double both $S,T'$.
The norm of $S-\theta T'$ is $-c^3,c^3$ in the two cases for
$\lambda=1$, and $(4c)^3$ for $\lambda=4$. Indeed $\alpha,\delta$
have polynomials $X^4-6X^2-3,X^4+6X^2-3$.
Also $3\nmid S$ and
\begin{equation}\label{eq:ST}
   \max(S,T')\le 2\sqrt2\, M^{1/12}
\end{equation}
by $|D_0|\le2v$ and $v\le M^{1/3}$.

Here $\eta+\eta^{-1}=1+\rho$, and its polynomial
$X^4-2X^3-2X+1$ has discriminant $-1728$. At two, $\eta-1$ is
an Eisenstein generator. At three, $\alpha=1+2/(\eta-1)$ is one,
and $\eta-1$ is a unit there. This proves $\mathcal O_K=\Z[\eta]$.
The unique primes over two and three have norms two and three
and are generated by $\eta-1,\alpha$ respectively. The Minkowski
bound $(4/\pi)(24/256)\sqrt{1728}<5$ proves class number one.
For $p>3$ a prime divisor of $S-\theta T'$ over $p$ is specified
by $\theta\equiv S/T'$. The polynomial discriminants of $\theta$
are $-2^{12}3^3$, so this gives only one prime, of residue degree
one. The norm calculation now shows that $(S-\theta T')$ is the
cube of an ideal, including at two and three.

For $\pi_3=\alpha$, the quotient by $\pi_3^3$ is
$\F_3[\pi_3]/(\pi_3^3)$. In this quotient
\[
 -e=1+\pi_3^2,\qquad -\eta=1-\pi_3-\pi_3^2,\qquad
 \delta=-\pi_3,\qquad
 (-e)^i(-\eta)^j=1-j\pi_3+(i-j^2)\pi_3^2 .
\]
Since the signature is $(2,1)$ and the field has a real embedding,
the unit group modulo cubes has order nine. The displayed units
give nine classes since cubes in the quotient are constants.
In particular a global unit reducing to a constant is a cube.

\smallhead{A choice of representative.}
If $3\mid T'$ take $h=1$. Otherwise use the conjugation
$\alpha\mapsto-\alpha$ over $\Q(\rho)$ to change the sign of $T'$
if necessary, so that $T'/S\equiv1\bmod3$. Take $h=1-\alpha$
for $F_1$ and $h=2(1-\delta)$ for $F_2$. These elements have norms
$-8$ and $64$ respectively. Their ideals are cubes and they are
units at three. Now $(S-\theta T')/h$ has a cube fractional ideal
and reduces to a nonzero constant modulo $\pi_3^3$. Divide by
the cube of a generator of the ideal root. The remaining unit is
a cube by the preceding paragraph. Write
$(S-\theta T')/h=\beta^3$. In the integer-valued ideal valuation
at the unique prime $\mathfrak p$ over two we have
$\ord_{\mathfrak p} h\le6$ and $\ord_{\mathfrak p}2=4$.
Thus $\ord_{\mathfrak p}\beta\ge-2$. There is no denominator at
any other prime, so $\gamma=2\beta$ is integral and
\begin{equation}\label{eq:gamma}
             8(S-\theta T')=h\gamma^3,\qquad \gamma\in\mathcal O_K .
\end{equation}
We have chosen $h$ to make the fibre $C=D=0$ of the following
projection accessible. On that fibre $\gamma$ will be rational,
so \eqref{eq:gamma} will force $T'=0$ or $S=T'$ without another
search.

\subsection{Projection to the last two coordinates}

Put $Q=\eta-\eta^{-1}$, so $Q^2=2\rho$ and
$\theta=Q(s_0+\rho)/2$ with $s_0=1,-1$ respectively.
Since $\mathcal O_K=\Z[\rho]+\Z[\rho]\eta$, we can write
\[
      2\gamma=A+B\rho+Q(C+D\rho),\qquad A,B,C,D\in\Z .
\]
In every embedding $(1+|\theta|)/|h|<4$. For the positive real
images use $\alpha>5/2$ and $\delta<7/10$. For the other images the
denominator has modulus at least one and $|\theta|<3$.
By \eqref{eq:ST} and \eqref{eq:gamma},
$|\gamma|^3<8\cdot3\cdot4 M^{1/12}$, hence
$|\gamma|<(23/5)\,2400$ by \eqref{eq:nineheight}. Subtract the
two images with $Q\mapsto\pm Q$ above each embedding of $\Q(\rho)$.
This gives
\[
 |C\pm D\sqrt3|<\frac{2(23/5)\,2400}{\sqrt{2\sqrt3}},
 \qquad |C|<12000,\qquad |D|<7000 .
\]

Write $(2\gamma)^3=X+Y\rho+Q(M_0+N_0\rho)$. The three coefficients
needed in the projection are
\begin{align*}
 Y&=3B(A^2+B^2)+6A(C^2+3D^2)+36BCD,\\
 M_0&=3(A^2+3B^2)C+18ABD+18D(C^2+D^2),\\
 N_0&=3(A^2+3B^2)D+6ABC+2C(C^2+9D^2).
\end{align*}
Requiring $h(2\gamma)^3$ to lie in the rational span of $1,\theta$
gives the following table. For $h$ proportional to $1-\theta$,
multiplication with $Q^4=12$ gives
$Y=s_0M_0+3N_0$ and $M_0-s_0N_0=Y$, yielding rows II and IV.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
 & $\theta$ & $h$ & Necessary equations\\
\midrule
I & $\alpha$ & $1$ & $Y=0,\quad M_0=N_0$\\
II & $\alpha$ & $1-\alpha$ & $Y=M_0,\quad N_0=0$\\
III & $\delta$ & $1$ & $Y=0,\quad M_0=-N_0$\\
IV & $\delta$ & $2(1-\delta)$ & $Y=2M_0,\quad M_0=N_0$\\
\bottomrule
\end{tabular}
\end{center}

\begin{comp}\label{comp:nine}
For each prime $p$ in increasing order starting at five and each
nonzero projected direction $(C:D)$, allow all $A,B\bmod p$.
The second equation has the form $u(A^2+3B^2)+vAB+w=0$.
If $u\ne0$ use a square-root table for each $B$.
If $u=0$, the displayed coefficients give $v\ne0$ since $p>3$.
Allow every $A$ when $B=w=0$ and otherwise solve the linear
equation or discard it if inconsistent. Test the first equation.
As a check one may run over all $A,B$ and multiply directly in
$\F_p[Q]/(Q^4-12)$ using $4\gamma=2A+2CQ+BQ^2+DQ^3$.
This gives the same direction sets. No splitting condition on $p$
is needed.

Always retain $(0,0)\bmod p$. Intersect in the closed rectangle
$|C|\le12000,\ 0\le D\le7000$, including both signs on the axis.
The counts after all primes up to the indicated prime are
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
 & 43 & 71 & 97 & 113 & 139 & 157 & First prime leaving one & Last pair\\
\midrule
I & 696 & 2 & 1 & 1 & 1 & 1 & 73 & $(0,0)$\\
II & 330696 & 24275 & 1962 & 146 & 29 & 2 & 167 & $(0,0)$\\
III & 399 & 3 & 1 & 1 & 1 & 1 & 79 & $(0,0)$\\
IV & 407449 & 27289 & 3086 & 238 & 31 & 7 & 173 & $(0,0)$\\
\bottomrule
\end{tabular}
\end{center}
The intersections can also be taken by columns. At each $C\bmod p$
set a bit for each allowed $D\bmod p$ and repeat the resulting
period starting at zero. This is the calculation in \file{bounded.py}.
\end{comp}

\begin{prop}\label{prop:nine}
With the spectral and finite inputs above, the primitive solutions
of $a^2+b^3=c^9$ with $a>0$ and $bc\ne0$ are
$(3,-2,1)$ and $(13,7,2)$.
\end{prop}
\begin{proof}
It remains to recover the case $3\mid s$. Homogeneity of the two
necessary equations permits the half rectangle used in
Computation~\ref{comp:nine}. Hence $C=D=0$, so $M_0=N_0=0$
and $Y=3B(A^2+B^2)=0$ gives $B=0$. Thus $\gamma$ is rational.
Equation~\eqref{eq:gamma} forces $T'=0$ in I and III, impossible,
and $S=T'$ in II and IV. Restoring the signs gives $r=t=1$.
Only $F_2$ at $\lambda=4$ is possible. Then $c=1$, $s=3$,
$y=2$, giving $a=3$. The case $3\nmid s$ gave the other answer.
\end{proof}

\Needspace{10\baselineskip}
\section{A comparison for two fifth powers}\label{sec:fifth}

For the two signatures $(2,4,5)$ and $(2,5,5)$ we first change the
equation on which we will use the comparison. Write $A,b>0$ in
$A^2\pm b^4=c^5$, and allow a signed nonzero $c$ for the difference.
Use $a^2=m^5+n^5$ with $mn\ne0$ for the other signature. All
solutions under consideration are primitive.

\subsection{The three additive relations}

In the difference case use
$(b^2+A)(b^2-A)=-c^5$. The gcd divides two. If the factors are odd
they are coprime fifth powers $s^5,t^5$ and $2b^2=s^5+t^5$.
If they are even then $A,b$ are odd, one order at two is exactly one
and the other is four modulo five. Up to interchange the factors are
$2s^5,16t^5$, where $s$ is odd. Then
\begin{equation}\label{eq:scaled}
 b^2=s^5+8t^5,\qquad A=|s^5-8t^5|,\qquad c=-2st.
\end{equation}
The problem with an additive plus sign, $A^2+b^4=c^5$, will be
treated directly below. The other problems have given
\[
  L+R=W,\qquad
  (L,R,W)=(m^5,n^5,a^2),\ (s^5,t^5,2b^2),\
                      (s^5,8t^5,b^2).
\]
In all three $(L,R)=1$, $LR\ne0$, $W>0$. At odd primes the orders
of $L,R$ are multiples of five and the order of $W$ is even. At two
each positive order of $L,R$ is 3, 5 or at least 8. Put
$M_0=\max(|L|,|R|,W)$ and $H_0=\log M_0$. It is this $H_0$ that
we will bound.

The Gaussian factorization of $A^2+b^4=c^5$ goes directly to
Lemma~\ref{lem:fdesc}. Of the three displayed relations, the first
two use the common bound on $H_0$ in the rational descent of
Section~\ref{sec:ftable}. For the third we retain the bounds for
the two summands separately. They control the two linear forms
in Section~\ref{sec:quint}.

\begin{prop}[Two directions]\label{prop:twodir}
Assume $\G$ and the numerical checks below. Put $\sigma=1.30826$,
\begin{align*}
 P={}&25.434027-36\cdot .35409597+10.18313178\log2\\
    &\hspace{34mm}{}+4.83884926\log3+5.69420450\log5 .
\end{align*}
Under the stated order conditions
\begin{equation}\label{eq:fifthcost}
 \sigma\log|L|\le H_0+P,\qquad
 \sigma\log|R|\le H_0+P,\qquad H_0<114.
\end{equation}
In \eqref{eq:scaled} subtract $2.333\log2$ from the cost for $R$.
If also $t$ is odd and $3\nmid st$, increase this subtraction to
$2.908\log2$ and subtract $.372\log3$ from both costs.
\end{prop}

\subsection{The cover and the exceptional primes}

We give the proof of Proposition~\ref{prop:twodir}. The harmonic
four-point configuration in \cite[Table 2.5.5 and Appendix A, A1
and A19]{HV} suggests the first two steps. We use the formula
\begin{equation}\label{eq:fifthmap}
\begin{gathered}
 J=-L/R,\qquad T=Z^3,\qquad
 z=(1-T^2)/(2T),\quad Q=(1+T^2)/(2T),\\
 f=z+2,\qquad l=1-2z,\qquad h=z^2-11z-1,\\
 J=-zf^5/l^5,\qquad 1-J=Q^2h^2/l^5 .
\end{gathered}
\end{equation}
In particular $Q^2=1+z^2$. The map $z\mapsto J$ has a simple zero at $z=0$ and a simple
pole at $z=\infty$. Their inverse images on the $Z$-line are
the six flags and the two axes, respectively. We use the following derivatives of the maps,
as rational function identities,
\begin{equation}\label{eq:fifthdiff}
 \frac{zJ_z}{J}=\frac{-2h}{fl},\qquad
 \frac{TJ_T}{J}=\frac{2hQ}{zfl},\qquad
 \frac{T(1-J)_T}{1-J}=\frac{2f^4}{lhQ}.
\end{equation}
Take all 36 hexagonal marks. If one were rational, $Z\in\Q(\zeta)$
and $\bar Z=1/Z$, so $\bar z=-z$. Since $z\ne0$, comparing
$J(z),J(-z)$ gives a rational root $z^2$ of the polynomial with
ascending coefficients $(32,2160,12570,12570,2160,32)$.
The rational root test gives only $-1$, impossible in $\Q(\zeta)$.

Use $m(l_0,h_0,r_0)=m(1.375,3.792,4.125)$ and set
\[
 \sigma_0=\tfrac35\big(\isogain{0}(5,4;2.195)+\isogain{1}(5,4;1.667)\big)
                  >1.3082655 .
\]
Our target is
$\sigma_0 n_+$, $n=v(L)-v(R)$. At $p\ge7$ the sixfold map in $z$
has simple and quintuple points over zero and infinity, and
$1+z^2,h$ give the fibre over one. The double cover in $T$ ramifies
at $Q=0$, so that all points over one have index two before the
last cube root. These statements persist modulo $p$ by the displayed
identities, or by taking the differences of the linear factors and
the discriminants and resultants of the quadratics. For $n>0$ the
simple zero gives three short and three long flags of depth $n$
and derivative order at least $n-1$. Scale both weights by $n/5$.
At the other zeros and the poles the positive order before division
by five is at least five, and at the axes the order before division
by three is at least five. The order over one is even. These other
branches have integral derivatives by good reduction.

\smallhead{Three.}
Good reduction still applies up to $T$. If $n>0$ the simple zero
gives the two depths $n-3/2,n-1/2$, three of each, with derivatives
of orders at least the depths minus one. Scale the weights by
$(n-2)/5$ to obtain at least $\sigma_0(n-2)$, since even the
smaller derivative order is at least $4(n-2)/5$.
The three short flags give extra content $3/2$.
For the remaining marks with $T$ a unit, $1-Z$ is a unit as well,
since $T\equiv1$ would lie over the simple zero. We have
$v(\partial T)\ge0$ and $v(\partial Z)\ge-1$. At an axis use $Z$
or its reciprocal of order at least $5/3$, with logarithmic order
at least $-2$. In both cases Section~\ref{sec:flags} gives depth
at least $1/2$ at $[1:1]$ and derivative order at least $-1/2$.

\smallhead{Two, positive $n$.}
Write $d=v(z)>0$ and $F=v(f)$. Then $l,h,Q$ are units and
$n=d+5F$. For $n=3,5$ all six roots have $d=n/6$. For $n\ge8$
there is one root of order $n-5$ and five of order one with
$F=(n-1)/5$. Indeed $d<1$ implies $F=d$ and $d>1$ implies
$F=1$. For $n\ge8$ substitution of $z=2^{n-5}u$ and division by
$2^n$ gives a simple linear equation for a unit $u$ modulo two.
The first identity of \eqref{eq:fifthdiff}, using \eqref{eq:diff}
on $f,l$, gives
\[
   v(\ell z)\ge\min(-1,-F)-(1-F).
\]
Here $1-F$ is the order of the coefficient of $\ell z$.
Take $w=T-\epsilon$ for the nearer of $\epsilon=\pm1$.
Use $z=-w(2\epsilon+w)/(2T)$. If $d<1$, both differences have
order $s=(1+d)/2$. The coefficient of $\ell w$ in $\ell z$
has order $s-d$, and all errors have order at least $-1$.
Consequently $v(\ell w)\ge2d-2-s$. The derivative order is at
least $2d-2$ and the flag depth at least $1/2$ after taking
cube roots. If $d=1$, both differences have order one and
$v(\ell w)\ge-1$. The derivative is integral. If $d=n-5\ge3$,
the nearer difference has order $d$ and the other order one.
The same logarithmic bound gives depth $d$ and derivative order
at least $d-1$. Scaling by $(n-6)/5$ suffices for a gain
$\sigma_0(n-6)$.

\smallhead{Two, negative or zero $n$.}
For $n<0$ put $z'=-1/z$ and $T'=(T-1)/(T+1)$.
Then $z'=(1-T'^2)/(2T')$ and $J(z')=1/J(z)$.
Apply the preceding analysis with $d=v(z')$. When $d<1$,
use $T=-1-2/(T'-1)$ to obtain derivative order at least
$d-2\ge-3/2$. At $d=1$ the quotient of the two differences
has logarithmic order at least $-1$. At $d\ge3$ the positive
axis order is $d-1$ with the same logarithmic bound, sufficient
also after taking the cube root.
For $n=0$ the elements $z,f,l,T$ are units. Put $q=v(Q)$,
$r=v(h)$, $e=v(W)$. Then $q+r=e/2\ge1/2$.
Using \eqref{eq:diff}, the errors in the ordinary derivatives
of $z,Q,h$ relative to the formal derivative in $T$ have order
at least $-1$ due to the denominator two, and for $l$ the error
is integral. In the logarithmic derivative of $1-J$ the factor
two on $Q,h$ restores one order. By \eqref{eq:fifthdiff},
\[
 v(\ell T)\ge e/2-1+\min(-1,-q,-r)\ge-3/2 .
\]
Taking a cube root adds no loss at two.

\smallhead{Five.}
The disc $w=z+2$ of positive order contains the collision of the
two quintuple branches. Outside it the simple zero and pole, and
the other branch at $Q=0$, have the same estimates as at good
primes. In this disc put
\[
 s=v(w),\quad d=v(l),\quad q=v(Q),\quad r=v(h),
 \qquad \alpha=v(W)/2.
\]
Both $T$ above each $z$ are units. Here $n=5(s-d)$ and
$q+r=\alpha+(5d-v(R))/2$. The rational logarithmic coefficient
of $J$ is integral because $5\mid n$. In \eqref{eq:fifthdiff}
the errors from $f,l$ are multiplied by five. Hence
\begin{equation}\label{eq:fiveerr}
 v(\ell T)\ge s+d-r-q+\min(0,1-s,1-d).
\end{equation}
If $n\ne0$, one of $s,d$ is one and the other is greater than one
by $l=5-2w$. The expressions
$Q^2=w^2-4w+5,\ h=w^2-15w+25$ give $q=1/2,r=2$, so
\eqref{eq:fiveerr} gives $-1/2$. There are five $z$ in the disc.
If $n=0$ and $\alpha=0$, then $s=d\le1$ and $q+r=5s/2$.
For $s=1$ we again get $-1/2$. To count the roots with $s<1$
use the equation
\[
 w^6-(2+32J)w^5+400Jw^4-2000Jw^3+5000Jw^2-6250Jw+3125J=0 .
\]
The Newton polygon gives five roots in the disc unless
$J\equiv-1\bmod5$. In that case all six have order $5/6$,
and \eqref{eq:fiveerr} gives $-5/12$.

Finally let $\alpha>0$. Then $n=0$ and $s=d=1$, since $s<1$
would give $q+r=5s/2$ directly. Put $y=z-11/2$ and $D=v(y)$.
Now
\[
 h=y^2-125/4,\qquad Q^2=y^2+11y+125/4,\qquad
 q+r=\alpha+5/2 .
\]
Thus $D>1$, $q>1/2$. Take the nearer centre $\iota^2=-1$ of
$T$ and write $b_0=T-\iota$. We have
\[
 v(b_0)=q,\qquad z=-\iota-b_0^2/(2T),\qquad
 v(-\iota-11/2)=3 .
\]
The last assertion follows from the product of the two conjugate
expressions, $125/4$, since $-\iota\equiv11/2\bmod5$.
Use $\partial b_0$ as parameter derivative. In
$Q=b_0(T+\iota)/(2T)$ the logarithmic error is integral. By
factoring the terms of least order as in \eqref{eq:diff}, the
ordinary error in $y$ has order at least $\min(2,2q)$, hence that
in $h$ at least $\min(2,D+\min(2,2q))=2$. The ordinary error
in $l$ is integral. Applying the last identity of
\eqref{eq:fifthdiff} now gives
\[
 v(\partial b_0)\ge\alpha-1/2+\min(-1,2-r)\ge-1/2
\]
by $q+r=\alpha+5/2$, $\alpha\ge1$ and $q>1/2$. There are five
$z$ in the disc also in this case. In all cases at five the
zero-weight loss there is at most $30\Delta/2=15\Delta$, including
the case of 36 marks at loss $5\Delta/12$ each.

\subsection{The two costs and the usable heights}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:twodir}]
We record the actual charges. For a zero-weight mark of depth at
least $d_0\in[0,1]$ and derivative order at least $-h_1$ put
$a=l_0$, $b=h_0$ and $\mu(u,v)=1/u-1/v$. Write $R_m$ for the
mass $\int m\,d\mu$ to distinguish it from the summand $R$.
Lemma~\ref{lem:joint} gives upper bounds for the losses
\begin{align*}
 L_2(h_1,d_0)={}&h_1\Delta-\frac1{R_m}
 \bigg(\mu(1,a)\frac{\min(h_1+d_0,1)}2\\
 &\hspace{7mm}{}+\mu(a,b/2)\big(\min(h_1,1/2)+\min(h_1,1)/2\big)
             +\mu(b/2,2)\min(h_1,1/2)\bigg),\\
 L_3(h_1,d_0)={}&h_1\Delta-\frac1{R_m}
 \bigg(\mu(1,b/3)\frac{\min(h_1+d_0,1)}3
              +\mu(b/3,a)\frac{d_0}{3}\bigg).
\end{align*}
Indeed the order pairs are $(1,2),(2,2),(2,1)$ at two and
$(1,2),(1,1)$ on the two indicated intervals at three. A possible
third slot at two has just one entry and can be bounded below by
zero. Substitution of the preceding local estimates gives the
following upper bounds on the shortfalls from the target.
\begin{center}
\small
\begin{tabular}{@{}cllr@{}}
\toprule
$p$ & Condition & Charge & Upper bound\\
\midrule
2 & $n\le0$ & $36L_2(3/2,0)$ & $10.18313178$\\
 & $n=3$ & $36L_2(1,1/2)+3\sigma_0$ & $7.274883$\\
 & $n=5$ & $36L_2(1/3,1/2)+5\sigma_0$ & $4.531276$\\
 & $n\ge8$ & $6\sigma_0$ & $7.849594$\\
3 & $n\le0$ & $36L_3(1/2,1/2)$ & $4.466782$\\
 & $n>0$ & $30L_3(1/2,1/2)+2\sigma_0-3/2$ & $4.83884926$\\
5 & all & $15\Delta$ & $5.69420450$\\
\bottomrule
\end{tabular}
\end{center}
Use the steps of Section~\ref{sec:costs}. After clearing denominators
the polynomial for the fibre is $RN-LD$ at $T=Z^3$, where
\[
 N=(1-T^2)(1+4T-T^2)^5,\qquad D=64T(T^2+T-1)^5 .
\]
Here $|R|,|L|,|R+L|\le M_0$. Thus for $RN-LD$ the third
vertex up to sign is $N+D$. Use \eqref{eq:sphere} with 48
equal subintervals and vertices $N,D,N+D$. This gives the archimedean bound
$H_0+25.434027$, and $\Phi_m<-.35409597$.
The first inequality follows since $\sigma<\sigma_0$. Apply it
again with the summands interchanged to get the second one.
The two comparisons need no identification of their local columns.
Taking the larger summand in absolute value gives
\[
 H_0\le(P+\sigma\log2)/(\sigma-1)<114,\qquad P<34.22547 .
\]
For the additional claims, when the target is $8t^5$, the order
at two is 3 for odd $t$ and at least 8 otherwise. When $3\nmid st$
the order at three is zero in both orientations. Use the corresponding
lines of the table.
\end{proof}

\begin{cor}\label{cor:directed}
For \eqref{eq:scaled} write $B_k=\max(|s|^5,8k|t|^5)$.
In every case $B_3<5308416000^5$.
If $t$ is odd and $3\nmid st$, then $B_4<3906250000^5$.
\end{cor}
\begin{proof}
Write the two costs as $u,v$. If $v+\sigma\log k\le u$ then
$\sigma\log B_k\le H_0+u$ and $M_0\le(1+1/k)B_k$. Thus
\[
 (\sigma-1)\log B_k\le u+\log(k+1)-\log k.
\]
Use $u=P$ for $k=3$, $u=P-.372\log3$ for $k=4$.
The two eligibility tests are $\sigma\log3\le2.333\log2$ and
$\sigma\log4\le2.908\log2$. For the final numerical comparisons
one can use $5308416000=2^{19}\cdot3^4\cdot5^3$ and $3906250000=2^4\cdot5^{12}$.
\end{proof}

\subsection{Rational quartics and denominators}\label{sec:fden}

We first settle the cases other than \eqref{eq:scaled}. Define
$F_\epsilon(S,D)=S^4+10\epsilon S^2D^2+5D^4$.
The identity $(S+D)^5+(S-D)^5=2SF_+(S,D)$ and the substitution
$iD$ for $D$ explain the appearance of the two signs.
In each of the following cases $SD\ne0$.
\begin{enumerate}
\item In $A^2+b^4=c^5$ the two bases $A,b$ cannot both be odd
by reduction modulo four. The Gaussian factors are coprime and the
units are fifth powers. Write $A+ib^2=(D+iS)^5$. We have
$b^2=S F_-(S,D)$, $(S,D)=1$ and opposite parities.
The common factor divides five and if $5\mid S$ then $v_5(F_-)=1$.
Thus $F_-=d w^2$ with $d=\pm1,\pm5$. Modulo eight, $F_-$ is one
for odd $S$, five for even $S$. This forces $d=1,5$ respectively.
\item In the odd factor case for $A^2-b^4=c^5$ take
$S=(s+t)/2,D=(s-t)/2$. They are coprime and of opposite parities,
$S>0$, and $b^2=S F_+(S,D)$. The same gcd and order at five give
$F_+=d w^2$ and $S=d v^2$ with $d=1$ or 5.
\item In $a^2=m^5+n^5$ take $S=m+n>0,D=m-n$.
Equality $m=n$ would give $a^2=2$ by primitivity.
Write $\Psi=m^4-m^3n+m^2n^2-mn^3+n^4$.
Then $a^2=S\Psi$, $F_+=16\Psi$. Modulo $S$ we have
$\Psi\equiv5m^4$, and if $5\mid S$ then $5\nmid D$ and
$v_5(\Psi)=1$. Again $F_+=d w^2$, $S=d v^2$ with $d=1$ or 5.
\end{enumerate}
For all three set $X=d(S/D)^2$, $A_0=10\epsilon d$, $B=5d^2$.
Then $X(X^2+A_0 X+B)$ is a nonzero rational square and $A_0^2=20B$.

\begin{lemma}\label{lem:fdesc}
For $(A_0,B)=(-10,5),(-50,125),(50,125)$ there is no nonzero
rational $X$ for which $X(X^2+A_0X+B)$ is a nonzero square.
\end{lemma}
\begin{proof}
Consider $z(z^2+Cz+B)$ a nonzero square for $C=A_0$ or $-A_0/2$.
Replacing $z$ by $B/z$ multiplies it by $B^2/z^4$.
Of these two choices one can always take a reduced numerator prime
to five. For $B=125$ the only intermediate orders $v_5(z)=1,2$
would give orders 3 and 5 in the product. For $B=5$ there is no
intermediate order. Call the choice with numerator prime to five
normalized. Write $z=p/q$ in lowest terms, $q>0$.
Then $(pq,p^2+Cpq+Bq^2)=1$, so $|z|$ is a square.

A normalized value cannot be negative. For $C<0$ this follows
by sign. Otherwise $z=-m^2/n^2$ would make
$-m^4+Cm^2n^2-Bn^4$ a square with $(m,n)=1$.
For $C=5,25$ it is three modulo four. For $C=50$ opposite parities
again give three modulo four, and two odd arguments give 20 modulo
32. Thus every normalized value is a positive square.

Choose a normalized $X$ of least denominator for $C=A_0$.
Take successive roots
\begin{equation}\label{eq:twosteps}
 s^2-(X+A_0/2)s+B=0,\qquad r^2+(A_0-4s)r+B=0 .
\end{equation}
The first discriminant is $X^2+A_0X+B$, a square. We have
$s(s^2-(A_0/2)s+B)=Xs^2$, so a normalized root $s$ can be chosen
and is a positive square. The next discriminant is $16Xs$, and
$r(r^2+A_0r+B)=4sr^2$. Choose $r$ normalized in the same way.

For normalized $z=p/q$ the denominator of $z+C+B/z$ is exactly
$|p|q$. Apply this to $X=s-A_0/2+B/s$ and $4s=r+A_0+B/r$.
The denominators of $X,s,r$ cannot increase. Minimality makes
both inequalities equalities. Both positive numerators of $s,r$
must be one and $s=r=1/q$. But then $4=1+A_0q+Bq^2$, impossible
modulo five.
\end{proof}

\subsection{Descent to eight rational squares of bounded height}\label{sec:ftable}

We are left with $d=1$, $\epsilon=1$. Call $X>0$ admissible if
$X$ and $X^2+10X+5$ are rational squares. For a reduced fraction
$x=p/q$, $q>0$, put
\[
             H(x)=\max(|p|,q),\qquad W(x)=p^2+5q^2 .
\]
These rational heights are multiplicative heights. In the two
remaining cases $M_0<e^{114}<2^{165}$, so each fifth-power base
has absolute value less than $2^{33}$ and $H(X)<2^{68}$.

\begin{lemma}\label{lem:parent}
Every admissible $X\ne1$ has an admissible $t$ with
$H(t)^4\le3000 H(X)$ such that, writing $t=u^2$, $w^2=t^2+10t+5$,
\begin{equation}\label{eq:fparent}
 X=\frac{(r^2-5)^2}{4r(r^2+10r+5)},\qquad
 r\in\left\{t,-\left(\frac{w+2u}{t+1}\right)^2,
                  -\left(\frac{w-2u}{t+1}\right)^2\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:twosteps} with $A_0=10,B=5$. The first quadratic
has positive rational roots by its sum, product and discriminant.
A normalized $s$ is a square by the same coprimality argument.
The second has rational roots, and a normalized $r$ is a signed
square. Eliminate $s$ to obtain the displayed expression for $X$.

For normalized $y$ satisfying $y^2+ay+5=kxy$ with $a,k$ integral,
the denominator argument gives
$W(y)\le|k\,\mathrm{num}(x)-a\,\mathrm{den}(x)|$.
Indeed for $y=p/q$ the integer $pq$ divides $\mathrm{den}(x)$,
and multiplication by the quotient gives the expression inside
the absolute value. Therefore
\[
 W(s)\le6H(X),\qquad W(r)^2\le20W(s)\le120H(X).
\]
For the second inequality use $(4p-10q)^2\le20(p^2+5q^2)$ with
$s=p/q>0$. If $r>0$ take $t=r$. It is admissible and
$H(t)^2\le W(r)$.

Otherwise write $r=-a^2$ with $a=m/n$ reduced. There is an
integer $\ell$ with $\ell^2=-m^4+10m^2n^2-5n^4$, since
$r(r^2+10r+5)$ is a rational square. We have $a^2\ne1,5$
as either would give $X=1$. The two rational roots of
\[
           (1-a^2)u^2-4au+(5-a^2)=0
\]
are $u_\pm=(2mn\pm\ell)/(n^2-m^2)$. Each is nonzero.
For either one set $t=u^2$ and $w=a(t+1)+2u$. Substitution gives
$w^2=t^2+10t+5$ and $r=-((w-2u)/(t+1))^2$.

It remains to choose a small root. The four entries of the matrix
\[
 (n^2-m^2)\begin{pmatrix}1&u_+\\u_-&u_+u_-\end{pmatrix}
       =\begin{pmatrix}n^2-m^2&2mn+\ell\\2mn-\ell&5n^2-m^2\end{pmatrix}
\]
are integers. Their squares are at most $5(m^4+5n^4)$.
For the off-diagonal entries even the sum of their squares has
this bound, by $\ell^2$ and $(m^2-2n^2)^2\ge0$.
The matrix is an integral multiple of the outer product of the two
primitive denominator-numerator columns, by coprimality. Thus
$H(u_+)^2 H(u_-)^2\le5W(r)$. Choose the smaller height, obtaining
$H(t)^2\le5W(r)$ and the assertion.
\end{proof}

\begin{prop}\label{prop:ftable}
The admissible $X$ of height less than $2^{68}$ are exactly the
squares of the eight fractions $p/q$ in Table~\ref{tab:quarts}.
Consequently $a^2=m^5+n^5$ and $A^2+b^4=c^5$ have no solutions
under the conditions of this section, and the odd factor case of
$A^2-b^4=c^5$ gives just $(A,b,c)=(122,11,3)$.
\end{prop}

\begin{center}
\small
\refstepcounter{table}\label{tab:quarts}
\textbf{Table \thetable.} Rational points and their possible successors.\par\smallskip
\begin{tabular}{@{}rrrcrrr@{}}
\toprule
Row & $p/q$ & $q^2w$ & Bits of $H(t)$ & $r=t$ & $w-2u$ & $w+2u$\\
\midrule
1 & $1$ & $4$ & 1 & 2 & 1 & 3\\
2 & $1/2$ & $11$ & 3 & 4 & 5 & 3\\
3 & $19/3$ & $404$ & 9 & 6 & 7 & 5\\
4 & $79/44$ & $13361$ & 13 & 8 & 7 & [69]\\
5 & $181/1435$ & $4677364$ & 21 & [85] & [102] & [69]\\
6 & $32479/11514$ & $1612186411$ & 30 & [121] & [144] & [102]\\
7 & $2165881/642727$ & $6499054173604$ & 43 & [165] & [144] & [191]\\
8 & $20209601/92885672$ & $20188985439712961$ & 53 & [217] & [191] & [245]\\
\bottomrule
\end{tabular}
\end{center}
\capline{Here $u=p/q>0$, $t=u^2$ and $w>0$. The last three columns
give the row of $X$ in \eqref{eq:fparent}, or in brackets the bit
length of its reduced height when it is outside the range.}

\begin{proof}
The third column is checked by squaring, and the last three columns
by integer arithmetic in \eqref{eq:fparent}. For instance,
the first row has $t=u=1,w=4$. The three choices $r=1,-1,-9$
give $X=1/4,1,361/9$, the entries in rows $2,1,3$. The table
therefore proceeds from a parent to its possible successors, while
Lemma~\ref{lem:parent} goes from an unknown value to a smaller
parent at large height.

If $H(X)<16$ it
suffices to test squares of fractions with numerator and denominator
in $\{1,2,3\}$, giving just the first two rows. Since $16^3>3000$,
Lemma~\ref{lem:parent} gives strict descent for all larger heights.
The entries show closure in the stated range. This proves both
directions without any assertion about the rank of a curve.

The additive plus sign was already excluded by Lemma~\ref{lem:fdesc}.
For $a^2=m^5+n^5$ we have $S=g p$, $|D|=gq$ with $g=1$ for two
odd entries $p,q$ and $g=2$ otherwise. Indeed $g$ divides two, and
in the latter case $m,n$ are odd, forcing $p,q$ of opposite parities.
The square condition on $S$ leaves just row 1, giving a zero base.
For the odd factors of the difference $S=p,|D|=q$ with $p,q$ of
opposite parities. Requiring $p$ square leaves row 2, giving
$\{s,t\}=\{3,-1\}$ and the stated triple.
\end{proof}

\Needspace{10\baselineskip}
\section{The scaled fifth powers in a quintic field}\label{sec:quint}

We finish \eqref{eq:scaled} by extracting a square in a field with
five embeddings. Fixed divisibilities will allow us to divide two
linear forms in the coefficients of the square root by large
integers. A quadratic form then bounds the quotients using the two
separate estimates of Proposition~\ref{prop:twodir}.

\subsection{The square class}

\begin{lemma}\label{lem:quintlift}
Let $\theta=\sqrt[5]2$ and $U=-1+\theta^2+\theta^3$. If
$b^2=s^5+8t^5$, with $(s,t)=1$, $s$ odd, $st\ne0$, then
\begin{equation}\label{eq:quintlift}
       s+\theta^3t=U^j\gamma^2,\qquad j\in\{0,1\},\quad
       \gamma=a+b_1\theta+d\theta^2+e\theta^3+g\theta^4
\end{equation}
for integral coefficients, with $j\equiv t\bmod2$.
\end{lemma}
\begin{proof}
The discriminant of $X^5-2$ is $50000$, and the generators
$\theta,\theta-2$ are Eisenstein at two and five respectively.
Thus the integer ring is $\Z[\theta]$. The Minkowski bound is
$(4/\pi)^2(120/5^5)\sqrt{50000}<14$. At three, seven and thirteen
the factorization degrees are $1,4$. Indeed the fifth power map
is bijective in the prime field, and the remaining roots are
obtained using primitive fifth roots of unity of degree four.
Eleven is inert since the fifth roots of unity are in the prime
field but two is not a fifth power. Two and five are totally
ramified. The primes of norms $2,3,5,7,13$ are generated respectively by
\[
 \theta,\qquad 1+\theta,\qquad 1+\theta^2,\qquad
 1+\theta+\theta^2,\qquad 1-\theta^2+\theta^4 ,
\]
as is checked by their norms. This proves class number one.

The norm of the left side of \eqref{eq:quintlift} is $b^2$.
It is a unit at two. Away from two and five any prime dividing it
fixes $\theta^3=-s/t$ in the residue field and thus
$\theta=(\theta^3)^2/2$. Only one prime can occur over such a
rational prime, and its residue degree is one. At five there is
also just one such prime. Hence the ideal is square.
The real embedding of its generator is positive. The signature
$(1,2)$ gives four classes of positive units modulo squares.
The elements $\theta-1,U$ have norm one, and neither of these nor
their product is a square modulo two, as is seen from the odd
powers of $\theta$ in $\F_2[\theta]/(\theta^5)$. They generate
the four classes. In this ring the squares of units are
$1+x\theta^2+y\theta^4$ for $x,y\in\F_2$. Comparing
$1+t\theta^3$ times each inverse unit with this list gives just
$1$ for even $t$ and $U$ for odd $t$ as the possible unit classes.
\end{proof}

The five coefficients of $\gamma^2$ are
\begin{align}
 A&=a^2+4b_1g+4de,& B&=2ab_1+4dg+2e^2,\notag\\
 C&=2ad+b_1^2+4eg,& D&=2ae+2b_1d+2g^2,\label{eq:coeff5}\\
 E&=2ag+2b_1 e+d^2.&&\notag
\end{align}
Write $V_0=(A,B,C,D,E)$ and
\[
 V_1=(-A+2D+2C,-B+2E+2D,-C+A+2E,-D+B+A,-E+C+B).
\]
Equation~\eqref{eq:quintlift} requires $V_j=(s,0,0,t,0)$.

\subsection{Choosing the projection}

Set $u=2a+3b_1+d$, $v=e+g$. We shall use
\begin{equation}\label{eq:smallbox}
\begin{array}{c|cc|rr}
 j&x&y&\max |x|\ \text{allowed}&\max |y|\ \text{allowed}\\ \hline
 0&d/40&(d+5g)/80&1568&3073\\
 1&(-u+6v)/1440&(u+2v)/288&547&1667 .
\end{array}
\end{equation}

\begin{lemma}\label{lem:integral5}
The two projected coordinates are integers. In the second row,
$t$ is odd and $3\nmid st$.
\end{lemma}
\begin{proof}
The following are short residue tests on \eqref{eq:coeff5}.
We include a way to check the divisibilities using only the five
coefficients.
\begin{enumerate}
\item At two the constant coefficient of $V_j$ forces $a$ odd,
so normalize to $a=1$ by scaling all five input coordinates by
$a^{-1}$ modulo 64. The vanishing of entries of degrees $1,2,4$
is homogeneous and the parity of $s,t$ is unchanged.
Start with four zero coordinates modulo one. From modulus $n$ to
$2n$ add either zero or $n$ to each of $b_1,d,e,g$ and keep exactly
the lifts with those three output entries zero modulo $2n$.
For either $j$ the successive counts at moduli $2,4,8,16,32,64$
are $4,16,32,64,128,256$. On the final residues one obtains
\[
 \begin{array}{c|l}
 0 & 8\mid d,\quad 16\mid d+5g\\
 1 & 2\nmid t,\quad 4\mid v,\quad32\mid u+2v .
 \end{array}
\]
In the latter case $32\mid-u+6v$ by subtraction.
\item At three, for $j=1$ the same three zero conditions and
$(s,t)\not\equiv(0,0)\bmod3$ leave just two projective columns
\[
              (1,-1,1,0,0),\qquad(0,1,0,1,-1).
\]
Both give $3\nmid st$. Take both nonzero multiples, add three times
an arbitrary column modulo three and impose the three zeros modulo
nine. The 36 surviving columns have $9\mid u,v$.
\item At five work in $\F_5[T]/(T^5-2)$. The value $\gamma(2)$
is nonzero, since otherwise evaluation and first differentiation
at two in \eqref{eq:quintlift} give $s=t=0\bmod5$. Cubing the
identity gives
\[
       U^{3j}\gamma(2)\gamma=(s+T^3t)^3
\]
since $\gamma^5=\gamma(2)$. The coefficient of $T^2$ on the right
is zero. On the left, removing $\gamma(2)$, it is $d$ for $j=0$,
and for $j=1$ it is
$9a-4b_1-13d-2e+18g\equiv-2(-u+6v)\bmod5$.
\end{enumerate}
Combining the prime powers gives precisely the required integrality.
\end{proof}

\begin{lemma}\label{lem:box5}
The bounds in \eqref{eq:smallbox} hold under
Corollary~\ref{cor:directed}.
\end{lemma}
\begin{proof}
For the coordinate column $c=(a,b_1,d,e,g)$ define
\[
 Q(c)=60a^2+79b_1^2+104d^2+137e^2+181g^2,\qquad
 Q'(c)=60a^2+80b_1^2+105d^2+139e^2+183g^2 .
\]
With $c^{[2]}$ the column of the square in \eqref{eq:coeff5}, we have
\begin{equation}\label{eq:energy}
                    Q(c)^2\le60 Q'(c^{[2]}).
\end{equation}
Indeed put $w_i=\theta^i c_i$ for $0\le i<5$ and compute indices
cyclically. Then
\[
 \sum_i\Big(\sum_j w_jw_{i-j}\Big)^2
   =\Big(\sum_i w_i^2\Big)^2+
     2\Big(\sum_i w_iw_{i+1}\Big)^2+
     2\Big(\sum_i w_iw_{i+2}\Big)^2 .
\]
This follows by collecting the differences of the two inner indices.
The inner convolution on the left is $\theta^i c_i^{[2]}$ because
$\theta^5=2$. Applying $Q(c)\le60\sum_i w_i^2\le Q'(c)$, checked
with $1.148<\theta<1.149$, proves \eqref{eq:energy}.

For $j=0$ we have $c^{[2]}=(s,0,0,t,0)$.
Corollary~\ref{cor:directed} gives
$|s|\le5308416000$, $|t|\le2812000000$, since
$5308416000^5\le24\cdot2812000000^5$.
For $j=1$ use Lemma~\ref{lem:integral5} and the second bound in
that corollary, giving $|s|\le3906250000$, $|t|\le1953125000$.
Now $U^{-1}=-1+\theta^2-\theta^3+\theta^4$, whence
\[
 c^{[2]}=(-s+2t,-2t,s+2t,-s-t,s),\qquad
 Q'(c^{[2]})=487s^2+458st+1119t^2.
\]
Equation~\eqref{eq:energy} gives $Q(c)\le409200000000$ and
$Q(c)\le955000000000$ in the two cases respectively.
For each numerator $\sum l_i c_i$ in \eqref{eq:smallbox} use
\[
           \Big(\sum_i l_i c_i\Big)^2\le Q(c)\sum_i l_i^2/q_i,
           \qquad (q_i)=(60,79,104,137,181).
\]
After division by the denominator squared the bounds are strictly
less than $1569^2,3074^2$ in the first case and $548^2,1668^2$
in the second. Integrality finishes the proof.
\end{proof}

\subsection{Elimination over the residue fields}\label{sec:elim5}

At every $p\ge7$ we keep the zero projected pair. For other pairs
we describe necessary projective directions in terms of univariate
polynomial tests. No square-root extraction in a finite extension
is needed.

\smallhead{The first row.}
If $d=0\bmod p$ retain $x=0$. Otherwise divide the full column by
$d$ and denote the new fourth-degree coefficient by $z=g/d$.
Write $b$ for the new $b_1$ in this calculation. The three zero
conditions become
\[
 2ab+4z+2e^2=0,\qquad 2a+b^2+4ez=0,\qquad 2az+2be+1=0 .
\]
With $L=b-2z^2$ and $N=zb^2-1$ these imply $N=2Le$, so
\begin{equation}\label{eq:fiveplain}
            2(-b^3+4z)L^2-4bzNL+N^2=0 .
\end{equation}
Keep the direction $[2:1+5z]$ if any $b\in\F_p$ satisfies this
identity. It was obtained without dividing by $L$.

\smallhead{The second row.}
Put $r=a+b_1$. Substitute $b_1=r-a,d=u+a-3r,g=v-e$ in the
three zero conditions on $V_1$. They become
\begin{equation}\label{eq:second5}
 2ar+M=0,\qquad 2a(u-2r)+N=0,\qquad 2av+P=0 ,
\end{equation}
where
\begin{align*}
 M&=2e^2+(-8r+4u-8v)e+6r^2-8ru+12rv+2u^2-4uv+4v^2,\\
 N&=4e^2+(-12r+4u-4v)e+17r^2-12ru+4rv+2u^2,\\
 P&=-2e^2+(10r-4u+4v)e-8r^2+6ru-12rv-u^2+4uv .
\end{align*}
The relation $[x:y]=[6v-u:5(u+2v)]$ is an invertible projective
change at $p\ge7$. Scale the full column so $(u,v)=(u,1)$ or
$(1,0)$. For each $r\in\F_p$ take the following pair of quadratics
in $e$,
\[
  \begin{array}{c|cc}
    v=1 & M-rP & N-(u-2r)P\\
    (u,v)=(1,0)&P&(1-2r)M-rN .
  \end{array}
\]
A common root of $Ae^2+Be+C,De^2+Ee+F$ implies
$(AF-CD)^2-(AE-BD)(BF-CE)=0$, even if the leading terms drop
out. Test this necessary identity. In the first chart discard
$(u,r)=(-4,-1)$, since twice the first equation of
\eqref{eq:second5} plus the second and four times the third would
give $9=0$. Retain the projected direction if any remaining $r$
passes.

\begin{comp}\label{comp:quint}
In the closed boxes \eqref{eq:smallbox} take $y\ge0$ by negating
$\gamma$ if necessary. Apply the preceding tests in order at all
primes from seven through 173 for the first row and 131 for the
second. The surviving points are contained in
\[
      x=0\ \text{or}\ 3x+4y=0\quad(j=0),\qquad
      (x,y)=(0,0)\quad(j=1).
\]
The rectangles with $y\ge0$ have sizes
\[
 (2\cdot1568+1)(3073+1)=9\,643\,138,\qquad
 (2\cdot547+1)(1667+1)=1\,826\,460 .
\]
These counts include the two lines in the first case and the origin
in the second. Set them aside before the column labelled Start.
For $j=0$ the line $x=0$ has $3074$ points. The other line adds
$(-4l,3l)$ with $1\le l\le392$, leaving
$9\,643\,138-3074-392=9\,639\,672$. Each column headed by a
prime includes the test at that prime.
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$j$ & Start & 31 & 71 & 97 & 113 & 131 & 167 & 173\\
\midrule
0 & 9639672 & 582681 & 13883 & 1473 & 148 & 54 & 3 & 0\\
1 & 1826459 & 31886 & 286 & 42 & 10 & 0 & &\\
\bottomrule
\end{tabular}
\end{center}
For each row of constant $y$, repeat the $p$-bit period of allowed
residues of $x$ as in Lemma~\ref{lem:bits}. When $y=0\bmod p$,
keep $x=0\bmod p$ and keep the other residues exactly when the
direction at infinity was retained. Thus neither primitivity of the
projection nor nonvanishing of one fixed coordinate is required.
The containment on the two complete rectangles has also been
verified in Lean. The 37 and 29 individual tables need only contain
the required directions. Their generation is outside the proof,
and the implication from the equations to membership is checked
inside it.
\end{comp}

\subsection{Recovery on the remaining fibres}

\begin{prop}\label{prop:quint}
Under the stated inputs the only triple in \eqref{eq:scaled} is
$(A,b,c)=(7,3,-2)$.
\end{prop}
\begin{proof}
By Lemmas~\ref{lem:quintlift}--\ref{lem:box5} we can apply
Computation~\ref{comp:quint}. First take $j=0$. The coefficient
$a$ is odd. If $d=0$, the combination $b_1B+4eE-2aC$ in
\eqref{eq:coeff5} gives $10b_1 e^2=0$. Whether $b_1=0$ or $e=0$,
the two equalities $B=C=0$ force both to vanish. Then $E=0$
gives $g=0$ and $D=t=0$, excluded.

On the second line $d=-2g$, and we may suppose $g\ne0$.
Use $C+2E=0$ and $gB-b_1 E=0$ to get
\[
 b_1^2+8g^2+4(b_1+g)e=0,\qquad
 ge^2-b_1^2e-2b_1g^2-4g^3=0 .
\]
Multiplying the second equation by $16(b_1+g)^2$ and using the
first gives
\[
          b_1(4b_1^4+5b_1^3g-80b_1g^3-160g^4)=0 .
\]
The quartic has no projective zero modulo 13, by substitution of
the fourteen directions. Dividing out the gcd first shows that it
cannot vanish for $g\ne0$. Thus $b_1=0$ and $E=0$ gives $a=-2g$,
contradicting oddness.

For $j=1$ we have $u=v=0$. In \eqref{eq:second5} twice the first
equation plus the second gives
\[
       8e^2-28re+29r^2=\tfrac12\big((4e-7r)^2+9r^2\big)=0 .
\]
Thus $r=e=g=0$, $b_1=-a$ and $d=a$.
Now $U(1-\theta+\theta^2)^2=1+\theta^3$, so
$s=t=a^2$. Coprimality forces $s=t=1$, giving $b=3$, $A=7$,
$c=-2$. Direct substitution verifies $49-81=-32$.
\end{proof}

Together with Proposition~\ref{prop:ftable} this proves both
fifth-power assertions. The scaled branch uses the directed
comparison twice and the square class in Lemma~\ref{lem:quintlift}.
The Gaussian branch uses neither.

\clearpage
\section{Seven and the modular curves}\label{sec:seven}

Take $a^2+b^3=c^7$, $a>0$, $bc\ne0$, $(b,c)=1$. The squarefree
part of $c$ is too expensive to run through using our bounds. We
instead use a representation to obtain a finite set of curves. This
section gives the map into that set, including the rational scales
for the two coordinates used in Section~\ref{sec:arcs}. The spectral
comparison enters already in ruling out a rational isogeny. The
steps are to identify the possible residual representations, to
construct both pairing classes of the corresponding twists of
$X(7)$, and to determine the scales of the covariants on the
models that survive locally. Only then do we impose height bounds
on their rational points.

\subsection{Choice of twist}

Put
\[
 E_0:\ y^2=x^3+3bx-2a,\qquad
 \Delta=-1728c^7,\qquad c_4=-144b,\qquad j_E=1728 b^3/c^7 .
\]
Here $j_E$ denotes the elliptic invariant, so
$j_E=1728j$ with $j=b^3/c^7$ as in the height calculations.
In particular $j_E\notin\{0,1728\}$. Take $E$ to be the quadratic
twist by $d_2$ as below and also by $-3$ if $3\mid c$. Each factor
is unramified at the other prime. Outside two and three, the curve
has good reduction off $c$ and multiplicative reduction at
$\ell\mid c$ with minimal discriminant order $7v_\ell(c)$.
We detail the small primes, using Tate's algorithm in the form of
\cite[Section~3.2]{Cremona}. Write $r,s$ for the conductor
orders at two and three.

If $2\mid c$, choose $d_2=\epsilon\in\{\pm1\}$ with
$\epsilon a\equiv1\bmod4$. Put $u=\epsilon a/b$.
Here $u\equiv-1\bmod4$ and $u^2+b=c^7/b^2$. Translate
$x\mapsto x+u$, $y\mapsto y+x$. Then $a_1=2$, $a_2=3u-1$,
$a_3=0$ and $128\mid a_4,a_6$ locally. Scaling down by two makes
$c_4$ a unit and gives multiplicative reduction with discriminant
order $7v_2(c)-6$ and $r=1$.

For $c$ odd we obtain the following table. In its first two rows
choose $\epsilon=\pm1$ with $\epsilon a\equiv3\bmod4$.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Condition & $d_2$ & $v_2(\Delta_{\min})$ & Type & $r$\\
\midrule
$a$ odd, $4\mid b$ & $2\epsilon$ &0&good&0\\
$a$ odd, $2\parallel b$ & $2\epsilon$ &12&$\mathrm{III}^*$&5\\
$a$ even, $b\equiv1\bmod4$ &1&6&$\mathrm{III}$&5\\
$a$ even, $b\equiv3\bmod4$ &2&12&$\mathrm I_3^*$&5\\
\bottomrule
\end{tabular}
\end{center}
Indeed $y\mapsto y+4$ in the first two rows gives
$a_3=8,\ a_4=12b,\ a_6=-16(\epsilon a+1)$. One can scale down
in the first row. In the second row the triple and subsequent double
roots are zero and $v_2(a_4)=3$. In the third row translate
$x\mapsto x+1$ to get $4\mid a_6$, $v_2(a_4)=1$ and $v_2(b_8)=2$.
In the last row the auxiliary cubic is $X(X+1)^2$. Translation by
two in $x$ gives $a_2=6,\ a_4=12(1+b)$ and
$a_6=8(1+3b-2a)$ of order four. Translate by four in $y$ to
get $a_3=8$ and $32\mid a_6$. The next test has $a_4/8$ even.
Move the double root by translating $x$ by a multiple of four.
Now $a_3/8$ is odd, terminating the test.

If $3\mid c$, first translate $x\mapsto x+u$ with $u=a/b$ on
$E_0$. The right side is
\[
 x^3+3ux^2+3(u^2+b)x+u(u^2+b).
\]
Twist by $-1/3$ in the class of $-3$. The result is integral,
$c_4$ is a unit and $v_3(\Delta_{\min})=7v_3(c)-3$, so $s=1$.
If $3\nmid c$, translate by $-a$ in $x$. Then $v_3(a_4)=1$ and
$3\mid a_6$. Order one of $a_6$ gives type $\mathrm{II}$ and $s=3$.
Otherwise $v_3(b_8)=2$, giving type $\mathrm{III}$ and $s=2$.

\Needspace{7\baselineskip}
\subsection{Irreducibility by a second use of the six roots}

\begin{lemma}\label{lem:rep}
Assume Lemma~\ref{lem:six}. The representation on $E[7]$ is
absolutely irreducible.
\end{lemma}
\begin{proof}
A stable line would lead, after twisting and taking a quotient,
to a rational point of order seven. The parameter of this point
would give a relation $n+(m-n)=m$ excluded by Lemma~\ref{lem:six}.
We first determine the character needed for the twist.

Suppose there is a stable line over $\F_7$, of character $\chi$.
The quotient has character $\omega/\chi$, with $\omega$ the
cyclotomic character modulo seven.

If $3\nmid c$, the curve has potentially good reduction there. The
finite inertia image on the $7$-adic Tate module injects on reduction
modulo seven since the congruence kernel is torsion-free. Thus over
the field of the $7$-torsion the curve has good reduction by the
N\'eron--Ogg--Shafarevich criterion, and the ramification index $e$
is the order of this inertia image. Since the discriminant has order
three modulo twelve, $12\mid3e$. But inertia would be triangular
of determinant one, in a group of order $7\cdot6$. Hence $3\mid c$.

Now reduction at three is multiplicative. Over the maximal unramified
extension the component group has order $7v_3(c)-3$, prime to seven.
The smooth identity component reduces to a torus, and multiplication
by seven is invertible on the formal group. The inertia invariants in
$E[7]$ therefore have dimension exactly one. Inertia acts unipotently
and nontrivially, so this is the unique stable line. Arithmetic
Frobenius acts there by $3$ or $-3$ according to the splitting of
the torus. In particular $\chi^2(\mathrm{Frob}_3)=2$ in $\F_7$.

The character $\chi^2$ has order dividing three and is unramified at
three and at every $\ell\ge5$ other than seven by semistability.
It is unramified at two as well. Otherwise we would have a totally
and tamely ramified cyclic cubic extension at two, impossible since
tame inertia would inject into $\F_2^\times$. In the compositum cut
out by $\chi^2,\omega^2$ the inertia at seven is cyclic of exponent
dividing three and maps onto the image of $\omega^2$. Thus
$\chi^2/\omega^{2i}$ is unramified at every finite place for some
$i\in\{0,1,2\}$. Minkowski's discriminant bound makes it trivial.
Evaluation at three forces $i=1$.

Twist $E$ by $\chi/\omega$, now of order at most two, obtaining $D$.
The line $L$ on $D[7]$ has character $\omega$ and the quotient
character is trivial. It is on $D'=D/L$ that we get a rational point
$T$ of order seven, generating the kernel of the dual isogeny. We
must compute $j(D'/\langle T\rangle)$.

Put the pair $(D',T)$ in the form
\[
       y^2+(1-C)xy-By=x^3-Bx^2,\qquad T=(0,0).
\]
Indeed move the point to the origin and the tangent to $y=0$, then
scale to make $a_2=a_3$. Both are nonzero since $T$ is neither a
point of order two nor a flex. The abscissae of $2T,3T,4T$ are
$B,C,B(B-C)/C^2$, respectively. Here $C\ne0$, and $4T=-3T$ gives
$B(B-C)=C^3$. Put $t=B/C=m/n$ in lowest terms. Then
$C=t(t-1),\ B=tC$. Write
\begin{align*}
 U&=mn(m-n), & Q&=m^3-8m^2n+5mn^2+n^3,\\
 g_0&=(m^2-mn+n^2)(Q^2+245QU+2401U^2).
\end{align*}
The parameter $t$ describes $D'$. The quotient by $\langle T\rangle$
recovers $D$, whose invariant is $j_E$. Thus V\'elu's formula
\cite[Theorem~5.15]{Velu} gives
\[
                \frac{1728 b^3}{c^7}=\frac{g_0^3}{UQ^7}.
\]
For an explicit verification set $n=1$, put the curve in short
form $(A_0,B_0)=(-c_4/48,-c_6/864)$, and use the three abscissae
$X\in\{0,B,C\}+b_2/12$. Subtract $10\sum_X(3X^2+A_0)$ from $A_0$
and $14\sum_X(5X^3+3A_0X+2B_0)$ from $B_0$. Expanding gives
$c_4'=g_0$ and $\Delta'=UQ^7$ on the quotient, with $U^7Q$ the
input discriminant. Homogenization gives the formula.

At any $\ell\mid U$ both $Q,g_0$ are units, as seen by setting
$m=0,n=0$ or $m=n$ separately. Primitivity gives
$v_\ell(U)=7v_\ell(c)-v_\ell(1728)$. Since $Q$ has no projective
root modulo three and $v_3(j_E)<0$, we have $v_3(U)\ge4$. Every
positive order in $U$ away from two and three is at least seven.
Apply Lemma~\ref{lem:six} to $n+(m-n)=m$, a contradiction.
Finally any stable line over an extension of $\F_7$ must be an
eigenline of complex conjugation. Its two distinct eigenvalues
$1,-1$ have their eigenlines defined over $\F_7$.
\end{proof}

\subsection{Levels and a calculation at five}

Write $N_E$ for the conductor of $E$. We use the level in
\cite[Eq.\ (2) and Theorem~3]{Sik},
\[
       N_7=N_E\Big/\!
       \prod_{\substack{\ell\parallel N_E\\
                        7\mid v_\ell(\Delta_{\min})}}\ell .
\]
Here $E$ is an elliptic curve over $\Q$, the residual prime
$7$ is at least five, and Lemma~\ref{lem:rep} rules out any
Galois-stable line in $E[7]$. These are the hypotheses for
the quoted level formula. For
$\ell\ge5$ distinct from seven, each $\ell\mid c$ occurs just
once in the conductor and has discriminant order $7v_\ell(c)$.
At the residual prime itself, $7\nmid c$ gives good reduction.
If $7\mid c$ the reduction is multiplicative, $7\parallel N_E$
and $7\mid v_7(\Delta_{\min})$. The stated level formula includes
this prime in the product as well. At two and three the multiplicative
orders found above are prime to seven. We therefore obtain a
weight-two newform of trivial character at level $2^r3^s$,
$r\in\{0,1,5\}$, $s\in\{1,2,3\}$, giving the representation
modulo seven.

The dimensions of the new spaces, by the genus formula and
oldform multiplicities \cite{Stein}, are
\[
\begin{array}{c|rrrrrrrrr}
 N&3&6&9&18&27&54&96&288&864\\ \hline
 \dim S_2^{\rm new}(N)&0&0&0&0&1&2&2&5&16 .
\end{array}
\]

\begin{comp}\label{comp:new}
All residual representations needed here come from quadratic twists of
the short equations $y^2=x^3+Ax+B$ in rows $1$--$7$ below.
\end{comp}
\begin{proof}
The new dimensions sum to $26$. The list below accounts for
$22$ of them. We will use $T_5$ to exclude the remaining four
dimensions at level $864$, and inertia at three to exclude the
last row of the list.

In each row use the short equation twisted by $d_0 z$, where $z$
runs through the ordered list in the fourth column. We give the
traces as ordered pairs $(a_5,a_7)$ in the same order. Put
$Z=(1,-1,3,-3)$. The data are obtained by Tate's algorithm and
point counting (\file{curves.gp}, \file{curves.py}).
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}crrllr@{}}
\toprule
Row & $(A,B)$ & $d_0$ & $z$ & $(a_5,a_7)$ & Level\\
\midrule
1 & $(0,2)$ & $-3/2$ & $1$ & $(0,-1)$ &27\\
2 & $(21,26)$ & $3/4$ & $1,-3$ & $(3,-1),(-3,-1)$ &54\\
3 & $(-21,20)$ & $1/3$ & $1,-1$ & $(2,-4),(2,4)$ &96\\
  & & & $3,-3$ & $(-2,4),(-2,-4)$ &288\\
4 & $(3,0)$ & $1$ & $1,3$ & $(-4,0),(4,0)$ &288\\
5 & $(-3,6)$ & $1$ & $Z$ & $(-1,-3),(-1,3),(1,3),(1,-3)$ &864\\
6 & $(-6,6)$ & $2$ & $Z$ & $(2,-3),(2,3),(-2,3),(-2,-3)$ &864\\
7 & $(6,-2)$ & $2$ & $Z$ & $(-2,1),(-2,-1),(2,-1),(2,1)$ &864\\
8 & $(-9,0)$ & $1$ & $1$ & $(2,0)$ &288\\
\bottomrule
\end{tabular}
\end{center}
These triples of level and traces are distinct, so by modularity they
supply $22$ independent normalized newforms. The use of $a_7$ here
is in characteristic zero. It remains to account for four dimensions
at $864$.

Here are details permitting the small Hecke calculation to be made
without a database of forms. For $n=864/2^i3^j$, $0\le i,j\le2$,
the traces of $T_5^m$ on $S_2(n)$, $0\le m\le4$, are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{\qquad}rrrrrr@{}}
\toprule
$n$&0&1&2&3&4& $n$&0&1&2&3&4\\
\midrule
864&121&$-10$&612&$-40$&6192&216&25&$-2$&108&$-8$&1080\\
288&33&$-10$&132&$-40$&912&72&5&$-2$&12&$-8$&48\\
96&9&$-10$&36&$-40$&144&24&1&$-2$&4&$-8$&16\\
432&55&$-6$&252&$-24$&2592&144&13&$-6$&36&$-24$&144\\
48&3&$-6$&12&$-24$&48\\
\bottomrule
\end{tabular}
\end{center}

For clarity we describe \file{t5.py}. Use the Manin presentation of
relative homology and the integration pairing \cite{Stein}. On
$\PP^1(\Z/n)$ form the two permutations
\[
             S(c,d)=(d,-c),\qquad R(c,d)=(d,-c-d).
\]
The $S$-orbits are edges with opposite orientations identified with
opposite signs. The $R$-orbits are vertices with the sum of the
incident symbols zero. The program checks the orbit sizes two and
three and connectivity. Eliminate the edges of a spanning tree from
the leaves inwards. The last relation follows by summation. Act on
each symbol by the sum of the six maps $z\mapsto5z$ and
$z\mapsto(z+r)/5$, $0\le r<5$, using continued fractions to decompose
the images into unimodular symbols. Check the relations before and
after the operation.

The cusps are the orbits of $(c,d)\mapsto(c,c+d)$. For a reduced
endpoint $x/y$ label its cusp by $(t,h,x(y/t)\bmod h)$, with
$t=(y,n)$ and $h=(t,n/t)$. The program verifies these labels on
the orbits. Each of the six maps induces the same permutation $P$
multiplying the last coordinate by five, since $h\mid12$ and
$5^2\equiv1\bmod h$. The boundary action is checked on every symbol.
Subtract $6^m(\#\mathrm{Fix}(P^m)-1)$ from the relative trace for
the degree-zero boundary, then divide by two for the holomorphic
part, using reality of the eigenvalues. Signed 64-bit products and
sums are covered by the test $\dim\cdot B^4<2^{63}$ with $B$ the
maximum absolute row sum of the relative matrix.

Invert the oldform multiplicities by applying $(1,-2,1)$ in each of
$i,j$, the inverse of the local divisor-count series. This gives the
new traces $(16,0,88,0,808)$ at $864$. Subtracting the twelve
indicated systems leaves $(4,0,52,0,676)$. Newton's identities give
the characteristic polynomial $(X^2-13)^2$. Its reduction has no
root in $\F_7$. At five, however, the eigenvalue must be congruent to
the integral curve trace if $5\nmid c$, and to $\pm6$ if $5\mid c$
by \cite[Proposition~5.1]{Sik}. This excludes the residual four
dimensions.

For the remaining forms the trace congruences at almost all primes,
Chebotarev and Brauer--Nesbitt give isomorphic semisimplifications.
Lemma~\ref{lem:rep} makes this an actual isomorphism. It exists over
$\F_7$ since the intertwining equations are linear over $\F_7$
and any nonzero intertwiner is invertible. Row~8 is the twist by
three of $y^2=x^3-x$, good at three before twisting. Its inertia
image at three has order two, whereas ours has order divisible by
four or contains an element of order seven, as in the first two local
arguments of Lemma~\ref{lem:rep}. This removes row~8.
\end{proof}

\subsection{A single construction of the plane models}

Twisting both sides of an isomorphism on seven-torsion preserves the
pairing multiplier and the two $j$-invariants. Thus we can use the
untwisted short equations in Computation~\ref{comp:new}. The two
classes of multiplier modulo squares have representatives $1,-1$.
We call them direct and reverse. The equations $F^+_{A,B}$,
$F^-_{A,B}$ of \cite[Theorem~1.1]{Fisher}, with the modular
interpretation of \cite{PSS,Fisher}, give the two twists of $X(7)$.
In the variable order $x,y,z$ of that theorem, the two forms are
\begin{align*}
 F^+_{A,B}={}&Ax^4+7Bx^3z+3x^2y^2-3A^2x^2z^2-6Bxyz^2-5ABxz^3\\
             &+2y^3z+3Ay^2z^2+2A^2yz^3-4B^2z^4,\\
 F^-_{A,B}={}&-A^2x^4+2ABx^3y-12Bx^3z-(6A^3+36B^2)x^2y^2+6Ax^2z^2\\
             &+2A^2Bxy^3-12ABxy^2z+18Bxyz^2+(3A^4+19AB^2)y^4\\
             &-(8A^3+42B^2)y^3z+6A^2y^2z^2-8Ayz^3+3z^4 .
\end{align*}

An isogeny of degree three interchanges the classes, since three
is a nonsquare modulo seven. In row~1 the subgroup over abscissa
zero gives the quotient $(0,-54)$, the $-3$ twist of the original.
Hence by simultaneous twisting only its direct form is needed. In
row~2 replace the reverse case by the direct form of $(-459,3834)$,
the quotient at abscissa $-3$. Both assertions follow by substituting
the abscissa $u$ into $3u^4+6Au^2+12Bu-A^2=0$ and applying the
one-pair version of V\'elu's formula above.

Thus seven reference equations first give fourteen pairing choices.
The identification in row~1 reduces this to thirteen, with the
reverse choice in row~2 represented by the direct form for $2'$.
Six forms will be excluded at two. The seven remaining forms carry
model numbers $4$ through $10$, distinct from the row numbers in
Computation~\ref{comp:new}. In particular model~8 comes from row~6.

For a ternary quartic $F$ write $H_F$ for its Hessian matrix and
define
\begin{equation}\label{eq:cov}
 h=-\frac{\det H_F}{54},\qquad
 k=\frac19\det\begin{pmatrix}H_F&\nabla h\\(\nabla h)^t&0\end{pmatrix},
 \qquad J=\frac1{14}\det\frac{\partial(F,h,k)}{\partial(x,y,z)} .
\end{equation}
The gradients in the bordered matrix are columns. Define $I$ by
applying the fourth power of the operator
$\det(\partial/\partial x_{ij})_{1\le i,j\le3}$ to
$\prod_{i=1}^3 F(x_{i1},x_{i2},x_{i3})$, then dividing by $5184$.
Set $g=1728I$. We will use
\begin{equation}\label{eq:j}
           j_E=\frac{1728 k^3}{g h^7},\qquad J^2=k^3-g h^7
                       \quad\text{on }F=0 .
\end{equation}

\begin{lemma}\label{lem:quart}
The identities \eqref{eq:j} hold on the indicated twists.
At any $p\nmid42$ where $F$ is integral and $I$ is a unit,
$F,h,k$ have no common projective zero in the geometric special fibre.
\end{lemma}
\begin{proof}
By the chain rule, under $F\mapsto F\circ L$ the quantities $h,k,J,I$
pick up the factors $\det(L)^{2,6,9,4}$ respectively in addition to
composition. Scaling $F$ by a constant scales these quantities by
its powers $3,8,12,3$. Since a smooth plane quartic has its canonical
embedding in the plane, over the algebraic closure it suffices in
characteristic zero to work with
$F_0=x^3y+y^3z+z^3x$. There $I=1$, and the identity involving $J$
follows by polynomial division by $F_0$. The division, and also that
for each integral equation used below, is recorded in \file{syzygy.py}.
In detail take lexicographic leading terms and repeatedly subtract
a multiple of $F$ cancelling the leading monomial of
$J^2-k^3+g h^7$. Each division of leading monomials is exact over
$\Q$ until the remainder is zero.

For $F_0$ in characteristic zero or prime to $42$,
$h=x^5z+y^5x+z^5y-5x^2y^2z^2$. On the torus take
$u=x^3y/(y^3z)$, $v=y^3z/(z^3x)$. The determinant of the exponent
matrix in the chart $z=1$ is seven. Thus these are \'etale
coordinates, the curve is smooth there, and on it
\[
  1/v=-(u+1),\qquad
  \frac{h}{(xyz)^2}=u+v+1/(uv)-5
                 =\frac{u^3-5u^2-8u-1}{u(u+1)}.
\]
The numerator has discriminant $7^4$. The three coordinate points
are smooth with simple zeros of $h$ by direct differentiation.
Thus $h$ has $24$ simple zeros. At each the Hessian has rank two
since the differential of its determinant is nonzero. Its kernel
is tangent to the affine cone and independent of the radial vector
$P$ by $H_{F_0}P=3\nabla F_0(P)$. On this kernel $dh$ is nonzero,
so the bordered determinant does not vanish.

The displayed candidate for $j_E$ is invariant under the deck group
$\mathrm{PSL}_2(\F_7)$ and has degree $24\cdot7=168$. The modular
$j$ is the quotient by this group, with ramification indices
$3,2,7$ over $0,1728,\infty$ respectively \cite{PSS,Fisher}.
Hence the two functions differ by a fractional linear map.
The poles have order seven, the zeros have order divisible by
three, and the zeros after subtracting $1728$ have even order by
the $J$ identity. This fixes all three values.

Finally work over a finite extension of $\Q_p$ and write
$F=F_0\circ L$, absorbing a constant into $L$. The Smith orders
$\alpha\le\beta\le\gamma$ of $L$ sum to zero since $I$ is a unit.
In $L=U\operatorname{diag}(\pi^\alpha,\pi^\beta,\pi^\gamma)V$,
both $U,V$ are integral invertible. Every monomial of $F_0\circ U$
surviving reduction has nonnegative weight by integrality of
$F\circ V^{-1}$. If $\beta<0$ the reduction contains a line.
If $3\alpha+\gamma<0$ it is singular at the first coordinate point.
Smoothness rules out both, forcing all orders zero. Transport the
assertion for $F_0$ by this integral change of variables.
\end{proof}

\subsection{The integral scales}

Take primitive integral coordinates for a point with our $j_E$. Put
$d=h/c$. By \eqref{eq:j},
\[
 k^3=g d^7 b^3,\qquad J^2=-g d^7 a^2,\qquad
                    -g d^7=n_0^6,\quad n_0\in\Q_{>0}.
\]
The last assertion follows since the left side is both a square
and a cube. For $e=v_p(g)$, $D=v_p(d)$, coprimality of $b,c$ gives
\begin{equation}\label{eq:scale}
    7D=\min\{7v_p(h),3v_p(k)-e\},\qquad D+e\equiv0\pmod6.
\end{equation}
In particular $D=0$ at the good primes of Lemma~\ref{lem:quart}.

\begin{prop}\label{prop:planes}
Every solution gives a primitive point on one of the seven forms
$F_i$ below, with
\[
          a=|J|/n_0^3,\qquad b=-k/n_0^2,\qquad c=h/d .
\]
Here $F_i(X)=F^+_{A,B}(L_i X)/q_i$ with $X=(x,y,z)^t$. An entry
$2'$ is the direct model on the three-isogenous curve of row~2,
representing the reverse pairing for that row. The other displayed
models all use the direct pairing, with both types identified
in row~1. We keep the model indices of the computational records.
\end{prop}
\begin{center}
\small
\refstepcounter{table}\label{tab:sevenmodels}
\textbf{Table \thetable.} Quartic models and the change of variables.\par\smallskip
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cccrrrr@{}}
\toprule
Model $i$& Row, pairing & Rows of $L_i$ & $q_i$ & $I$ & $d$ & $n_0$\\
\midrule
4&1, both& $(2,0,0),(0,2,0),(0,0,1)$&16&$-27$&1&6\\
5&3, direct& $(8,-3,-5),(32,-3,25),(2,-3,1)$&$-157464$&$-24$&72&864\\
6&4, direct& $(0,0,-3),(-3,0,0),(1,1,0)$&$-27$&144&$-12$&144\\
7&5, direct& $(-1,0,2),(-3,4,-2),(-1,0,0)$&32&$-432$&4&48\\
8&6, direct& $(-2,0,0),(-2,-4,-2),(-1,-1,0)$&8&$-216$&8&96\\
9&7, direct& $(-2,0,0),(-2,-4,6),(0,1,0)$&72&$-216$&8&96\\
10&2, reverse $(2')$& $(0,-9,21),(-72,-189,81),(0,-1,1)$&746496&$-54$&$1/2$&3\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
The determinants are $4,972,9,8,4,12,864$ respectively. Change
coordinates over $\Q$ before taking a primitive vector. In particular
we never transfer a primitivity condition through a matrix of
nonunit determinant. The equalities of forms with the seven inputs
of the next section can be checked at $z=1$, $x,y\ge0$ integral,
$x+y\le4$, by triangular interpolation. The covariants $h,k,J$ in
these coordinates have integral coefficients, as checked in
\file{syzygy.py}. Only $2,3,7$ remain in \eqref{eq:scale}.

We describe the full local test (\file{planes.py}). It applies also
to the other six equations, divided by their contents. Normalize any
unit coordinate to one and let the others be $x+p^r X,y+p^r Y$,
initially $r=1$ with all pairs of residues. For a polynomial $f$ of
total degree $m$ after substitution, the ideal of its values on
$\Z_p^2$ is generated by the values at integers $X,Y\ge0$ with
$X+Y\le m$. Indeed expand in
$\binom{X}{i}\binom{Y}{j}$, $i+j\le m$. The coefficients are
finite differences on the triangle and the basis is integer-valued
by continuity. Apply this also to $f-f(0,0)$.

Thus if the minimum valuation on the triangle is $l$, use $[l,\infty]$
as the interval of possible orders, shortened to $\{l\}$ if every
difference has order greater than $l$. Discard the box for a fixed
finite order of $F$. For $h,k$ take the interval for the minimum in
\eqref{eq:scale}. Intersect it with $-7e+42\Z$. Discard an empty
intersection, record the unique $D$ for a singleton, and otherwise
split into the $p^2$ boxes at the next precision. The charts may
overlap. This terminates by depth six. For the six omitted cases
the numbers of boxes visited at two, by successive depth, are
\[
\begin{array}{c|c|r}
\text{row and pairing}& I & \text{numbers of boxes}\\ \hline
2+&-221184&12,24,24,24,24\\
3-&408146688&12\\
4-&6912&12\\
5-&442368&12,24\\
6-&6912&12\\
7-&559872&12
\end{array}
\]
None survives. For the seven displayed forms the only possible
orders at $2,3,7$, respectively, are
\[
 (0,0,0),\ (3,2,0),\ (2,1,0),\ (2,0,0),\
 (3,0,0),\ (3,0,0),\ (-1,0,0).
\]
The sign of $d$ is opposite to that of $g$. This gives the table
and the recovery formulas.
\end{proof}

\Needspace{12\baselineskip}
\section{Two heights and the real arcs}\label{sec:arcs}

Let $A=a^2$, $B=|b|^3$, $C=|c|^7$, $D=\max(B,C)$ and
$H=\log M=\log\max(A,B,C)$. The letter $j$ in the height calculation
denotes $b^3/c^7$, equal to $j_E/1728$. The
quantity $C/D$ is small near a zero of the sextic in \eqref{eq:cov}.
Thus the bound for $C$ on its own is least informative just where a
short arc needs a large denominator. We keep the ratio in the bound.

\begin{prop}\label{prop:arcsize}
Assume $\G$ and the indicated numerical comparisons. For a solution
on model $i$ of Proposition~\ref{prop:planes} we have
\begin{equation}\label{eq:arcsize}
 M<(2^{95})^{42},\qquad C^{11}<R_i^{84}D^9 ,
\end{equation}
where $(R_4,\ldots,R_{10})=(13500,36300,57600,57600,57600,57600,51400)$.
\end{prop}

To see the purpose of the two bounds, let $q$ be the largest
absolute coordinate of a primitive point. On a fixed chart $k$ and
$h$ are homogeneous of degrees $14$ and $6$. Thus $B$ and $C$
both scale as $q^{42}$ and $D/C$ depends only on the normalized
point. Away from $h=0$ we bound this ratio and use
$C^2<R_i^{84}(D/C)^9$ to bound $q$. Near a zero of $h$, the
covariant $k$ stays nonzero by Lemma~\ref{lem:quart}, so we use
the bound for $M$. Section~\ref{sec:arcproof} turns these bounds
on $q$ into vanishing statements for integral cubics. In the order
of the tests, $42$ cubics are certified by the bound for $M$ and
$17\,940$ by the coupled inequality.

\subsection{The degree-nine map}\label{sec:degree9}

Use a form of the map in \cite[formula (24)]{Vid}. Take
$\xi^2+\xi+2=0$, $\eta=1+2\xi$, $\eta^2=-7$. In this calculation
write $u=W-1$ and
\begin{align*}
 f&=(-275+87\xi)+(-1184-10208\xi)W
          +(9024+10208\xi)W^2+(-362-87\xi)W^3,\\
 r&=31+13\xi+(18-13\xi)W,\qquad h_9=3Wrf'-(r+7Wr')f,\\
 N_9&=49f^3,\qquad D_9=27Wr^7,\qquad
                  N_9-D_9=-7\eta u h_9^2.
\end{align*}
Put $J_9=N_9/D_9$. Direct differentiation gives
\begin{equation}\label{eq:log9}
       \frac{WJ_9'}{J_9}=\frac{h_9}{fr},\qquad
       \frac{WJ_9'}{J_9-1}=\frac{\eta f^2}{u h_9 r}.
\end{equation}
Take the fibre $J_9(W)=j$ in two ways, using the hexagonal marks of
Section~\ref{sec:flags},
\[
 \mathrm{A54}:\ W=Z^6,\qquad
 \mathrm{C108}:\ T=Z^6,\quad W=-\frac{(T-1)^2}{4T},
                         \quad u=-\frac{(T+1)^2}{4T}.
\]
Substitute homogeneously in degree nine in both numerator and
denominator.

Every mark is nonrational. Otherwise $Z\in\Q(\zeta)$ with
$\bar Z=1/Z$. Conjugation of $\xi$ alone reverses the two coefficient
lists of length ten, so $J_9(W)=J_9(1/W)$. After clearing denominators
the possible nonzero finite roots are $\pm1,64,1/64$ and those
satisfying one of the following equations in $X=W+W^{-1}$,
\begin{align*}
 262144X^3-167936X^2-6776576X+12951287&=0,\\
 262144X^3+18096128X^2-444477504X-1162853399&=0.
\end{align*}
Both cubics are irreducible modulo three, while $X$ is rational in
either construction. In A54, $W$ has norm one, and $W=-1$ would
require $i\in\Q(\zeta)$. In C108, $W\in[0,1]\cap\Q$, and $W=1/64$
would give $T+T^{-1}=31/16$, with discriminant $-63/256$ nonsquare
in this quadratic field. The endpoints give a pole or $j=1$.

Ramification is unchanged away from $2,3,7$. Indeed the absolute
norms of $\Res(f,r)$, $f(0)$, $r(0)$ and $h_9(1)$ are, respectively,
$2^{28}7^{11}$, $2^{14}7$, $2^7\cdot7$ and $3^4 7^{13}$.
The identities for $N_9-D_9$ and \eqref{eq:log9} show that the roots
of $f,h_9$ are simple and separated from the other special points.
Indeed at a root of $f$ or $h_9$ compare the pole orders of the
corresponding logarithmic derivative. The rational directions on
A54 lie above $W=1$, with index one, and on C108 above $W=0$,
with index two. The other indices over $1,0,\infty$ are bounded by
$2,3,7$, respectively. Hence only the indicated directions need a
positive weight at these good places.

Put $2\alpha=v(A),\ m=3\beta=v(B),\ n=7\gamma=v(C)$.
Use profiles and reference weights
\[
\begin{array}{c|ccc}
 &\text{profile}&(c,e)&(w_0,w_1)\\ \hline
 \mathrm{A54}&m(1,1.88,4.76)&(2,1)&(.789,.599)\\
 \mathrm{C108}&m(1.42,4,4.86)&(7/2,5/2)&(1.412,1.021).
\end{array}
\]
Here the function $m(\cdot)$ has the meaning of
Section~\ref{sec:costs}. For A54 put $\sigma=1.0398$. Then
$3\sum_{i=0}^1 \isogain{i}(2,1;w_i)>2\sigma$. For C108 take a rational
lower bound
\[
       \frac{11}9<\tau\le\frac67\sum_{i=0}^1 \isogain{i}(7/2,5/2;w_i).
\]
We may use $\tau=1.2224$. Scaling the short and long estimates thus
gives the targets $2\alpha\sigma$ from three of each type and
$n\tau$ from six of each type. The two comparisons are made separately.

For the height sum use \eqref{eq:sphere} on $36,72$ equal intervals,
respectively. Both defining polynomials have content of order at
least $7/2$ at seven. In C108 take out also the average order eight
at two. With the metric term included the two bounds before adding
the fixed costs are $H+52.012$, $H+83.016$. These follow by inserting
the three coefficient lists of the homogenized $N_9,D_9,N_9-D_9$
after substitution in \eqref{eq:sphere} (\file{nine.py}). We give
the remaining losses below, in units of $\log p$.

\smallhead{How to check the root counts.}
Write $e=v(W)$, $\nu_f=v(f)$, $\nu_r=v(r)$, $\nu_h=v(h_9)$ and $s=v(u)$.
The notation $k$ below bounds the logarithmic loss, so
$v(\ell W)\ge-k$ on an axis and $v(\ell u)\ge-k$ in the disc about
one. Use the lower Newton polygon after translating to the indicated
centre. For a proposed order $t$ and coefficients $a_i$,
minimize $v(a_i)+i\,t$ over $i$. A minimum at the ends $i_0,i_1$ of a face gives
$i_1-i_0$ roots. At a possible cancellation either of
$N_9-jD_9$ and $(N_9-D_9)-(j-1)D_9$ can be used for the coefficient.
In \file{faces.py} at each end one summand has strictly smaller
valuation than the other in at least one of these expressions. For an unbounded progression the comparisons of
affine functions are made at the first value and on their slopes.
For a disc of order \emph{at least} $t$ use the largest minimizing
index. These checks of root counts are separate from the estimates
for first coefficients which follow.

\subsection{Local estimates at two}

Choose the embedding for which $v_2(\xi)>0$. The other embedding inverts
$W$. The coefficient orders of $f,r,h_9$ in ascending degree are
\[
 (0,5,11,14),\qquad (0,7),\qquad (0,6,11,17,21).
\]
Here $3\nu_f=m-n+e+7\nu_r$ and $s+2\nu_h=2\alpha-n+e+7\nu_r$. The entries below
are multiplicities followed by $(e,k)$. The last column is an upper
bound on the coefficient of $\Delta$ in the A54 loss, before
allowing a shortfall of $2\sigma$.
\[
\begin{array}{c|l|r}
 m=n=0 & (0,0),\ 8(-21/4,7/4)&96\\
 m=3   & (-3,1),\ 8(-39/8,13/8)&96\\
 m\ge6 & 9(-14/3,1)&66\\
 n=7   & (7,1),\ 8(-49/8,15/8)&94\\
 n=14  & (14,1),\ 8(-7,1)&40\\
 n\ge21& (n,1),\ 7(-7,1),\ (7-n,1)&35
\end{array}
\]
For $e=0$ we have $s=2\alpha\ge2$. The logarithmic derivative of
$J_9-1$ in $u$ is a unit, with all contributions other than that
of $u$ of positive order. The target has even order, so $v(\ell u)\ge0$.
For example, take $e=-21/4$ in the first row. The five monomials
of $h_9$ have orders $0,3/4,1/2,5/4,0$. The tie at the two ends
allows cancellation. We have $\nu_r=0$ and $s=e$, so the two
identities above give $\nu_f=-7/4$ and $\nu_h=\alpha$. The second
coefficient in \eqref{eq:log9} has order $7/4-\alpha$. The minimum
monomial order in $h_9$ is zero, and the factor two in its
logarithmic derivative restores one unit of order. The relative
errors for $u,r$ are integral. Since $\ell(j-1)$ is integral the
stated bound follows.

For $e=-3,-39/8,-49/8$ the respective orders of the first coefficient
in \eqref{eq:log9} are $0,5/8,7/8$ and one unit of error suffices.
Indeed the corresponding $(\nu_f,\nu_r,\nu_h)$ are $(0,0,0),(-5/8,0,0)$ and
$(-35/8,0,-7/2)$. When $e=-14/3$, $\nu_r=\nu_h=0$, and when $e=-7$,
$\nu_f=\nu_h=-7$ and $\nu_r=(n-14)/7$. In each case the increase in the order
of the cancelling factor $f$ or $r$ above its minimum monomial order
is absorbed by its denominator in \eqref{eq:log9}. In the two
remaining axis cases the constant terms or the leading terms
control the estimates. This proves the values of $k$ by
\eqref{eq:diff}.

For A54 each root with $e\ne0$ costs at most
$6(1+k-|e|/6)_+\Delta$ by using $Z$ or $1/Z$, where
$x_+=\max(x,0)$. The unit root at $\alpha=1$ costs at most
$6\Delta$. At $\alpha\ge2$ the flag depth is $2\alpha-1$ and
the first coefficient order is at least the depth minus one,
giving at least $(2\alpha-1)\sigma$. Consequently
$99\Delta+2\sigma$ is sufficient in all cases.

For C108 we use the joint gains of Section~\ref{sec:costs}.
With $q=|e|>2$ put
\begin{align*}
 P(d,l;w,w')&=\tfrac12\{G_{2,0}(d,l;w)+G_{2,1}(d,l;w')\},\\
 L(q,k;w,w')&=-6\left\{G_2(0,(q-2)/6-1-k)
                 +P(q/2,q/2-1-k;w,w')\right\}.
\end{align*}
Indeed in the orientation $e=-q$, $T$ or $1/T$ has order $q-2$
and logarithmic loss at most $k$, by the equation for $W$ and
$2\mid v_2(4)$. In the other orientation $v(T-1)=1+q/2$.
In $2\ell(T-1)-\ell T\equiv\ell W+\ell4$ the coefficient
$2-(T-1)/T$ has order one. Thus $v(\ell(T-1))\ge-1-k$.
The six short and six long flags have depth $q/2$. There are twelve marks
in each orientation. Averaging over the two embeddings gives
the factor $12/2=6$ in $L$.

When $e=0$, $v(T+1)=1+\alpha$, $v(T-1)=1$. Using the equation for
$u$ gives $v(\ell(T+1))\ge-1$, so $\partial T$ is integral.
Each $Z$ lies at depth $1/2$ from a short direction after rotation
and $v(\partial Z)\ge-1$. The numerator and denominator contents
in the two embeddings are $(18,16)$ and $(0,2)$. After the eight
units already taken, either $m>0$ or $n>0$ saves one further unit
on average. With $G=G_2(0,-7/6)$ the losses for C108 are bounded
as follows.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Case & Upper expression & Upper bound\\
\midrule
$m=n=0$ & $8L(21/4,7/4;.403,0)-12G_{2,0}(1/2,-1;.12)$ &7.478824\\
$m=3$ & $8L(39/8,13/8;.356,0)+L(3,1;.124,0)-1$ &7.323463\\
$m\ge6$ & $9L(14/3,1;.286,.08)-1$ &$-12.041832$\\
$n=7$ & $8L(49/8,15/8;.263,.097)-6G+7\tau$ &\\
 & $\quad{}-6P(7/2,3/2;1.251,.372)-1$ &5.949460\\
$n\ge14$ & $-54G-1$ &4.777679\\
\bottomrule
\end{tabular}
\end{center}
To see the last entry, each pair has $q\ge7$ and $k=1$.
On the positive side the root with $q=n$ gives the full target
since $n/2-2\ge5n/14$. In the opposite embedding the other eight
positive roots have seven orders $7$ and one order $n-7$. Each
positive order $q$ here gives at least $(q-3)\tau$ by scaling.
The sum covers $n\tau$. The nine negative sides leave the displayed
charge after averaging. The upper bounds include the value obtained
with the slightly larger computed lower approximation to $\tau$
in \file{pair7.py}.

\subsection{Local estimates at three}

For $n>0$ there are two axis roots $e=\pm(n-3)$ with $k=1$,
and seven roots with $\nu_r=(n-3)/7$. In the latter disc $r$ is a
simple parameter. Taking the logarithmic derivative of $J_9$ in
this parameter gives $v(\partial W)\ge\min(0,\nu_r-1)$ since seven
is a unit and the remaining factors are units after removal of the
constant. In A54 the axes cost at most $5\Delta/6$ per mark and
the other seven roots cost at most $13\Delta/14$ per mark, by
\eqref{eq:inv} and the cost of extracting a sixth root. This gives
$49\Delta$ in total.

For $n=0$ we have $\nu_f=1+\beta$ and $s+2\nu_h=3+2\alpha$.
Six roots have $v(W-\eta)\ge1/2$ and three lie in the disc about
one. The coefficient orders in the corresponding parameters are
\[
\begin{array}{c|ccc}
 \text{centre} & f&r& h_9\\ \hline
 \eta &(1,1,0,0)&(0,0)&(3,2,2,0,0)\\
 1 &(1,0,0,0)&(0,0)&(2,0,1,1,0).
\end{array}
\]
In the first disc $\nu_h=3/2+\alpha$. Use $W-\eta$ as variable.
The absolute errors in differentiating $f,h_9$ in
\eqref{eq:diff} have lower orders $0,3/2$ respectively. For
$\alpha=0$ differentiate $27j$ logarithmically, whose order is
divisible by three. For $\alpha>0$ use $27(j-1)$. The respective
lower bounds on $v(\partial W)$, truncated at zero, are
\[
     \nu_f-\nu_h+\min(0,1-\nu_f),\qquad \nu_h-2\nu_f+\min(-1,3/2-\nu_h).
\]
Both are at least $-1/2$ since $\nu_f=1$ in the second case. This
costs at most $\Delta$ per mark of A54 by \eqref{eq:inv}.

At one the coefficients of $\ell u$ in \eqref{eq:log9}, with
$W$ replaced by the parameter $u$, have orders $s+\nu_h-\nu_f$ and
$2\nu_f-\nu_h$. Use the first for $\alpha=0$, with relative error
at least $1-\nu_f$ for $f^3$, and the second otherwise, with absolute
error at least one for $h_9$. We obtain
\[
\begin{array}{c|clc}
 &\# &(s,\nu_h)& k\\ \hline
 \alpha=0&3&(1,1)&1\\
 \alpha=1&3&(5/3,5/3)&4/3\\
 \alpha\ge2&2&(2,\alpha+1/2)&1\\
            &1&(2\alpha-1,2)&1 .
\end{array}
\]
In the first row a short root has $v(1-Z)=1/3$ after rotation,
$v(\partial Z)\ge-1$. The loss is at most $7\Delta/6$ by
\eqref{eq:inv}, and at most $\Delta/2$ on the long side.
In the other rows the short and long depths are $s-3/2,s-1/2$
and the first coefficient orders are at least depth minus $k$.
Thus all eighteen marks may be charged $3\Delta/2$ each. If
$\alpha\ge3$, the deepest root gives $(2\alpha-5/2)\sigma$.
Taking account also of $\alpha\le2$, the total A54 loss at three
is at most $63\Delta+4\sigma$.

For C108 write $t(x)=-G_3(1/2,-x)$. We use the following bounds.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Case & Upper expression & Upper bound\\
\midrule
$n=0$ & $108t(1)$ &28.917537\\
$n=7$ & $6t(1/2)-6G_3(3/2,1/2)+12t(5/6)$ &\\
       & $\quad{}+84t(13/14)+7\tau-6$ &24.982799\\
$n\ge14$ & $96t(1/2)+6\tau-6$ &9.575231\\
\bottomrule
\end{tabular}
\end{center}
Indeed for $n=0$ in the disc about $\eta$ the lift to $T$ is
unramified. In the disc about one, $v(T+1)=s/2$ gives
$v(\partial Z)\ge\min(0,s/2-k)-1$. In both cases $1-Z$ is a
unit and the slope has depth at least $1/2$ from $[1:1]$, with
loss at most one.

For $n>0$ the small axis root has $v(T-1)=(n-3)/2$.
The six short and six long marks have depths $n/2-3,n/2-2$,
with first coefficient orders at least depth minus one.
For $n\ge14$ these give at least $(n-6)\tau$ in total. The large
axis root and the seven roots near $r=0$ have the same estimates
as for A54, improving to $1/2$ loss per mark when $n\ge14$.
The seven lift away from $T=\pm1$ since $r(0)r(1)$ is a unit.
The subtraction of six is the sum of three from the factor $27$
in the denominator, common to the equation when $n>0$, and three
from the six short marks with extra content $1/2$.

\subsection{Local estimates at seven}

The following pairs are the orders of the rational part and the
$\eta$ part of each coefficient, including $v(\eta)=1/2$, in
ascending powers of $u$.
\[
\begin{array}{c|ccccc}
 f&(4,\infty)&(4,7/2)&(2,7/2)&(2,1/2)&\\
 r&(2,\infty)&(2,1/2)&&&\\
 h_9&(\infty,13/2)&(5,13/2)&(5,7/2)&(1,7/2)&(1,5/2).
\end{array}
\]
After removing $\eta^7$, the two reductions of $N_9,D_9$ are
nonzero multiples of $u^9,Wu^7$. Outside $s>0$ there are at most
two roots. At unit roots there $\nu_f=\nu_r=1/2$ and $\nu_h=1+\alpha$.
The coefficients of $f/\eta,r/\eta,h_9/7$ have integral first
coefficients since their nonrational parts have order at least
$3/2$. For $\alpha=0$ use the first formula of \eqref{eq:log9}.
For $\alpha>0$ the second has coefficient order $-\alpha$, which
absorbs the extra order of $h_9/7$ and the possible loss of one in
the target. This gives integral first coefficients on both covers.
If $n>0$, the two outside roots are on the axes $e=\pm n$ with
$k=1$. The A54 marks then have integral first coefficients and
the small axis root on C108 gives the full target $n\tau$.
The large one costs nothing.

In the disc about one the minimum term orders are
$\min(4,1/2+3s)$, $\min(2,1/2+s)$ and $\min(13/2,1+3s)$.
Use
\[
       2+3\nu_f-7\nu_r=m-n,\qquad 3/2+s+2\nu_h-7\nu_r=2\alpha-n.
\]
The table gives the logarithmic bound in $u$.
\[
\begin{array}{c|r|ccccc}
 \text{condition}&\#&s& \nu_f &\nu_r &\nu_h & k\\ \hline
 m>0&9&7/6&\beta+29/9&5/3&9/2&7/9\\
 \alpha=m=0&7&3/2&4&2+n/7&11/2&1\\
 \alpha=1&7&25/14&4&2&89/14&8/7\\
 \alpha\ge2&6&11/6&4&2&\alpha+16/3&1\\
            &1&2\alpha-1/2&4&2&13/2&1
\end{array}
\]
In the first row the coefficient of $\ell u$ in the first formula
of \eqref{eq:log9} has order $4-\nu_f$. In $f/7^4$ the constant is
a rational unit. The other term of order zero is the $\eta$ part
of the cubic term. Its coefficient has integral logarithmic
derivative, since $\ell\eta\equiv\ell(7)/2$ modulo integral
elements and its order after scaling is $-7/2$. All other terms
have order at least $1/3$. Thus the relative error for $f$ has
order at least $-2/3-(\nu_f-4)$ and the exponent seven absorbs the
loss from $r$. This gives
$v(\ell u)\ge\min(-2/3,\nu_f-5)\ge-7/9$.

In the second row the coefficient has order $3-\nu_r$. Normalize by
$f/7^4,r/7^2$. The nonconstant terms of the former have order at
least one, $v(j)$ is divisible by seven, and the error from the
latter after multiplication by seven has order at least $2-\nu_r$.
For the remaining rows use the second formula of \eqref{eq:log9},
of coefficient order $13/2-\nu_h$. At $\alpha=1$ the loss is at most
$1+1/7$. At $\alpha\ge2$ any increase of $\nu_h$ above $13/2$ cancels
in this estimate.

Consequently $s\ge k$ for A54. At $\alpha\ge2$ the deepest root
gives at least $(2\alpha-1/2)\sigma$. We allow $12\Delta+2\sigma$
including a spare $\Delta$ at each of the possible outside marks.
For C108, $v(T+1)=s/2$ gives a charge of at most
$(k-s/2)_+\Delta$ per mark. The total is at most
$\max(108\cdot7/36,84/4)\Delta=21\Delta$.

\subsection{Combining the estimates}

\begin{proof}[Proof of Proposition~\ref{prop:arcsize}]
Sum each comparison over its own fibre. For A54 the constant added
to $H$ is less than
\[
 52.012+54\Phi_m+
 (99\Delta+2\sigma)\log2+(63\Delta+4\sigma)\log3+
 (12\Delta+2\sigma)\log7 .
\]
Using the unrounded archimedean bound in \file{compare.py} gives
$\sigma\log A<H+108.808$. For C108 use
\[
 83.016+108\Phi_m+\max L_2\log2+\max L_3\log3+21\Delta\log7
\]
with the rows $L_p$ of the two C108 loss tables computed before
decimal rounding.

There is a useful interaction with the modular calculation. On
model~4 one has $4\mid b$, on model~5 one has $3\mid c$, and on
model~10 one has $2\mid c$. To verify these assertions in the
coordinates of Proposition~\ref{prop:planes}, take the two free
coordinates modulo $p^2$ for each unit chart and apply the
finite-difference test to $F,h,k$. For a possible pair
$(v_p(b),v_p(c))=(b',c')$ require
\[
  v_p(k)=2v_p(n_0)+b',\qquad v_p(h)=v_p(d)+c',\qquad b'c'=0,
\]
with $n_0$ as in the table of models. Test
orders $0,1,\ge2$ for $c'$ and at two for $b'$, and $0,\ge1$
for $b'$ at three. The numbers of boxes left after the $F$ test
are $12,39,20$, including overlaps. The pairs after truncation at
the last class are $(2,0)$ for model~4 and $(0,1),(0,2)$ for each
of models 5 and 10 (\file{radii.py}). Thus restrict the maximum at
two to the third row for model~4 and to the last two for model~10,
and at three to the last two for model~5.

The rational evaluation of Section~\ref{sec:costs}, implemented in
\file{single.py}, gives $\tau\log C<H+K_i$, where one may take
\[
\begin{array}{c|rrrr}
 i&4&5&6,7,8,9&10\\ \hline
 K_i &88.0693&97.2773&101.6000&100.5399 .
\end{array}
\]
If $A\ge M/2$, $(\sigma-1)H<108.808+\sigma\log2$ gives $H<2752$.
Otherwise $C>M/2$, giving $H<500$. Finally $2752<42\cdot95\log2$
and $9(K_i+\log2)<84\log R_i$. The smallest margin occurs for
model~4, with $84\log13500-9(88.0693+\log2)>.015$.
Use $M\le2D$ and $9\tau>11$ to
obtain \eqref{eq:arcsize}.
\end{proof}

\subsection{An integer cubic on each real interval}\label{sec:arcproof}

For each interval we exhibit a nonzero integral cubic $G$ and a
positive integer $T_0$. For a point $P$ coming from a solution,
the local tests and the real estimate give, respectively,
\[
                    T_0\mid G(P),\qquad |G(P)|<T_0 .
\]
Thus $G(P)=0$. We can verify both assertions without reproducing
the method used to find a cubic with small values on the interval.

Fix one $F=F_i$ and its $h,k,J,d,n_0$ from
Proposition~\ref{prop:planes}. We return to $g=1728I$ of
Section~\ref{sec:seven}. Each file gives ten integral cubics
$B_s$ and a positive integer $T_0$ such that
\begin{equation}\label{eq:arcdiv}
               T_0\mid B_s(P)
\end{equation}
for every primitive point $P$ arising from a solution. To check
this, use the moduli $2^8,3^6,5^3,7^3,11^2$ at primes dividing
$T_0$. Verify that their product is a multiple of $T_0$. Normalize
the last unit coordinate to one, enumerate the projective roots of
$F$ modulo $p$, then test all $p^2$ lifts of each class at every
step. Keep the necessary conditions
\[
 v_p(h)\ge v_p(d),\qquad v_p(k)\ge2v_p(n_0)
\]
with equality in at least one. Only discard on strictness when
both strict inequalities are already forced by the precision.
For $v_p(d)=-1$ the first inequality is always strict. Check
\eqref{eq:arcdiv} modulo $p^{v_p(T_0)}$ on every surviving class.
This proves the same divisibility for $G=\sum z_s B_s$ with
arbitrary integral $z_s$.

After permuting coordinates and changing the overall sign, write
$P=(q,u,v)$ with $q>0$ the largest absolute coordinate.
Cover the three squares $|u/q|,|v/q|\le1$ by subdivision into
quarters beginning at $w=1,x=y=0$. Write
\[
       u/q=(x+X)/w,\quad v/q=(y+Y)/w,\quad |X|,|Y|\le1,\quad
       F_w=F(w,x+X,y+Y).
\]
A child replaces $(w,x,y)$ by $(2w,2x\pm1,2y\pm1)$. Retain each
listed chart, allowing the last two coordinates to be exchanged.
Delete any other square only if the absolute constant coefficient
of $F_w$ exceeds the sum of the absolute values of all other
coefficients, or if all four children have been accounted for.
The program checks that every listed chart is used once.

\smallhead{Bounding a graph.}
On an interval $X=(b_0+r_0t)/U$, $|t|\le1$, $0<r_0\le U-|b_0|$,
take an integral polynomial $V(t)$ and a positive denominator $D_0$.
Let $\|\cdot\|_1$ denote the sum of absolute coefficients,
$V_0=\max(D_0,\|V\|_1)$ and $F_w=\sum f_{ij}X^iY^j$. Verify
\begin{align*}
 L&=|f_{01}|D_0^3-
 \sum_{\substack{(i,j)\ne(0,1)\\j>0}} j|f_{ij}|V_0^{j-1}D_0^{4-j}>0,\\
 E_V&=\left\lceil
 \frac{\|U^4D_0^4 F_w((b_0+r_0t)/U,V(t)/D_0)\|_1}{U^4L}
 \right\rceil .
\end{align*}
Between $Y$ and $V(t)/D_0$ the absolute partial derivative with
respect to $Y$ is at least $L/D_0^3$. Hence at any root
$|D_0Y-V(t)|\le E_V$. This implication requires no assumption of
existence of a graph on the whole interval.

First use the supplied polynomial on the whole chart with
$D_0=2^{128}$ and check its proposed error. On subintervals this
gives a rectangle by expanding at the midpoint, bounding by the
sum of absolute nonconstant terms and adding the error. Round
outwards to multiples of $1/(2U)$ and intersect with the square.
Explicitly empty intervals must have empty intersection. Between
successive intervals, and up to both endpoints, any omitted gap
must be a union of cells of width $1/32$, each certified outside
by the whole-chart bound. Thus no decision depends on a sample
of the real roots.

\begin{lemma}\label{lem:vanish}
On such a subinterval take a nonzero $G=\sum z_s B_s$ and a verified
approximation $V/D_0$ there. Define
\begin{align*}
 S&=wUD_0,\qquad
 P_G(t)=G(S,D_0(xU+b_0+r_0t),U(yD_0+V(t))),\\
 E_G&=UE_V(S+UE_V)^2\sum_{i+j+k=3}k|G_{ijk}| ,
\end{align*}
where $G_{ijk}$ is the coefficient in the current variable order.
If $L_G\ge\sup_{|t|\le1}|P_G(t)|$ and $q^3(L_G+E_G)<S^3T_0$,
then $G(P)=0$.
\end{lemma}
\begin{proof}
The normalized third coordinate differs from $(y+V(t)/D_0)/w$
by at most $UE_V/S$. Use the difference of powers in that variable
and $|u/q|,|v/q|\le1$. After multiplying by $S^3$ the error is
at most $E_G$. Homogeneity now bounds $|G(P)|$ strictly below $T_0$.
Apply \eqref{eq:arcdiv}.
\end{proof}

For $L_G$ express the terms of degrees zero through twelve in the
Chebyshev basis, using $tT_j(t)=(T_{j+1}(t)+T_{|j-1|}(t))/2$.
Add the absolute coefficients and the sum of the absolute coefficients
of the tail in the power basis. This is valid since $|T_j(t)|\le1$.
All denominators from the conversion divide $4096$. The verifier
checks $L_G+E_G>0$ on each retained interval. Compute by integer
bisection the least positive $q_*$ with
\[
        q_*^3(L_G+E_G)\ge S^3T_0.
\]
The certificate must prove $q<q_*$. The first failing integer is
important when the threshold is an exact cube.

On the chart let $h_w,k_w$ be the substitutions used for $F_w$.
Bound $m_0\le|h_w|$ and $t_0\le|k_w|\le U_0$ on the rectangle or
the whole chart. For a monomial use the value at the centre
$(X_0,Y_0)$ and the error
\[
 (|X_0|+\delta_x)^i(|Y_0|+\delta_y)^j-|X_0|^i|Y_0|^j
\]
for the indicated half-widths. Put $x_q=(q/w)^{42}/|d|^7$.
By \eqref{eq:scale} and the recovery formulas,
\[
        B=x_q |k_w|^3/|g|,\qquad C=x_q |h_w|^7 .
\]
For $q\ge q_*$ either of the following tests contradicts
\eqref{eq:arcsize}, with $x_*=x_{q_*}$,
\begin{align*}
   x_*t_0^3&\ge |g|\,2^{95\cdot42},\\
   (x_*m_0^7)^2&\ge R_i^{84}\max(1,U_0^3/(|g|m_0^7))^9
                                \qquad (m_0>0).
\end{align*}
Indeed the second uses $C^2<R_i^{84}(D/C)^9$. This explains the
role of the two estimates. Close to a flex the lower bound on $|h_w|$
can vanish while $k_w$ stays away from zero by
Lemma~\ref{lem:quart}. Elsewhere the coupled inequality often
imposes a much smaller limit on $q$. The program retests both
bounds using integer products. A provisional height used in finding
$V$ has no role as a hypothesis.

\subsection{Intersections, including higher contact}

It remains to find the rational points of $F=G=0$ on a certified
interval. It suffices to find a superset, even if some points lie
on other arcs. For a prime $p$ in the certificate enumerate all
common projective zeros modulo $p$. If none exist there is nothing
to recover. For each surviving class produce a rational centre $O$
with $F(O)=G(O)=0$ in that class. The search for centres only tries
primitive representatives with coordinates of absolute value at most
two. If any residue class lacks a certified centre, the verification
fails. The following uniqueness test explains why these small
representatives suffice.

\begin{lemma}\label{lem:contact}
Fix a unit coordinate of $O$ and scale every possible lift to have
the same value there. Write $s,t$ for the differences in the two
remaining coordinates and $f,g_1$ for the translated equations.
Suppose $f_t(0,0)$ is a unit at $p$. Suppose also that
$V\in s\Z_{(p)}[s]$ satisfies, for some $l\ge1$,
\[
  f(s,V(s))=s^{l+1}A(s),\qquad
  g_1(s,V(s))=s^lB(s),\qquad p\nmid B(0)
\]
with $A,B$ integral at $p$. Then the centre is the only common
lift in its residue class.
\end{lemma}
\begin{proof}
Write the differences between values at $t$ and $V(s)$ as
$(t-V(s))U(s,t)$ and $(t-V(s))W(s,t)$. For $s,t\in p\Z_p$,
$U$ is a unit. At a common zero, elimination gives
\[
                 s^l(BU-sAW)=0.
\]
The parenthesis is a unit. Thus $s=0$, and then $tU(0,t)=0$.
\end{proof}

In degree $j$ of the recursion add to $V$ the term
$-[s^j]f(s,V(s))\,s^j/f_t(0,0)$. After each step test the
coefficient of $s^j$ in $g_1(s,V(s))$. The first nonzero one must
be a unit, and the program requires it by step twelve. The verification
would fail for a missing centre or a failed contact test. The largest
order used is ten, attained nine times.

\begin{comp}\label{comp:arc}
Under \eqref{eq:arcsize}, the seven models yield exactly five signed
solutions. Table~\ref{tab:arcs} counts a test as nonempty if it
has at least one common projective zero modulo the chosen prime.
The $491$ nonempty tests have $491$ residue classes in total.
Every class is certified. Centres may recur on many intervals.
We count a centre once per model after dividing its coordinates by
their gcd and making the first nonzero coordinate positive.
\begin{center}
\small
\refstepcounter{table}\label{tab:arcs}
\textbf{Table \thetable.} Real intervals, modular tests and recovery by model.\par\smallskip
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$i$& $T_0$ & Charts & Cubics & By $M$ & Nonempty mod $p$ & Centres & Valid centres\\
\midrule
4 &1020600&451&1354&6&51&3&0\\
5 &816480&438&2178&6&76&4&0\\
6 &540&476&5076&6&134&4&2\\
7 &102060&419&2734&6&99&3&2\\
8 &8981280&432&2294&6&45&2&1\\
9 &816480&468&2639&6&39&2&0\\
10&71850240&458&1707&6&47&2&1\\
\midrule
Total&&3142&17\,982&42&491&20&6\\
\bottomrule
\end{tabular}
\end{center}
The two centres $(0,1,\pm1)$ on model~6 give the same triple.
Hence the six valid centres give five signed solutions.
\end{comp}
\begin{proof}
Use \file{certify.py} with arguments \file{B just11 0 1000000}
and the supplied chart and cubic data. Here \file{B} selects
the $95$-bit coordinate scale, \file{just11} selects the certificate
file for the exponent $11$ on $C$ in \eqref{eq:arcsize}, and
\file{0 1000000} disables the alternative comparison and keeps the
radii $R_i$ unchanged. The Diophantine exponent throughout this
calculation is seven.
Apply the coverage and divisibility tests, Lemma~\ref{lem:vanish}
and then Lemma~\ref{lem:contact}. Three additional intervals are
explicitly empty. In the order of the tests, $42$ cubics use the
total height first and $17\,940$ use the second inequality.
For a worked example take model~6, chart $457$, interval $28$
(both indices start at zero, after the replacements in the certificate).
The coordinate order is $(P_2,P_3,P_1)$, with
$(w,x,y)=(16,15,-1)$ and $(U,b_0,r_0)=(29,28,1)$. Thus
$27/29\le X\le1$. Here $T_0=540$ and $q_*=1\,509\,207$.
The second height inequality excludes $q\ge q_*$. At $p=17$
the centre is $O=(0,1,1)$ in the original coordinates, with contact
order five. It gives $X=Y=1$ in the chart. The ten coefficients
and each step of this test are given by \file{arcs/example.py}.

For each centre take primitive coordinates, test integrality of all
three recovered quantities and check the original nonzero, sign,
coprimality and equality conditions. The surviving centres are
\[
 \begin{array}{c|l|r}
  i& O & (a,b,c)\\ \hline
  6&(0,1,\pm1)&(15312283,9262,113)\\
  7&(0,0,1)&(2213459,1414,65)\\
  7&(0,1,1)&(21063928,-76271,17)\\
  8&(0,0,1)&(3,-2,1)\\
  10&(1,0,0)&(71,-17,2).
 \end{array}
\]
The result can also be checked by recovering $a$ as the positive
integral square root of $c^7-b^3$ (\file{planes.py}). No assertion
about rational points of unbounded height on the twists is needed.
\end{proof}

\Needspace{15\baselineskip}
\section{The remaining signatures with a square}\label{sec:mixed}

\begin{prop}\label{prop:mixed}
Assume $\G$ and the computations below. There are no positive
solutions of $\Prim(a^2,b^p,c^q)$ for $p\ge4,\ q\ge6$.
\end{prop}

A single degree-twelve cover suffices here. For fifth and sixth
powers the larger of our two term bounds is $145$ bits. This is
useful because it is needed only for a difference of squares.
After splitting, both parameters of the resulting fifth powers
are less than $2^{15}$. This permits a common comparison across
all the cases of the proposition.

\subsection{One profile on twelve marks}

Write $U+V=W$ with all terms nonzero and pairwise coprime, and
let $x=\log|U|,\ y=\log|V|$. The terms can be signed. Put
\[
 f(z)=6\log\cosh\big(\operatorname{arsinh}(\sqrt z)/3\big),\qquad
 (\sigma_5,\sigma_6,\sigma_7)=(1.1027,1.1798,1.2284).
\]
Take the hexagonal marks $P_Z$ for
\begin{equation}\label{eq:dihedral}
       V(Z^6-1)^2=4UZ^6,\qquad T=Z^3=t+u,\qquad
       t^2=W/V,\quad u^2=U/V .
\end{equation}
Both signs of each square root occur. Indeed
$2t=T+T^{-1}$ and $2u=T-T^{-1}$. There are twelve distinct
marks. If one is rational then $Z\in\Q(\zeta)$ and
$\bar Z=1/Z$, whence $U/V\in[-1,0]$. This cannot occur when
$|U|\ge|V|$.

\begin{lemma}\label{lem:d12}
Assume $\G$ and nonrationality of the marks. In each of the following
cases we have
\begin{equation}\label{eq:d12}
     \sigma_i x\le y+f(e^{x-y})+K+\frac{10}{13}\log D .
\end{equation}
\begin{enumerate}
\item For rational integers let $W$ be a square,
$\full{i}{U}$ with $i=5,6$ or $7$, and $\full{6}{V}$.
Take $D=1,\ K=5.216$. With $i=6$ or $7$ one may also allow
$\full{5}{V}$ and take $D=\prod_{v_p(V)=5}p$.
\item For rational integers let the positive orders of $U,V,W$
at odd primes be at least $6,6,2$ respectively. Require positive
orders in $UV$ at two to be at least four. Take $i=6$, $D=1$,
$K=6.815$.
\item For coprime positive $a,b$ of opposite parity let
$U=a+\mathrm i b^2,\ V=-a+\mathrm i b^2,\ W=2\mathrm i b^2$
in $\Z[\mathrm i]$, where $\mathrm i^2=-1$. Assume
$\full{6}{a^2+b^4}$. Take $i=6$, $D=1$, $K=6.815$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the Gaussian case the three terms are pairwise coprime as ideals.
An odd prime ideal common to two would divide both $a,b$. The first
two terms are units at two. All primes dividing $a^2+b^4$ split
and only one prime above each can divide $U$, with the full order
in the norm. In particular $U,V$ are units at three. The ratio
$U/V$ is nonreal. All conjugates of each term have the same
absolute value. With our local weights the sum of the finite orders
of $U$ times $\log p$ is $x=\frac12\log N(U)$.

Normalize $v(p)=1$ at a place over the prime $p$. We use
$\ell(\,\cdot\,)$ for the logarithmic first coefficient.
The polynomial in \eqref{eq:dihedral} has leading
coefficient $V$ and middle coefficient $-2V-4U$. Its finite content
is $\min(2,v_2(V))$ at two and zero elsewhere. Put $z=|U/V|$.
Both $|T|$ and its reciprocal are at most $\sqrt{1+z}+\sqrt z$.
The sum of $\log |Z|$ is zero. From
$\log(1+|Z|^2)=\log2+\log|Z|+\log\cosh(\log|Z|)$ the height sum
including the fixed costs is bounded by
\[
       y+f(e^{x-y})+N-\min(2,v_2(V))\log2,\qquad
                  N=12(S_1+\Phi_m)<3.713 .
\]
As before we move extra coordinate content at three to the gain.

Use $m=m(4/3,4,5)$ throughout. Thus $R=13/10$, $\Delta=5/13$.
The reference weights for depth $c=i/2$ and order $c-1$ satisfy
\[
\begin{array}{c|rr|c}
 i&w_0&w_1& 3\sum_{j=0}^1 \isogain{j}(c,c-1;w_j)/c\ \text{exceeds}\\ \hline
 5&.973&.625&1.1027\\
 6&1.201&.832&1.1798\\
 7&1.424&1.040&1.2284
\end{array}
\]
Weights may be scaled with depth. We give the local calculation,
charging the deficit from the target $\sigma_i v(U)$.

\smallhead{The root parameters.}
Suppose $n=v(U)>0$. Then $v(u)=n/2$. At odd primes the logarithmic
loss of $u$ is at most one. At two it is at most
$k=1+(n\bmod2)$, by first extracting a power of two when $n$ is
even and then taking the square root of a unit. At odd primes put
$k=1$. There are two $T$ near each $\epsilon=\pm1$, with
$v(T-\epsilon)=n/2$. At two use $n\ge4$ and the two roots $t$
of $t^2=1+U/V$, one within order $n-1$ of each sign. With
$\delta=T-\epsilon$ we have
\[
               u=\delta(1-\delta/(2T)).
\]
The correction has positive order. If $v(\ell(\delta))<-k$,
then $v(\ell(T))\ge\min(0,n/2+v(\ell(\delta)))$ and the correction
cannot cancel the worse logarithmic order. Thus $v(\ell(\delta))\ge-k$.
If $n=v(V)>0$ instead, use the small one $T_0$ of $T,T^{-1}$.
Then $2u=\pm(T_0-T_0^{-1})$ gives
$v(T_0)=n/2-v(2)$ and $v(\ell(T_0))\ge-k$ by the same argument.

For $p\ge5$ the measured case $v(U)=n>0$ gives six short and
six long flags at depth $n/2$ with first coefficient order at least
$n/2-1$. The table gives the target. At $v(V)=n>0$ the axis depth
$n/6$ gives integral first coefficients except at $n=5$. There the
total possible loss is $12\Delta/6=10/13$. If both are units,
$t$ is an unramified unit or a square root of order at least one,
and $u$ is an unramified unit. All first coefficients in the
integral charts are integral.

\smallhead{When the measured term is a unit.}
For a chart with depth at least $c$ and derivative order at least
$-h$, the zero-weight costs $-12G_p(c,-h)$ are
\[
\begin{array}{c|cccccc}
 p&2&2&2&2&3&3\\
 c&1/2&1/2&0&0&1/2&1/2\\
 h&1&3/2&7/6&3/2&1/2&2/3\\ \hline
 -12G_p&6/13&36/13&19/13&3&14/13&24/13 .
\end{array}
\]
In particular this uses the third slot at two. We justify the
choice of columns.

At two with $U,V$ units we have $v(W)\ge1$ and
$v(\ell(W/V))\ge-1$. In the Gaussian case this follows from
$\mathrm i^2=-1$ and $W=2\mathrm i b^2$. Thus
$v(\partial t)\ge v(W)/2-2$. In $T^2-2tT+1=0$ the derivative
coefficient $2(T-t)=2u$ has order one, so
$v(\partial T)\ge\min(-1,v(\partial t))$.
Also $(T-1)^2=2(t-1)T$ gives depth $1/2$ at a short flag after
rotation. A square $W$ in case (i) gives $v(W)\ge2$, hence the
first column. Otherwise use the second.
If $v_2(V)=n>0$, the axis estimate gives
$h\le(k-(n-2)/6)_+$. This is at most $7/6$ for $n\ge6$ and at
most $3/2$ for $n=4,5$. Deduct the content two. In case (i)
at $n=5$ the remaining loss after also setting aside $10/13$ for
$D$ is $3/13$.

At three, if $V$ is a unit, then $T^2-1=2Tu$ is a unit,
$\partial T$ is integral and $v(\partial Z)\ge-1$. For
$v(V)=n>0$ the axis estimate gives $v(\partial Z_0)\ge n/6-2$
with $Z_0$ the corresponding small coordinate. In either case
\eqref{eq:inv} and the axis formula give depth at least $1/2$
from $[1:1]$ and $h=1/2$, except that $n=5$ requires $h=2/3$.
Again set aside $10/13$ for this exceptional order.

\smallhead{Positive measured order at two or three.}
At two use $c_j=n/2$ and $e_j=c_j-k$ for both types $j$.
At three use $c_j=(n-3)/2+j$ and $e_j=c_j-1$ by
\eqref{eq:flags}. Each of the six short marks gives an additional
$1/2$ in content. These are all rational-integer cases. For clarity,
the following are the exceptional weights used in the two columns.
Dashes mean that the reference weights scaled as below suffice, or
that the order does not arise.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{p=2}&\multicolumn{2}{c}{p=3}\\
 n&w_0&w_1&w_0&w_1\\ \hline
 4&.36&0&-&-\\
 5&.36&.10&.25&.40\\
 6&.72&.40&.45&.60\\
 7&1&.30&.60&.80\\
 8&-&-&.80&.95\\
 9&1.60&.60&1.10&1.10\\
 11&2&1&-&-\\
 13&2.30&1.40&-&-
\end{array}
\]
In each specified pair
\[
 1.2284n-6\sum_{j=0}^1 G_{p,j}(c_j,e_j;w_j)
                -3\indic_{p=3}
       <\begin{cases}0&(p=2),\\ .73&(p=3).\end{cases}
\]
At two in the remaining cases $c_j-k\ge5c_j/7$. Scale the
reference weights for seven. At three for $n\ge10$ both depths are
at least $7/2$. The isolated gains per unit depth at seven exceed
$a_0=.2797$ and $a_1=1.2284/3-a_0$ respectively. Scale by the
two depths separately. The deficit is at most $9a_0+3a_1-3<0$.

This proves that after the term in $D$ the cost at three is at most
$14/13$, and at two at most $6/13$ or $36/13$ as appropriate.
Adding these times $\log3,\log2$ to the unrounded upper bound for
$N$ gives the two values of $K$. The computation in \file{height.py}
checks the entries by two integrations, using the minimum of the
affine functions and a separate calculation by their crossing points.
\end{proof}

\subsection{Interchanging the measured terms}

In a relation $\Prim(a^2,X,Y)$ take signs so the other terms add
to $a^2$. We have $f(1)<.256$, and the derivative of $d\mapsto
f(e^d)$ is
\[
      \tanh(\operatorname{arsinh}(e^{d/2})/3)
                   \frac{e^{d/2}}{\sqrt{1+e^d}}\in(0,1).
\]
Thus if $x\ge y$, $y+f(e^{x-y})\le x+f(1)$.
Measuring the larger term in Lemma~\ref{lem:d12}(i) when $X,Y$
are both six-full gives $\max(X,Y)<2^{44}$.

Now put $X=b^5,\ Y=c^q$ for $q\ge6$, $x=\log X,\ y=\log Y$.
If $x\ge y$, measuring $X$ gives $X<2^{77}$. Otherwise put $t=y-x$,
$s=\sigma_5,\ r=\sigma_{\min(q,7)},\ \alpha=2/13,\ K=5.216$.
Measuring the larger term $Y$ always gives nonrational marks.
The exceptional product then satisfies $D^5\mid X$. When we
reverse the roles, a rational mark could prevent us from applying
the second comparison. In that case it forces $D\le3$, making
the first comparison sufficient. If a mark measuring $X$ is rational, then
$(T+T^{-1})/2\in\Q$ and $(T-T^{-1})/2\in\sqrt{-3}\,\Q$.
In this case the signed terms are $-X,Y$ with $a^2/Y$ a rational
square. Hence $Y$ is a square, $X$ is three times a square and
$D\le3$. The comparison measuring $Y$ alone gives
\[
      (r-1)y\le K+.256+(10/13)\log3,\qquad Y<2^{51}.
\]
In all other cases the two comparisons give
\begin{equation}\label{eq:switch}
 s x\le y+K+f(e^{-t}),\qquad
 (r-1-\alpha)y\le K+f(e^t)-(1+\alpha)t.
\end{equation}
If $y\ge h\log2$, the first implies
$st\ge(s-1)h\log2-K-.256$. In each of the following rows this
exceeds $s\log z$, so the right side of the second is bounded by
$K+f(z)-(1+\alpha)\log z$.
\[
\begin{array}{c|rrr|r}
 q & h&z& f(z)\ \text{below}&
 (r-1-\alpha)h\log2-K-f(z)+(1+\alpha)\log z\ \text{above}\\ \hline
 6&145&80&2.433&.015\\
 \ge7&91&12/5&.485&.011
\end{array}
\]
The positive last column is a contradiction. To check the bounds
on $f$, use $f(z)=6\log P$ where $4P^3-3P=\sqrt{1+z}$, $P\ge1$.
For $z=1,80,12/5$ use $P\le1.04347,1.5,1.08408$ respectively.
For $q\ge7$ the first inequality also gives $X<2^{90}$.
In summary,
\begin{equation}\label{eq:56bits}
\begin{array}{l|rr}
 \text{case}& X\text{ bits}&Y\text{ bits}\\ \hline
 X\ge Y &77&77\\
 X<Y,\ q=6 &145&145\\
 X<Y,\ q\ge7&90&91 .
\end{array}
\end{equation}

\subsection{Factoring the two squares}

For $|a^2-t^2|=y^n$, $n\ge5$, $(a,t)=1$, put
\[
  g=(a+t,|a-t|),\qquad U=(t+a)/g,\quad V=(t-a)/g,\quad W=2t/g.
\]
We have $g=1$ or $2$ and $U,V,W$ are pairwise coprime. If $g=2$,
the two odd numbers $a,t$ have one of $a+t,a-t$ of order one
at two. The other has order at least $n-1$. When $g=2$, let $d$ be
the even member of $\{|U|,|V|\}$ and $e$ the odd one.
When $g=1$ either ordering is allowed. Unique factorization gives
\begin{equation}\label{eq:splitmixed}
    g^2d=u^n,\quad e=v^n,\quad u\equiv g\bmod2,\quad v\text{ odd},
    \qquad (3-g)t\in\{d+e,|d-e|\}.
\end{equation}
Here $d\ne e$ since the original bases are positive.

For $p=4$ a difference $|a^2-b^4|=c^q$ gives $t=b^2,n=q$.
At every odd prime $U,V$ have positive orders at least six and
$W$ has positive orders at least two. Any positive order at two
in $UV$ is at least $q-2\ge4$. Since $|U|>|V|$,
Lemma~\ref{lem:d12}(ii) gives
\[
    (\sigma_6-1)\log |U|\le6.815+.256,\qquad |U|,|V|<2^{57}.
\]
Thus $u^q<g^2 2^{57}$ and $v^q<2^{57}$. Only $6\le q\le58$
need be considered since otherwise $u=v=1$, impossible.
For $q=6,\ p=5$ a difference $|a^2-c^6|=b^5$ gives $t=c^3,n=5$.
By \eqref{eq:56bits}, $c^3<2^{145/2}$ and $a<\sqrt2\,2^{145/2}$.
Consequently
\[
           u^5,v^5\le g(a+t)<2(1+\sqrt2)2^{145/2}<2^{75}.
\]
This is the promised saving from retaining the two orientations.

For the sums $a^2+b^4=c^q$ and $a^2+c^6=b^5$ the two squared
bases are of opposite parity. Both odd would give order one at
two on the right. In the first sum Lemma~\ref{lem:d12}(iii) gives
$|a+\mathrm i b^2|<2^{57}$, so the norm is below $2^{114}$.
In the second sum $b^5>c^6$, hence $b^5<2^{77}$. In each case
$a+\mathrm i t$ is a unit times an $n$th power in $\Z[\mathrm i]$
by coprimality with its conjugate. Up to units and conjugation the
base can be written $u+\mathrm i v$ with $u>v>0$, $(u,v)=1$ and
$u,v$ of opposite parity. Points on the axes cannot give two
nonzero coordinates. Check both absolute coordinates for a square
or a cube, respectively.

\subsection{Finite verification of the remaining signatures}

\begin{proof}[Proof of Proposition~\ref{prop:mixed}]
Write $\mathcal V(j,h)$ for the set of distinct values $r^i<2^h$,
$r\ge1$, $i\ge j$. It suffices here to take $j\le i\le h$ since
$1$ is already present. The following checks exhaust the preceding
bounds (\file{finite.py}, with a second implementation in
\file{columns.py}).

For $p,q\ge6$ take the $366$ members of $\mathcal V(6,44)$ and
test all coprime pairs for a positive square sum or difference.
Equality of two coprime terms gives only $1,1$ and no square.
For the Gaussian sums take $(u^2+v^2)^n<2^h$ with $(n,h)=(q,114)$
or $(5,77)$ as above. There are respectively $83\,440$ and
$6881$ normalized bases, giving $101\,321$ and $6881$ powers.
The second calculation uses both coordinate orders and the
recurrence $z^{j+2}=2u z^{j+1}-(u^2+v^2)z^j$, $z=u+\mathrm i v$.

For \eqref{eq:splitmixed} take all $u,v$ of the indicated parity and
size. Count ordered pairs separately for each exponent before
testing coprimality and the power condition on $d+e$ or $|d-e|$.
\[
\begin{array}{c|rr}
 & g=1&g=2\\ \hline
 t=b^2,\ n=q\ge6&159019&198674\\
 t=c^3,\ n=5&268435456&268419072
\end{array}
\]
In the second row $1\le u,v<32768$. For the remaining range
$p=5,\ q\ge7$ test $X=b^5$ and $Y\in\mathcal V(7,h)$ with the
following strict bounds. The last column counts pairs after the
modular conditions of the first implementation. This count
precedes the exclusions $X=Y$, nonpositive differences and any
remaining common factors, as well as the exact square test.
\[
\begin{array}{c|rr|rr|r}
 \text{square}& X\text{ bits}& h&\#X&\#Y&\text{remaining}\\ \hline
 X-Y&77&77&43237&3771&27\\
 Y-X&90&91&262143&13271&133\\
 X+Y&90&91&262143&13271&57
\end{array}
\]

For the sum $X+Y$ the single rectangle with bounds $90,91$
also contains the $77,77$ rectangle for $X\ge Y$. Thus both
orders are included.

The large rectangles are tested by intersections
of sets. For each desired equality $iA_j+i'B=u_0 z^k$, $i,i'=\pm1$,
$k=2,3$, tabulate for each modulus $m$ and residue $b$ the indices
$j$ for which
\[
        (A_j,b,m)=1,\qquad
        iA_j+i'b\in\{u_0 t^k\bmod m:0\le t<m\}\pmod m.
\]
For a fixed $B$ intersect the tables at $b=B\bmod m$ using integer
bit sets. Negative cube residues are cubes, so a single sign of the
difference with an absolute value afterwards suffices for $k=3$.
For squares the first program uses $64,27,25,49$ and the primes from
$11$ to $97$. For cubes it uses $9$ and all primes congruent to one
modulo three from $7$ to $181$. The program verifies periodicity
before repeating a block of bits. The second implementation indexes
the other coordinate from the actual values and omits the modular
coprimality shortcut. At every surviving pair check positivity,
distinctness where required, exact divisibility, coprimality and the
integer power. Both calculations leave no solution. The factored
cases cover the two choices of a sum and the difference by moving
the other square across the equality. This completes the proof.
\end{proof}

\Needspace{.78\textheight}
\section{Recovery of the ten triples}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
If a prime divides two of the three terms it divides the third,
so coprimality of the bases together is equivalent here to pairwise
coprimality of the terms. With all exponents at least three we
use the external Beal input of Section~\ref{sec:inputs}. An equality of the given form, with positive bases and these
exponents, forces a common prime divisor of all three bases.
The condition on the exponents concerns the given representation,
even if a term happens to be a square. In particular this step
does not omit a base equal to one.

In all remaining cases exactly one exponent is two. With the other
exponents ordered as $p\le q$, Proposition~\ref{prop:mixed}
eliminates $p\ge4,\ q\ge6$. For $p=3$ we have $q\ge7$.
Move the cube with a sign to the side of the square. We record
the result in the convention
\[
  a^2+b^3=N,\qquad (a,b,c_*)=(a,b,\sgn(N)|N|^{1/q}).
\]
For even $q$ the sign of $c_*$ records the sign of $N$.
Write $P=(3,-2,1)$. The complete union is as follows.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cll@{}}
\toprule
$q$ & $(a,b,c_*)$ & Source\\
\midrule
$7$& $P,(71,-17,2),(2213459,1414,65)$ & Computation~\ref{comp:arc}\\
   & $(15312283,9262,113),(21063928,-76271,17)$ &\\
$8$& $P,(30042907,-96222,43),(1549034,-15613,-33)$ &
      Proposition~\ref{prop:even}\\
$9$& $P,(13,7,2)$ & Proposition~\ref{prop:nine}\\
$10$& $P$ & Proposition~\ref{prop:even}\\
$11$& $P$ & Corollary~\ref{cor:eleven}\\
$\ge12$& $P$ & Theorem~\ref{thm:tail}\\
\bottomrule
\end{tabular}
\end{center}
The last line follows because $|c_*|^q$ is twelve-full. If $N<0$
we have $b<0$ and recover $a^2+|N|=|b|^3$. This gives the
$33^8$ row. When $N>0$ and $b<0$ we recover $N+|b|^3=a^2$.
The common row $P$ contributes only $1+8=9$.

There remain $(p,q)=(4,5),(5,5)$. With two fifth powers the signs
can be placed in the bases of the sum equal to the square.
Proposition~\ref{prop:ftable} rules this out and also rules out
$a^2+b^4=c^5$. The difference $a^2-b^4=c^5$ with signed $c$
gives $(122,11,3)$ and $(7,3,-2)$ by
Propositions~\ref{prop:ftable} and~\ref{prop:quint}. These give
$3^5+11^4=122^2$ and $2^5+7^2=3^4$, respectively.

Counting $P$ only once, the contributions from the common row,
seven, eight, nine and $(2,4,5)$ give $1+4+2+1+2=10$.
Substitution in the ten displayed
equalities of Theorem~\ref{thm:strong} verifies positivity, coprimality
and hyperbolicity in each case. Their largest terms are distinct.
This proves both inclusions.
\end{proof}

\clearpage
\appendix
\section{A bound with exceptional primes}\label{sec:general}

The coefficient of $\log R$ in Theorem~\ref{thm:gen} measures
how much is lost at primes where the orders may be as low as one.
One can calculate it from the ramification partitions alone once
the frequency intervals are fixed. At the primes of bad reduction
we make a different estimate, summing contacts over an entire
fibre. In particular we will not need to determine deep local roots
at those primes.

\subsection{Reduction to two triples}

Order the lower bounds on the three multiplicities. The minimal
hyperbolic triples for componentwise comparison are
$(2,3,7),(2,4,5),(3,3,4)$. Indeed with least entry two the second
is either three or at least four, and when all are at least three
the largest is at least four. In the last case let $U,V,W$ have
orders at least $3,3,4$ outside $6R$. If $W=U+V$ take $Z=|U-V|$,
and otherwise $Z=U+V$. If $Z=0$ then $(U,V,W)=(1,1,2)$ and
there is nothing to prove. In the other cases
the three terms
\[
                 Z^2,\quad 4UV,\quad W^2
\]
satisfy an additive relation, their gcd divides four, and after
division by it their positive orders outside $6R$ are at least
$2,3,8$. A bound $B_0>4$ for $(2,3,7)$ therefore gives the
same bound for $(3,3,4)$. Indeed, with
$g=\gcd(Z^2,4UV,W^2)$ we obtain
\[
 \max(U,V,W)\le\max(Z,W)<\sqrt{gB_0}\le2\sqrt{B_0}<B_0.
\]
If $W$ is the sum then the first maximum is $W$. Otherwise
$W=|U-V|$ and $Z=U+V$ bounds both $U$ and $V$.

For either remaining triple let the terms in the indicated order
be $A,B,C$. Put $j=b/C$ with $b=\pm B$ chosen so that
$|C-b|=A$, and $H=\log M=\log\max(A,B,C)$. We denote the last
threshold by $\nu=7$ or $5$. Write $R_m$ for the spectral mass
to distinguish it from the exceptional integer $R$.

\subsection{The four maps}

Use $T=Z^3$ and the hexagonal marks of Section~\ref{sec:flags}.
For $\nu=7$ use $J_9$ from Section~\ref{sec:degree9}, with
$W=T^2$ for A54 and $W=-(T^2-1)^2/(4T^2)$ for C108.
For $\nu=5$ take
\[
 J_5(u)=\frac{(u^2+16)(u+22)^4}{256(u-3)^5},\qquad
 J_5(u)-1=\frac{(u^3-84u^2-148u-1952)^2}{256(u-3)^5}.
\]
In homogeneous coordinates $u=a/b_0$, use
\[
\begin{array}{c|cc}
 &a&b_0\\ \hline
 \mathrm{B36}&2i(1+T^2)&T\\
 \mathrm{C72}&T^4-6T^2+1&T(1-T^2)
\end{array}
\qquad (i^2=-1).
\]
Compare the configurations in \cite[Table 2.4.5 and Appendix A]{HV}.
Substitution throughout is homogeneous, in degrees nine and six
respectively. Write $N,D$ for the resulting numerator and denominator,
$F=CN-bD$ and $d=\deg F$. There are $d$ marks since both axes are
poles. The partitions above $1,0,\infty$ follow, with superscripts
denoting counts. The first letter names the term $Y$ whose valuation
we measure. The last columns give the index $e$ at each of the
six directions $s^6=1$, and $x=m_Y/e$ for the threshold $m_Y$ of $Y$.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Map& $A$ & $B$ & $C$ & $e$ & $x$\\
\midrule
A54  &$1^6,2^{24}$&$3^{18}$&$6^2,7^6$&1&2\\
C108 &$2^{54}$&$3^{36}$&$2^6,6^2,7^{12}$&2&$7/2$\\
B36  &$2^{18}$&$2^6,4^6$&$3^2,5^6$&2&2\\
C72  &$2^{36}$&$4^{18}$&$1^6,3^2,5^{12}$&1&5\\
\bottomrule
\end{tabular}
\end{center}
For the first two rows use \eqref{eq:log9}. For the others
the numerator of $J_5'/J_5$ over $(u^2+16)(u+22)(u-3)$ is
the displayed cubic. The two values of $a^2+16b_0^2$ are
$-4(T^2-1)^2,(T^2+1)^4$, and $a'b_0-ab_0'$ is
$2i(T^2-1),-(T^2+1)^3$, respectively. At $-22,3$ the quadratic
$u^2+16$ takes values $500,25$, and $3-(-22)=25$.
These identities give the same partitions modulo $p\nmid6\nu$.
In fact the logarithmic derivative and the identity for $J_5-1$
force simple roots of the cubic in these characteristics. The
partitions account for $2d-2$ in each row.

The first two sets of marks are nonrational by
Section~\ref{sec:degree9}. For the last two, rationality would give
$Z\in\Q(\zeta)$ with $\bar Z=Z^{-1}$. In B36, $u=2i(T+T^{-1})$
is then in $i\Q$. In C72 put $y=T^{-1}-T$ so that $u=y-4/y$ is
pure imaginary in $\Q(\zeta)$. Thus $q=u^2\in\Q$ and
$J_5(u)=J_5(-u)$. The value $u=0$ would give $T^2=-1$ or
$T^2+T^{-2}=6$, both impossible. Removing the factor $u(u^2+16)$,
which cannot vanish, gives
\[
       q^4+4314q^3+1158661q^2+33780384q+105223536=0.
\]
The polynomial is monic and has no root modulo seven.

\subsection{One isolated estimate for all four rows}

Take $m(1.116,1.884,5)$, with $(w_0,w_1)=(.37883,.28785)$,
and choose rational lower bounds
\[
 g_i\le \isogain{i}(x,x-1;xw_i)/x,\qquad \sigma=3(g_0+g_1).
\]
Use the following exact rationals, rounding the lower bounds from
Section~\ref{sec:costs} downwards before any further calculation.
We have $\Phi_m<-.24443$,
$\Delta=20000/63803$, $0<g_1\le g_0<1/3$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$x$ & $g_0$ & $g_1$ & $\sigma$\\
\midrule
$2$&.250806434&.094653508&1.036379826\\
$7/2,\ 5$&.269153678&.095446825&1.093801509\\
\bottomrule
\end{tabular}
\end{center}
At actual contact $c$ with logarithmic coefficient of order
at least $-K$, use weight $cw_i$. Homogeneity gives the reference
derivative order $c-c/x$ and the actual bound is $c-K$. Only the
second layer can lose. Thus the gain is at least
\begin{equation}\label{eq:localunif}
                 g_i c-\Delta(K-c/x)_+ .
\end{equation}

At a good prime $p\nmid6\nu$ suppose one term has positive order $n$.
At an unmeasured centre of index $a$, use zero weight. The $a$
marks have total loss at most $\Delta(a-n)_+$ by good reduction
and \eqref{eq:gain}. Each measured direction gives at least
$g_i n-e\Delta(1-n/m_Y)_+$ by \eqref{eq:localunif} with $K=1$.
An ordinary unramified fibre costs nothing. Thus outside $R$ we
obtain at least $\sigma v(Y)$. At a prime dividing $R$ the worst
loss from this target is bounded by inserting $n=1$. Here are
the losses in units of $\Delta$, with $L$ the row maximum.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
&$A$&$B$&$C$&$L$\\
\midrule
A54&27&36&46&46\\
C108&54&72&$646/7$&$646/7$\\
B36&18&27&28&28\\
C72&36&54&$284/5$&$284/5$\\
\bottomrule
\end{tabular}
\end{center}
For example, the $C$ loss for C108 is
$6\cdot2(1-1/7)+2\cdot5+12\cdot6$.

\subsection{A single flag for each mark at a bad place}

For a root $Z$ put $u_s=v(Z-s)-b_Z$ and $\delta_v=v(\zeta-\zeta^2)$.
Write the representative of $P_s$ from Section~\ref{sec:flags}
as $c_s\alpha_s$ for a primitive integral row $\alpha_s$. Then
$v(c_s)=\delta_v$ for a short direction and zero for a long one.
A determinant gives the true flag depth
\[
                 c(s)=u_s+\delta_v-v(c_s)-d_Z.
\]
For positive depth any unimodular completion gives an integral chart.
At depth zero we may add the first row to the complementary row
if needed to make the first coordinate a unit. By
Lemma~\ref{lem:jet} we may use $K=1+v_p(e_{\rm loc})$, where the
local field of ramification index $e_{\rm loc}$ need only contain
the mark coordinates.

After allowing the fixed loss $K\Delta$ in \eqref{eq:localunif}
and transferring $d_Z$ from the height, the available amount is
\begin{equation}\label{eq:surplus}
          d_Z+g_i c(s)+\min(\Delta c(s)/x,K\Delta).
\end{equation}
For one choice of $s$ we claim that it is at least
$\sum_s g_{i(s)}u_s-\epsilon_p$, where $\epsilon_p=0$ except
possibly for $p=2$ and $x>2$, when $\epsilon_2=g_0$ suffices.
There is nothing to prove when the contacts all vanish.
Write $a=\Delta/x$. With the stated rationals,
$a^2-g_0g_1>.000825$ for $x=2$ and is negative for $x=7/2,5$.

\begin{itemize}
\item At $\nu$ the directions are distinct, and at most one
$u_s$ is positive.
\item At two there can be one short and one long positive contact
$u,v$, with $\min(u,v)\le1$. Keeping the larger and losing at most
$g_0$ proves the weaker assertion. For $x=2$, $a^2\ge g_0g_1$
and $\Delta\ge g_0$. If $u\ge v$ the short direction pays for
$g_1v$ from the last term of \eqref{eq:surplus}. If $v>u$ and
$av\ge g_0u$, the long direction pays for $g_0u$. In the remaining
case $u\le1$ and $g_1v<g_0g_1u/a\le au$, so the short direction
suffices.
\item At three all positive contacts have the same type. Let the
largest be $u$. The others are at most $\min(u,1/2)$. For short
directions $d_Z\ge\min(u,1/2)$, and
$d_Z+g_0(u-d_Z)$ pays for all three since $3g_0\le1$.
For long directions $d_Z=0$, $c(s)=u+1/2$ and $a\ge g_1/2$.
Then
\[
 g_1/2+\min(a(u+1/2),K\Delta)\ge2g_1\min(u,1/2).
\]
This follows on splitting at $u=1/2$, using $\Delta\ge g_1$.
\end{itemize}

Despite the choice of just one flag the resulting lower bound can
be added by direction. Put $Q_s=D(s)$ for A54 and B36 and $Q_s=N(s)$
for C108 and C72. Since $F(s)=\pm YQ_s$, the Gauss norm gives
\begin{equation}\label{eq:contactsum}
              \sum_Z u_s=v(Y)+v(Q_s)-f_v .
\end{equation}
The absolute norms of $Q_s$ are supported on $2,3,\nu$, and all
complex absolute values for the row coincide. Write $q_*=\log|Q_s|$.
The term from $Q_s$ is therefore $\sigma q_*$ after summation over
bad places. For $f_v$ the height already pays one copy, leaving
$(\sigma-1)f_v$ to bound.

At $Z=0$ one has $F(0)=CN(0)$. Choose a second point $Z_*$ by
$T=1,\,i,\,1,\,i$ for A54, C108, B36 and C72, respectively.
Here $F(Z_*)=\pm A D(Z_*)$ or $\pm B D(Z_*)$, and $D(Z_*)\ne0$.
By coprimality, $f_v\le v(N(0))+v(D(Z_*))$. The sum with local
weights of this upper bound times $\log p$ is at most
$V=\log |N(0)D(Z_*)|$, by the product formula. The evaluations
have constant complex modulus over the embeddings. These
specializations are used only to estimate coefficients.

\subsection{Fields of definition and the final constants}

For $\nu=5$ the field of $u$ has relative degree at most six.
For B36 adjoin $i$ and a quadratic root, for C72 solve two
quadratics using $u=y-4/y$, $y=T^{-1}-T$. Adjoin $\zeta$ and take
a cube root. The adjunction of $\zeta$ is unramified at two and
that of $i$ is unramified at three. After adjoining $\zeta$ the
last degree is one or three. Thus $K$ is at most $5,3,2$ at
$2,3,5$, respectively.

For $\nu=7$ begin with $\sqrt{-7},\zeta$, unramified at two and
with ramification index at most two at three and seven. The relative
degree of $W$ is at most nine. Then take a sixth root for A54,
and solve a quadratic before taking a sixth root for C108. At two
the sum over all nine $W$ of the two-orders of their relative
ramification indices is at most $24$. Indeed an order of three
requires an octic factor, leaving a linear factor. Otherwise every
order is at most two. At seven the corresponding sum is at most
seven by the same argument.

At three, each relative index for $W$ has three-order at most one.
Reduce $CN_9-bD_9$ after removing its content. If $v(C)<3$ the
reduction is a multiple of $f^3$ with multiplicities $3,6$.
If $v(C)>3$ it is a multiple of $Wr^7$ with multiplicities $1,7,1$
including infinity. Indeed $f$ modulo three has a simple root at
$1$ and a double root at $\eta$, and $Wr$ is prime to it. For
$v(C)=3$ we get $f^3-\lambda Wr^7$ up to a unit, with
$\lambda\ne0$. Its derivative is a multiple of $r^6(r+7Wr')$,
whose last factor is linear and nonconstant. Thus all roots have
multiplicity at most two. One may split the residue roots by an
unramified extension and separate the clusters by Hensel lifting.
No cluster has degree nine. This proves the assertion.

Consequently at $2,3,\nu$ the averages $\bar K_p$ over the marks
are bounded by
\[
\begin{array}{c|ccc}
 &2&3&\nu\\ \hline
 \mathrm{A54}&5-1/3&3&2-2/9\\
 \mathrm{C108}&6-1/3&3&2-2/9\\
 \mathrm{B36},\mathrm{C72}&5&3&2 .
\end{array}
\]
Here each $W$ contributes equally many marks. Only the small
fields were used in bounding $K$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gen}]
Use the coefficient norm estimate in Section~\ref{sec:fibre}, with
$\sqrt{1+|Z|^2}\le\sqrt2\max(1,|Z|)$. Put
\begin{align*}
 U_*&=dS_1+\log\max(\|N\|_2,\|D\|_2,\|N-D\|_2),\\
 B_*&=d\left(\Delta\sum_{p\mid6\nu}\bar K_p\log p
                                     +\epsilon_2\log2\right),\\
 C_*&=U_*+d\Phi_m+B_*-\sigma q_*+(\sigma-1)V .
\end{align*}
Thus the total height is at most $H+U_*$ less the sum of the
$f_v+\sum_Zd_Z$ with finite weights. Adding \eqref{eq:global}
and using \eqref{eq:contactsum} gives
\[
               \sigma\log Y\le H+C_*+\Delta L\log R .
\]
Of the two measured terms in each pair of maps at least one
is $\ge M/2$. For that row
\[
 H\le\frac{C_*+\sigma\log 2}{\sigma-1}
                   +\frac{\Delta L}{\sigma-1}\log R.
\]
We give upper bounds for both coefficients. The first is divided by
$\log2$ for the table.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
 & $C_*$ less than & constant in bits & power of $R$\\
\midrule
A54&193.772&7713&397\\
C108&433.766&6700&309\\
B36&127.413&5100&242\\
C72&275.398&4250&190\\
\bottomrule
\end{tabular}
\end{center}
The last two columns are strict upper bounds calculated before
rounding $C_*$, using \file{general/endpoints.py}. The separate
check in \file{uniform.py} keeps the original integration endpoints.
Taking the maxima and
applying the initial reduction proves the theorem.
\end{proof}

\begin{cor}\label{cor:coefficients}
With the same assumptions let $A_0x^i+B_0y^j=C_0z^k$ have nonzero
integral coefficients and bases with $\gcd(x,y,z)=1$, for a
hyperbolic triple of exponents. Put $L_0=\lcm(|A_0|,|B_0|,|C_0|)$
and $R_0=\prod_{p\mid A_0 B_0 C_0,\ p\ge5}p$. Then
\[
          \max(|A_0 x^i|,|B_0 y^j|,|C_0 z^k|)
                      < 2^{7713} L_0 R_0^{397}.
\]
\end{cor}
\begin{proof}
At each prime at least one base is a unit, so the gcd of the terms
divides $L_0$. Remove it and take absolute values. Outside $6R_0$
the positive orders are unchanged and are at least the corresponding
exponents. Apply Theorem~\ref{thm:gen}.
\end{proof}

\subsection{An inequality for denominators on Mordell curves}\label{sec:mordell}

Consider the denominators $Z$ in \eqref{eq:modelM}. We want to
measure the primes occurring just once in $Z$. For each such
prime outside $6D$, the order in $DZ^6$ is exactly six.
Theorem~\ref{thm:gen} would charge for an exceptional prime of
order one. We use the order six, and we ask for a bound on the
third term itself in addition to a bound on the largest term.

\begin{prop}\label{prop:sixloss}
Assume $\G$ and the numerical checks below. Let $\Prim(A,B,C)$
hold and let $R,U$ be positive integers. Outside $6R$ assume
that the positive orders of $A,B,C$ are at least $2,3,6$,
respectively. Outside $6RU$ require the positive orders of $C$
to be at least twelve. Then
\[
        M=\max(A,B,C)<2^{2230}R^{106}U^{25},\qquad
        C<2^{2230}R^{105}U^{45/2}.
\]
\end{prop}

\begin{proof}
Use $j=b/C$ as in the first part of this appendix. Use B60
of \eqref{eq:jten} for $B$ and C108 for $C$. Their nonrationality
arguments apply to every rational $j\ne0,1$. The two rows now
have the same profile $m(1.5,3.5,5)$, with
$\Delta=10/31$ and $\Phi_m<-.29457$. Use the following rational
data in \eqref{eq:localunif}. The weights are given at depth $x$,
and the final two columns are the coefficients $3(g_0+g_1)$ and
the upper bound for $C_*$.
\begin{center}
\small
\begin{tabular}{@{}lcccrr@{}}
\toprule
Map & $x$ & $(xw_0,xw_1)$ & $(g_0,g_1)$ & Slope & $C_*$\\
\midrule
B60 & 3 & $(1.205,.793)$ & $(.269199,.117141)$ & $\beta=1.15902$ & 205.1\\
C108 & 6 & $(2.521,1.835)$ & $(.30038,.12996)$ & $\gamma=1.29102$ & 448.6\\
\bottomrule
\end{tabular}
\end{center}
At a good prime in $R$ the losses at order one in $A,B,C$, respectively, in units
of $\Delta$, are
\[
  \mathrm{B60}:\ (30,40,52),\qquad
  \mathrm{C108}:\ (54,72,93).
\]
Indeed for B60 the partitions are $2^{30}$, $1^6 3^{18}$ and
$6^2 8^6$. For C108 the threshold used on the six flags is now
twelve, giving $12(1-1/12)+2\cdot5+12\cdot6=93$.

At a good prime of $U$ outside $R$, write $n=v_p(C)>0$.
For B60 the worst loss is $6(8-6)\Delta=12\Delta$. For C108
at $n=6$ each measured flag has depth three. Use the first row
of weights, giving $\beta n$ altogether, and charge
$12(7-6)\Delta$ on the other poles. The loss from $\gamma n$
is therefore
\[
                   L=12\Delta+6(\gamma-\beta).
\]
For $7\le n<12$ use the second row. Only the flags can lose,
at most $12(1-n/12)\Delta\le5\Delta<L$. All losses vanish
for $n\ge12$. When $n=0$ the assumptions on $A,B$ suffice for
both comparisons.

At the bad primes use \eqref{eq:surplus}. For C108 keep the
field bounds already proved. With $a=\Delta/x$ the estimate
$a\ge g_1/2$ at three now needs a correction. On a long direction
charge an extra $\epsilon_3=(g_1/2-a)_+$ per mark. In fact
\[
  g_1/2+\min\{a(u+1/2),K\Delta\}+\epsilon_3
                     \ge 2g_1\min(u,1/2).
\]
At $u=1/2$ this follows from the choice of $\epsilon_3$ and
$\Delta\ge g_1$. Use concavity on $[0,1/2]$ and monotonicity
above it. This correction is zero for B60. At two take
$\epsilon_2=g_0$ for both rows.

For B60 the only bad places are two and three. Adjoin a root of
the degree-ten equation for $x$ in Section~\ref{sec:maps}, then
$\sqrt{-2}$ and $\zeta$, and finally the sixth root defining the
mark. The respective bounds on $K$ are $6,4$. Indeed the first
degree contributes at most $3,2$ to $v_p(e_{\rm loc})$.
The quadratic adjunctions add at most one at two and zero at
three. The field before the last step contains the sixth roots of
unity. For $N,D$ the numerator and denominator of \eqref{eq:jten}
we have
\[
  |N(0)|=81^3,\quad |D(1)|=2^{30},\quad N(1)=D(0)=0 .
\]
Thus $q_*=30\log2$ and $V=12\log3+30\log2$. The sum of the
coefficient norms of $N,D$ is bounded by
$2(2\cdot81+2\cdot3560)^3+4\cdot18^8$ by the triangle inequality.
Use this in $U_*$. These data give the last column of the table
from the formula for $C_*$, including the extra $d\epsilon_3\log3$.

Writing $H=\log M$, we have proved
\begin{align}
 \beta\log B&<H+205.1+52\Delta\log R+12\Delta\log U,\label{eq:mdb}\\
 \gamma\log C&<H+448.6+93\Delta\log R+L\log U.\label{eq:mdc}
\end{align}
If $C\ge M/2$, the second inequality bounds $H/\log2$ by a
linear expression in $1,\log_2 R,\log_2 U$ with coefficients below
$(2229,103.09,16.03)$. Otherwise $B\ge M/2$ and the first gives
coefficients below $(1869,105.49,24.35)$. Insert the unrounded
bound from this last case into \eqref{eq:mdc} to get coefficients
below $(1949,104.95,22.47)$ for $\log_2 C$. For example the last
coefficient is
\[
                  \frac{12\Delta/(\beta-1)+L}{\gamma}.
\]
All three comparisons, including the rational lower endpoints in
the table, are checked in \file{general/mordell.py}.
\end{proof}

\begin{cor}\label{cor:denom}
Assume $\G$ and the numerical estimates of
Proposition~\ref{prop:sixloss}. In \eqref{eq:modelM} set
\[
         R=\prod_{\substack{p\mid D\\p\nmid6Z}}p,\qquad
         U=\prod_{\substack{p\parallel Z\\p\ge5}}p .
\]
Then
\[
              Z^4<2^{1500} R^{70}U^{15}.
\]
For fixed $D$ there are only finitely many points with bounded $U$.
In particular, if $Z=z^k>1$ for integers $z\ge2,\ k\ge2$, then
\begin{equation}\label{eq:reynolds}
         k<375+\tfrac{35}{2}\log_2\rad(|D|).
\end{equation}
\end{cor}
\begin{proof}
If either numerator vanishes, $Z=1$ and there are only finitely
many such points. Otherwise $g=\gcd(Y^2,|X|^3)$ divides $|D|$
since $(X,Z)=1$. Set
\[
           (A,B,C)=\frac1g(Y^2,|X|^3,|D|Z^6).
\]
These numbers satisfy $\Prim(A,B,C)$. At a prime outside $6R$
dividing $D$ we have $p\mid Z$ and $p\nmid X$, so $p\nmid g$.
Thus all hypotheses on the orders hold. Use $Z^6\le C$ and
raise the bound on $C$ to the power $2/3$. The bound on $M$
also bounds $X,Y$ for bounded $U$. Finally $U=1$ for a perfect
power and $2^k\le Z$.
\end{proof}

This gives an explicit conditional bound in
\cite[Conjecture~1.6]{Rey} for arbitrary integral $D\ne0$,
including when the curve has integral points. In the broader
setting of Weierstrass equations, K\"uhn and M\"uller
\cite[Theorem~1.1 and Corollary~1.4]{KM} deduce finiteness for
powerful denominators from uniform $abc$, with an arbitrarily
small exponent for the powerful part in terms of the complementary
part and a constant depending on the curve and the exponent.
Here the dependence on the coefficient is explicit. The proof above is independent of those finiteness results.

\subsection{All denominators on one curve}\label{sec:minus2}

The bound for $M$ is small enough to give an exact result on
$E_{-2}$. Buck studies perfect powers in this same sequence in
\cite[Chapters~6--7, in particular Theorem~7.2.2]{Buck}.
Theorem~1.4 of \cite{Rey} concerns sequences whose first
denominator exceeds one. Our first denominator is one.

\begin{cor}\label{cor:minus2}
Assume $\G$ and the numerical estimates of
Proposition~\ref{prop:sixloss}. For every affine rational point on
$y^2=x^3-2$ other than $(3,\pm5)$ there is a prime $p\ge5$ with
$p\parallel Z$. In particular no nontrivial denominator in the
sequence generated by $(3,5)$ is powerful.
\end{cor}

\begin{proof}
Write $P=(3,5)$. We include the descent showing that every point
is a multiple of $P$. The two coordinates are nonzero and
$x>\sqrt[3]2$, so $X>Z^2$. The integer $X$ is odd by reduction
modulo four. Also $3\nmid Y$, since otherwise $3\nmid Z$ and
$X^3\equiv2\bmod9$. The duplication formula gives
\[
             x(2Q)=\frac{X(X^3+16Z^6)}{4Z^2Y^2}
\]
for $Q=(X/Z^2,Y/Z^3)$. This is in lowest terms. Indeed a common
prime cannot divide $Z$ or $X$, and a prime dividing both
$Y$ and $X^3+16Z^6$ divides $18$. Two is excluded by the odd
numerator and three by $3\nmid Y$. Thus
\[
 X(Q)^4\le X(2Q)\le 9X(Q)^4.
\]
Put $h_*(Q)=\lim_{r\to\infty}4^{-r}\log X(2^r Q)$. This is the
canonical height normalized by the $x$-coordinate and satisfies
$h_*(nQ)=n^2h_*(Q)$ \cite[Chapter~VIII, \S9]{Silverman}.
Summing the geometric series gives
\[
       \log X(Q)\le h_*(Q)\le\log X(Q)+\tfrac13\log9.
\]
In particular there is no nonidentity torsion.

Let $\theta=\sqrt[3]2$ and $K=\Q(\theta)$. The map to
$K^\times/K^{\times2}$ given by $Q\mapsto x(Q)-\theta$ and
$O\mapsto1$ has kernel $2E_{-2}(\Q)$. Indeed the product for the
three intersections with any nonvertical rational line is a
square, by evaluating the intersection polynomial at $\theta$.
Vertical lines give the same square class twice. Conversely, if
$x-\theta$ is a square, take the three conjugates $r_i$ of its
square root, with product $-y$, and write $s=\sum r_i$,
$t=\sum_{i<j}r_ir_j$. Both are rational. The identity
\[
          (x+w)^3-2-(-y-sw)^2=w(w-t)^2
\]
exhibits a rational half of $Q$.

The Minkowski bound for $K$ is at most
$(4/\pi)(6/27)\sqrt{108}<3$. The unique prime above two is
generated by $\theta$, so the class number is one. The norm of
$X-\theta Z^2$ is $Y^2$. At a prime dividing this element, $Z$
is a unit and the reduction of $\theta$ is prescribed. This gives
just one prime of residue degree one over each underlying prime:
away from two and three this follows since the index of
$\Z[\theta]$ has no such divisor, and at two and three use
Eisenstein for $\theta$ and $\theta+1$, respectively.
Thus the principal ideal is a square. The square class of
$x-\theta$ is represented by a unit of positive norm. There
are at most two such classes by the unit theorem, since the
signature is $(1,1)$ and $-1$ has negative norm.
By Mordell--Weil the group is cyclic. If $P=nQ$ with $|n|\ge2$
we would have $4\log2\le h_*(P)\le(5/3)\log3$, which is false.
This proves the generator assertion.

If $U=1$ in Corollary~\ref{cor:denom}, then $R=1$ too.
The common divisor $g$ is one since $X$ is odd. For $Q=nP$
we obtain from the bound on $M$
\[
 n^2\log3\le h_*(Q)<\tfrac13(2230\log2+\log9).
\]
Consequently $|n|\le21$. The table gives one prime of order one in $Z(nP)$
for each $n=2,\ldots,21$, from left to right.
\[
 \begin{array}{c|rrrrrrrrrr}
 n=2,\ldots,11&5&19&5&29&5&769&5&19&29&263\\
 n=12,\ldots,21&5&229&5&19&5&101&5&13&29&19
 \end{array}
\]
To check the list, start with
$2P=(129/100,-383/1000)$. Use slope $s=(y-5)/(x-3)$ for
addition of $P$, giving $x'=s^2-x-3$, $y'=s(3-x')-5$.
Reduce each fraction and test that the square root of the
denominator of $x$ is divisible by the indicated prime and not
by its square. See \file{general/minus_two.py}. Negation preserves
the denominator. The two points $\pm P$ have $Z=1$.
\end{proof}

\subsection{A primitive divisor of multiplicity one}\label{sec:primitive}

A prime dividing $Z_n$ is \emph{primitive} at $n$ if it divides
no $Z_j$ with $0<j<n$. Silverman's primitive divisor theorem
\cite[Lemma~9]{Wie} gives a primitive divisor for all sufficiently
large $n$. We ask that it occur to order one as well. The quantifier
differs from Corollary~\ref{cor:escape}. Here every sufficiently
large index is prescribed, and we must avoid all earlier primes at
that index. For the use of simple primitive divisors in counting
non-Wieferich primes over number fields, see Bhakta
\cite[Lemma~5.0.2 and proof of Theorem~1.0.4]{Bhakta}.

\begin{theorem}\label{thm:primitive}
Assume $\G$, the comparison \eqref{eq:mdc} with its stated numerical
estimates, and the numerical checks below. Let $D\ne0$ be an integer
and let $P$ be a rational point of infinite order on $E_D$.
For $n\ge1$ put
\[
 W_n=\prod_{\substack{p\nmid6D,\ p\parallel Z_n\\
               p\nmid Z_j\ (1\le j<n)}}p .
\]
With $2\widehat h(P)=\lim_{j\to\infty}4^{-j}h(x(2^jP))$, where
$h$ is the logarithmic height on $\PP^1$, we have
\[
        \liminf_{n\to\infty}\frac{\log W_n}{n^2\widehat h(P)}
                      >\frac1{10}.
\]
In particular for every sufficiently large $n$ there is a good
prime at which $P$ has order exactly $n$ modulo $p$ and order $pn$
modulo $p^2$.
\end{theorem}

\begin{proof}
Put $t_n=n^2\widehat h(P)$. We use two standard facts
\cite[Lemma~8]{Wie}, \cite[Section~4, especially (4.1)]{BV},
\[
       \log Z_n=t_n+o(t_n),\qquad
       \gcd(Z_i,Z_j)=Z_{\gcd(i,j)} .
\]
The first uses Siegel's theorem. For the second, at each prime and
each positive depth the indices with at least that depth form the
multiples of a single integer, by the formal group argument in
Section~\ref{sec:orbits}. These facts apply to the displayed integral
model. In particular no effective starting index is claimed here.
Also
\[
 H_n=\log\max(Y_n^2,|X_n|^3,|D|Z_n^6)=6t_n+O_D(1),
\]
by the bounded difference between the $x$-height and twice the
canonical height. In this proof all constants may depend on $D,P$.

\smallhead{Old primes.}
Let $L_n$ be the least common multiple of the $Z_{n/q}$ for primes
$q\mid n$, with $L_1=1$. Every old prime in $Z_n$ divides $L_n$,
by the gcd identity. Inclusion and exclusion applied to the orders
of each prime gives, with the M\"obius function $\mu$,
\begin{equation}\label{eq:old}
 \log L_n=-\sum_{\substack{d\mid n\\d>1}}\mu(d)\log Z_{n/d}
   =\left(1-\prod_{q\mid n}(1-q^{-2})+o(1)\right)t_n ,
\end{equation}
where $q$ in the product is prime. The error divided by $t_n$
tends to zero even as the set of prime divisors changes. For each fixed
$d$ it tends to zero, and the summands are bounded by a common
constant times $d^{-2}$. In particular the old part costs at most
$1-6/\pi^2+o(1)$ in units of $t_n$, and at most $1-8/\pi^2+o(1)$
if $n$ is odd.

\smallhead{Simple primes in a denominator.}
Put $U_n=\prod_{p\parallel Z_n,\,p\nmid6D}p$.
Use \eqref{eq:mdc} on the triple of Corollary~\ref{cor:denom}.
Removing $g$ changes the logarithms by $O_D(1)$. The primes in
$R$ and the primes removed from $U$ here divide $D$. Thus
\[
 \log U_n\ge (u-o(1))t_n,\qquad
 u=\frac{6(\gamma-1)}{12\Delta+6(\gamma-\beta)}>.37 ,
 \qquad \Delta=10/31 .
\]
For odd $n$, $\log W_n\ge\log U_n-\log L_n$ suffices. For even $n$
the estimate for $\log L_n$ can exceed this lower bound for
$\log U_n$. The loss comes in large part from $Z_{n/2}$.
We remove that part before applying a spectral comparison.

\smallhead{Simple primes in a numerator.}
For $n=2m$ the duplication formula gives at primes $p\nmid6D$
\[
        v_p(Z_{2m})=v_p(Z_m)+v_p(Y_m).
\]
Indeed $x(2Q)=X(X^3-8DZ^6)/(4Z^2Y^2)$ has no cancellation there.
At a prime dividing $Y$, the two numerator factors are units since
$X^3\equiv-DZ^6$ and $-9DZ^6$ is a unit. At a prime dividing $Z$,
$X$ is a unit. In particular the product
$V_m=\prod_{p\parallel Y_m,\,p\nmid6D}p$ divides $U_{2m}$ and
is coprime to $Z_m$. For all sufficiently large $m$ one has
$V_m>1$, since $U_{2m}\mid Z_m V_m$ and $4u>1$.

To bound $V_m$ from below, abbreviate the coordinates of $mP$ to
$X,Y,Z$ and take $j=-X^3/(DZ^6)$. Consider the map of degree eighteen
\begin{equation}\label{eq:cyclic}
  T=w^6,\qquad r=\frac{T+\zeta}{T+\zeta^2},\qquad
  j=\frac{r^3}{r^3-1},\qquad
  F(w)=Y^2(T+\zeta)^3-X^3(T+\zeta^2)^3 .
\end{equation}
The marks are $P_w$ as in Section~\ref{sec:flags}. A rational mark
would give $w,r\in\Q(\zeta)$ and $r^3=X^3/Y^2$. A rational number
which is a cube in a quadratic field is a rational cube, since a
cubic without a rational root is irreducible. This would make $|Y|$
a cube, contrary to $V_m>1$. We may therefore use all eighteen
marks for all sufficiently large $m$.

The fibres at zero and one each have six points of index three.
The poles have indices six at zero and infinity, with six simple
poles at $w^6=1$, since
\[
        (T+\zeta)^3-(T+\zeta^2)^3=3(\zeta-\zeta^2)T(T-1).
\]
These statements hold in every characteristic outside two and
three. Use $m(2,3.5,5)$ with $\Delta'=15/71$ and depth $x=6$.
For short and long directions respectively take
\[
  (xw_0,xw_1)=(2.346,1.651),\qquad
  (g_0,g_1)=(.29223,.11053),\qquad \eta=3(g_0+g_1)=1.20828 .
\]
Here $m(l,h,r)$ denotes the profile, independently of the point
index. The $g_i$ are rounded down as in \eqref{eq:localunif}.
At a prime $p\nmid6D$ dividing $Z$ the six simple poles give at least
$\eta v_p(Z^6)$, and the two axes cost nothing. At a prime dividing
$X$ the order is at least three. At a prime dividing $Y$ the order
of $j-1$ is $2v_p(Y)$. Thus the only loss occurs for $p\parallel Y$,
at most $\Delta'$ for each of the six triple points.

For clarity, the bad primes cost $O_D(1)$ even if $v_p(Z)$ is
unbounded. For each root choose the largest contact with the six
directions as in \eqref{eq:contactsum}. The other contacts are
bounded by the pairwise distances of the directions. The actual
depth differs from this contact by $O(1)$, since $d_w$ is bounded
by the order of the determinant of the marking matrix. The local
field of a mark has degree at most $36$, so \eqref{eq:localunif}
pays the weighted contact up to $O(1)$ by Lemma~\ref{lem:jet}.
For $s^6=1$ we have $F(s)=-DZ^6$. The coefficient content of
$F$ is bounded in order by
$v_p(3(\zeta-\zeta^2))+v_p(D)$, by the leading coefficient and
the coefficient of $T^2$ and the bound on $g$.
Thus \eqref{eq:contactsum} gives the full measured order up to
a bounded error. The height sum is at most $H_m+O(1)$ by
Section~\ref{sec:fibre}. We obtain
\begin{equation}\label{eq:measureY}
 \eta\log(|D|Z_m^6)\le H_m+6\Delta'\log V_m+O_D(1),\qquad
 \log V_m\ge(v-o(1))t_m,\quad v=\frac{\eta-1}{\Delta'}>.98 .
\end{equation}

Since $Z_m\mid L_{2m}$ and $(V_m,Z_m)=1$, the old primes of
$V_m$ have product dividing $L_{2m}/Z_m$. Consequently
\[
       \log W_{2m}\ge \log V_m-\log L_{2m}+\log Z_m .
\]
This gives, for odd and even indices respectively, lower limits at least
\[
       u-1+8/\pi^2>.18,\qquad
       v/4-3/4+6/\pi^2>.103 .
\]
The strict numerical tests use the unrounded fractions for $u,v$
and $\pi<22/7$. See \file{general/primitive.py}.
The final assertion about orders follows as in
Corollary~\ref{cor:escape}, since the order modulo $p$ is $n$ and
$nP$ is nonzero modulo $p^2$.
\end{proof}

\smallhead{Comparison with $abc$.}
Theorem~\ref{thm:primitive} uses two fixed spectral estimates,
independently of the twelve-full search. Under $abc$ over $\Q$, the proof of
\cite[Theorem~6.2, second assertion]{PMCM} gives the stronger
estimate $\log W_n=(\prod_{q\mid n}(1-q^{-2})+o(1))t_n$
by separating primes of exact reduction order and accounting
for repeated prime factors. Here $q$ runs over primes.
For Mordell curves the corresponding lower bound follows
directly. After division by $g$ the radical of the triple is at most
\[
        O_D(1)\,|X_nY_n|\sqrt{U_n Z_n}.
\]
Here $\log|X_nY_n|\le5t_n+O_D(1)$. Applying $abc$ for each fixed
$\varepsilon>0$ and then letting $\varepsilon$ tend to zero gives
$\log U_n=t_n+o(t_n)$. Thus $\log W_n\ge\log U_n-\log L_n$
and \eqref{eq:old} give a lower limit of at least $6/\pi^2$.
With the fixed estimates used here, measuring $Y_m$ at the half
index in \eqref{eq:cyclic} gives a positive lower bound even when
the direct subtraction loses too much.

\section{The extra comparison for arbitrary eight-full values}\label{sec:four}

Only the eight-full bound in Theorem~\ref{thm:heights} in its
full generality needs this appendix. For $N=\pm c^q$ with $q=8,10$
the parity obstruction in Lemma~\ref{lem:irr} suffices, and for
$q=9$ we use Lemma~\ref{lem:six}. Thus the height bound needed by
the classification is independent of the calculation below.

\begin{lemma}\label{lem:four27}
Assume $\G$ and the finite check below. There is no primitive
relation $U+V=W$ of nonzero integers with $27\mid UVW$ and every
positive order in $UVW$ at $p\ge5$ at least four.
\end{lemma}
\begin{proof}
Make $U,V,W$ positive, $W$ largest, and put $H=\log W$.
The four roots $Z^4=-U/V$ give nonrational marks $P_Z^\square$
since $U\ne V$. After transfer of the extra content at two to the
left, their total height on the right is
$2\log2+2\log(\sqrt U+\sqrt V)\le H+3\log2$.
Use two layers on $[1,8/3)$, with $R=5/4$, $\Delta=1/2$ and
$\Phi<-.42175095$. The weights $2.37,1.99$ at depth four and
derivative order three give per unit depth at least
$a=.34868$, $b=.19774$ at the short and long flags, respectively.
Write $\sigma=2(a+b)=1.09284$. At depth $c$ with derivative
order at least $c-1$, scaling the weights by $c/4$ gives
\[
             gc-\tfrac12(1-c/4)_+,\qquad g=a,b.
\]
Indeed only the decrease from the reference derivative order $3c/4$
can cost anything. At zero weight and derivative order $\ge-h$ we
have $-h/2$. At two if $h\ge1$ add $1/5$ by the $Q_{22}$ term
of Lemma~\ref{lem:joint} on $1\le z<4/3$ with $d=t=0$ and
$e=-h$. Its improvement over the isolated sum there is one
before integration.

At an odd prime with $v(UV)=n>0$, a positive-order axis gives
depth $n/4$ before changing flags and logarithmic order at least
$-1$. Use four zero weights. For $v(W)=n>0$ each flag has depth
$n$ and derivative order at least $n-1$ by good reduction.
All-unit cases have integral derivative. Thus for odd $p$ the
shortfall from $\sigma v(W)$ is at most $(4-n)_+/2$ when
$n=v(UVW)>0$, and zero otherwise.

At two, set $n=v(UVW)>0$ and use $v(\partial i)\ge-1$.
For $v(UV)=n$ use the axis $z=Z^{\pm1}$ of order $n/4$.
Its logarithmic order is at least $-3$. Write the slope as
$\pm i(1+2z/(1-z))$. The derivative order is at least
$\min(-1,n/4-2)$, so the shortfall is at most
$4(\max(1,2-n/4)/2-1/5)$.
For $v(W)=n$ set $T=Z^2$ and $j=-U/V$. We have
$(T-1)(T+1)=j-1$ and $v(\partial Z)\ge-2$.
\begin{enumerate}
\item At $n=1$, $v(T-1)=1/2$ and $v(1-Z)=1/4$.
The slope $-i+2i/(1-Z)$ has derivative order at least $-3/2$.
Including content gives shortfall at most
$\sigma+4(3/4-1/5-1/4)$.
\item At $n=2$ the equation for $(T-1)/2$ has simple reduction.
Hence $T$ is unramified, $v(\partial Z)\ge-1$ and the extra
content is $1/2$ per mark. The slope derivative order is at least
$-1$, so the shortfall is at most $2\sigma$.
\item At $n=3$ write $T=\pm T_0$ with $v(T_0-1)=2$.
The same simple-root argument twice gives an unramified square
root $R_0$ of $T_0$, $v(1\pm R_0)=1$. For $Z=\pm R_0$
content is one and the slope is $i$ times an unramified unit.
For $Z=iR$ with $R=\pm R_0$ content is $1/2$ and
\[
           \frac{i-R}{1-iR}=\frac{i(1-R^2)-2R}{1+R^2}
\]
has integral derivative since the coefficient of $i$ has order one.
The combined shortfall is at most $3\sigma-2$.
\item At $n\ge4$ write $Z=s(1+u)$ at the four directions.
Successive square roots give $v(u)=n-2$ and
$j-1=4u(1+3u/2+u^2+u^3/4)$ gives $v(\ell u)\ge-1$.
As in the L24 calculation, the short and long depths are
$n-3,n-2$ with derivative orders at least these depths minus one.
Their contents are $1,1/2$, respectively. The shortfall is at most
$2(3a+2b)-3+(7-n)_+/4+(6-n)_+/4$.
\end{enumerate}
In each case the shortfall is at most $6/5+(4-n)_+/2$.
Thus for $\alpha=\min(4,v_2(UVW))$, $\beta=\min(4,v_3(UVW))$,
\[
 (\sigma-1)H\le3\log2+4\Phi+
     (6/5+(4-\alpha)/2)\log2+(4-\beta)\log3/2.
\]
The following entries are the resulting strict bit bounds and
the numbers of pairs tested.
\begin{center}
\small
\begin{tabular}{@{}crrrr@{}}
\toprule
 & $\alpha=1$ & $\alpha=2$ & $\alpha=3$ & $\alpha=4$\\
\midrule
$\beta=3$ & $44,\ 1\,821\,702$ & $39,\ 241\,762$ & $33,\ 21\,036$ & $28,\ 15\,355$\\
$\beta=4$ & $36,\ 271\,937$ & $30,\ 23\,359$ & $25,\ 2\,719$ & $20,\ 1\,429$\\
\bottomrule
\end{tabular}
\end{center}
For a cutoff $L=2^h$ let $D$ consist of the fourth-full integers
prime to six below $L$, including one. Generate them by increasing
primes $p\le\sqrt[4]{L}$, using every exponent at least four.
A separate check uses $r^4s^5t^6u^7$ with $s,t,u$ squarefree and
pairwise coprime, determined by the orders modulo four.
There are $1611$ entries for $h=44$.
Let $F,G$ be the sets of powers of two and three, respectively,
of the prescribed orders, allowing all larger orders when capped
at four. Truncate all products below $L$. The only placements up
to permutation are $(FD,GD,D)$ and $(FGD,D,D)$.
Take every pair $x,y$ in the first two sets of each placement.
Reject unless $\gcd(x,y)=1$ and $x+y$ or $|x-y|$ belongs to $D$.
The $2\,399\,299$ pairs give no hit (\file{four27.py}).
\end{proof}

\section{Computations and formal verification}\label{sec:records}

\subsection{Which calculations are needed?}

The companion files share the prefix \file{ATG-Fermat-Hexagon-20261221}. The archive ending
in \file{-review.zip} contains the PDF, the standalone source, a reading
guide and the directory \file{checks/}, also available as \file{-checks.zip}.
Start with \file{checks/README.md}. The file \file{checks/paper.tex} is
identical to the source of this paper. The optional \file{-blocks11.zip}
contains the 416 binary files retained at eleven.
The link in~\cite{Earlier} concerns an earlier manuscript.
For the uniform count in Section~\ref{sec:ccatalog}, \file{twelve/sum12.py}
sums over $T$ and \file{twelve/sizes.py} recurses on the least prime factor.

The checks directory contains a copy of this source, the programs and their
input data, selected run records and a manifest of SHA-256 digests.
The directory names in \file{paths.json} are indexed by short names.
A file below with a prefix such as \file{audit/} is relative to the
corresponding directory. The name \file{audit} refers to a second
calculation in the same project. It carries no assertion of external
review.

Worked examples can be checked with
\file{python -B examples.py}. They cover the order-eleven gain
on L36, the first two costs and both starts in Section~\ref{sec:sharp}, and the
counts, lattice membership and witnesses in Section~\ref{sec:cubic}.

Run \file{python -B replay.py} in the checks directory to compare
the printed height tables, the input cutoffs, the saved block
counts and the ten equations. This command reads the records of
the large searches. Adding a group name runs the corresponding
programs in a temporary copy and compares their outputs. Keep
Python assertions enabled. The Python scripts use integers and
rational arithmetic for final decisions, with the fixed-width
exceptions described in the text. Some use NumPy. The other
environments used are PARI/GP and PowerShell with its C\# compiler.
Versions, commands, inclusion of the optional binary data and the
scope of each comparison are specified in the companion.

\begin{center}
\refstepcounter{table}\label{tab:run}
\textbf{Table \thetable.} Verification groups in the companion.\par\smallskip
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.21\linewidth}X@{}}
\toprule
Sections & Groups & Principal calculations\\
\midrule
\ref{sec:joint}--\ref{sec:bounds} & \file{heights} &
Affine minima, substitutions, Newton polygons, six-full
exclusion, integration and all $65$ integer cutoffs\\
\ref{sec:cubic}, eleven & \file{pre11}, \file{blocks11}, \file{full11} &
Residue classes, retained data, and the full run from a fresh
first-coefficient loop, respectively\\
\ref{sec:cubic}, twelve & \file{catalogue}, \file{pre12}, \file{full12} &
Nonzero-leading-coefficient forms, absolute values and local
counts, then two lattice searches\\
\ref{sec:proj}--\ref{sec:quint} & \file{small}, \file{even} &
The projected lists at nine, rational and quintic descents,
and two scans for eight and ten\\
\ref{sec:seven}--\ref{sec:arcs} & \file{gp}, \file{seven} &
Isogeny, conductors, a Hecke polynomial, twists, covariants,
height bounds and real-arc certificates\\
\ref{sec:mixed}--\ref{sec:assembly} & \file{heights}, \file{small} &
One pair of height comparisons, two scans and direct substitution\\
\ref{sec:general}--\ref{sec:four} & \file{heights}, \file{gp}, \file{small} &
Four maps, the bounds with exceptional primes, the denominator
applications and the extra test at $27$\\
\bottomrule
\end{tabularx}
\end{center}

For Theorem~\ref{thm:tail} use the relevant parts of \file{heights},
then \file{catalogue}, \file{pre12} and a complete recovery in
\file{full12}. The programs in \file{sample} exercise only short
prefixes of the large searches. Theorem~\ref{thm:strong} uses
the other branches as well. The group \file{project} runs the
first of the two scans in \file{even}. Appendix~\ref{sec:four}
is needed only for the arbitrary eight-full estimate. For
Theorem~\ref{thm:gen} use the four maps and their cost checks,
ending at the proof of that theorem. The denominator applications
in Sections~\ref{sec:mordell}--\ref{sec:primitive} require no
large lattice computation.

\smallhead{Numerical inequalities.}
The files \file{joint/joint.py} and \file{audit/spectral.py} perform
the integrations by distinct subdivisions. For the two cutoff
tables compare \file{eleven/limits.py} and \file{twelve/height.py}
with \file{audit/rows.py}. The last program checks the proposed
cutoffs directly. It requires the local depth and first-coefficient
estimates as input. In particular, it cannot tell whether the
chosen chart in a bad reduction argument is valid. The estimates
from the affine subdivisions are consequences of the pivot bounds
in Section~\ref{sec:joint}, whose proofs are separate from the
numerical tests. The same distinction applies to the archimedean
estimates and the arithmetic of the projection bounds.

\smallhead{Eleven.}
Use \file{audit/rational11.py} for the zero-leading-coefficient
case. For positive leading coefficients,
\file{eleven/FiberCount.cs} generates the residue table and counts
the progressions. The sweep uses \file{eleven/Shorter.cs} and
\file{steps/Steps.cs}. The program \file{eleven/verify_rows.py}
uses the retained forms to construct the final lattices. The archive
has one file for each $A=1,\ldots,416$. A record consists of
$A,B,C,D,c$ and the row number, in little-endian fields of
$2,2,4,4,8,1$ bytes. Blocks contain at most $3000$ records and never
cross a file boundary.

The separate binary archive is needed only for checking these saved
files without regenerating them. The checks of the files and of
the number of directions at three are in \file{audit/blocks.py}.
For example, the predicted total is
$29691177+3\cdot101796=29996565$.
A digest detects a change of the input blocks. It gives no evidence
for the correctness of the mathematical decision on an entry.
The passage from $2\,401\,178\,722$ forms to $30\,041\,889$
retained forms is a substantial part of the computational trust in
Corollary~\ref{cor:eleven}. Only \file{full11} begins with fresh
progressions and repeats these discards. The group \file{blocks11}
checks the retained files and their coverage in the saved ledger.
The recorded outer loop took $1223.77$ seconds with five workers.
The retained files occupy $630\,879\,669$ bytes, compressed to
$220\,487\,531$ bytes in the separate archive. The four partial
recovery logs give $454.5,190.52,4.73,1.29$ seconds. These need
not be disjoint intervals of wall time.

\smallhead{Twelve-full values.}
The files \file{prefix/check.py} and \file{catalogue/audit.py}
enumerate the required nonzero-leading-coefficient forms by
finite differences and by progressions in $K$, respectively.
The first checks the necessary prefix up to $|d|=138250$, including
both signs, and the second checks the larger stored catalogue.
In \file{twelve/}, compare \file{shells.py} and \file{cross.py}
for the $4\,043\,640$ absolute values. Compare \file{alternative.py}
with \file{search.py} for the two complete runs. Both share
parts of the arithmetic, including the catalogue and a polynomial
root routine. They agree on the counts up to the number of
lattices and on the recovered values. The two choices of basis
give different numbers of lattices needing approximation.
The line in Computation~\ref{comp:crec} records the former program.
The path search tests $4\,036\,264$ fractions on $686\,202$
lattices. The continued-fraction search uses $796\,397$ lattices
in its approximation step. The file \file{audit/count12.py}
recovers the aggregate counts up to the number of lattices by
counting the possible local rows without enumerating the vectors.
The saved path and continued-fraction runs report $347.86$ and
$871.5$ seconds respectively. Timings give orders of magnitude
for the recorded jobs. Peak memory was not recorded.

\smallhead{The other finite sets.}
For eight and ten the inputs to the bit tests can be regenerated
from the ring identities. The second scan \file{even/repeat.py}
changes the projection where available and suppresses the tests
at two and three in the modular search. The two runs share the
coordinate bounds. For nine use the boxes of \file{nine/bounded.py}
and the zero-coordinate arguments of Section~\ref{sec:nine}.
For the quintic field compare the univariate calculation
\file{quintic/univariate.py} with the Lean containment below.
For seven the proposed subdivisions and bases are input data to
the real-arc verifier. It recomputes coverage, errors and point tests.
Thus one need not reproduce the heuristics used to find the bases.
The two scans in Section~\ref{sec:mixed} use different moduli and
opposite orders of the coordinates. All signed results are compared
as triples of positive values after the signs have been restored.

\subsection{What is proved in Lean?}

The formal project in the companion has three parts.
The first supplies a conditional implication with conclusion
\file{FC.Strong}. This proposition asserts that the list is
duplicate-free and has length ten and that membership of a triple
is equivalent to realization by a primitive positive solution
with the prescribed exponent inequality. The following are the
arguments of \file{SFC5.Sieve.strong}, with names shortened by
omitting namespaces.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Argument & Mathematical content\\
\midrule
\file{CubicRows} & Seven signed statements for exponents seven
through eleven, including the two reverse statements for eight
and ten\\
\file{Tail} & The signed statement of Theorem~\ref{thm:tail}\\
\file{Mixed} & The conclusion of Proposition~\ref{prop:mixed}\\
\file{NoSquare} & The external Beal input of Section~\ref{sec:inputs}
for exponents at least three\\
\file{Spectral 1}, \file{Spectral 2} &
The larger-term inequality in \eqref{eq:fifthcost} for
$x^5-y^5=b^2,2b^2$, respectively\\
\file{Joint.Both} & Both inequalities with the directional
savings for $s^5+8t^5=b^2$\\
\file{QuinticLift} & The integral representation
\eqref{eq:quintlift}, with its two square classes\\
\bottomrule
\end{tabularx}
\end{center}

The finite statement in Computation~\ref{comp:quint} is discharged
by \file{SFC5.Sieve.finite}. This includes the soundness of the
local tests and coverage of all
$9\,643\,138+1\,826\,460=11\,469\,598$ pairs in the two
rectangles with $y\ge0$, including the lines and origin set aside
before the numerical table. The files \file{Query.lean} and \file{SieveDone.lean}
exhibit the statements and the axiom reports. In particular the
names of earlier authors on some fields of the signed statement
label propositions. The corresponding proof terms are parameters.
The optional adapter \file{OpenAIBeal.lean} requires a separate
external development.

The second part concerns individual arithmetic lemmas.
For example, \file{SFC3.finite_cover} gives, for each nonzero $d$,
a finite set of representatives covering
$a^2+b^3=dm^2$, $m>0$, $\gcd(b,m)=1$. There are further proofs on
local directions, reduction, recovery from a supplied lattice
certificate and bounds on arcs. No list of Lean certificates for
all the retained lattices is asserted. In particular the statement
about finite representatives does not certify the subsequent
loops in C\# or Python.

The third part connects the signed twelve-full statement to the
first two parts and treats the applications. Two of its inputs
deserve a more precise description.
\begin{itemize}
\item \file{SFC12.Costs12} supplies the rounded comparisons of
Section~\ref{sec:onechain} for $|N|>1$. At each scheduled threshold
$q\log2\le H-\lambda$ it gives $131304\lambda\le100000H+d$,
where $d$ is the indicated integer upper bound on $10^5d_q$.
At the last threshold it also gives $3564H\le a$ with $a$ an
upper bound on $10^5a_q$. The program \file{audit/dyadic.py}
computes these rounded costs. The kernel verifies the iterations
for all $28$ entries, the logarithmic comparisons and the passage
to both integer bounds, with the orders at two and three selected
by factorization.
\item \file{SFC12.Packets12} requires a certificate with empty
output for each of the remaining choices. These range over the
signed nonunits below the corresponding cutoff, decompositions
$N=d m^2$ with the required orders, candidate cubics taking the
value $m$ modulo two and nine, and one active direction for each
prime of $m$. The directions are indexed by residues and one
extra point. Inverses are fixed by the extended Euclidean algorithm.
A certificate supplies a basis, bounds and a chain of intervals
with rational witnesses for the roots. Lean verifies that any
actual solution selects such a branch and belongs to the output
of its certificate. The complete collection of certificates is
not supplied in Lean. In particular, neither an aggregate count
nor the output of a path search is a term of this type.
\end{itemize}

The theorem \file{SFC12.tail_of_costs} takes these two inputs
and proves \file{Tail}, including the two unit cases by a separate
argument. Substitution into the preceding table gives
\file{SFC12.strong_of_costs}. The equivalences of
Corollary~\ref{cor:mt} are proved in both directions, including
the restriction to sixth-power-free coefficients. The argument
of Corollary~\ref{cor:escape} for avoiding finite sets and obtaining
unbounded non-Wieferich primes is verified for a sequence with
the stated local order properties. The construction of these local
groups remains outside the formal proof.

In the other direction of application,
\file{SFC12.Denom.Comparisons} consists of \eqref{eq:mdb}
and \eqref{eq:mdc}. Lean proves the two integer bounds of
Proposition~\ref{prop:sixloss}, the denominator bound, and
$2^{4k}<2^{1500}\rad(|D|)^{70}$ in the setting of
\eqref{eq:reynolds}. For $D=-2$ the kernel checks all twenty
rational recursions and the indicated prime orders.
The result \file{SFC12.Denom.MinusTwo.simple} still takes the
height lower bound $3^{3n^2}\le9X^3$ and, for $2\le n\le21$,
the identification of the recursively computed denominator with
$Z^2$. The generation of the group, the canonical height argument
and Theorem~\ref{thm:primitive} are given on paper.

All three parts use Lean 4.36.0. The build records cover $54$,
$105$ and $10$ files respectively, including diagnostic scripts.
An axiom report containing only \file{propext},
\file{Classical.choice} and \file{Quot.sound} for a conditional
implication leaves its arguments to be supplied. In particular,
the spectral comparison, the geometry leading to the rounded
costs, the applications of external theorems and large searches
are outside these kernel checks.

\pdfbookmark[1]{Contributions and use of AI}{ai-disclosure}
\smallhead{Contributions and computational assistance.}
The project initiator set the research objective and directed
the investigation of arithmetic tensor geometry and uniform descent.
OpenAI Codex contributed extensively to the mathematical arguments,
programs, formal proofs, numerical checks and writing. Separate AI-assisted readings provided comments on
the research
directions and on the exposition.
Repeated computations and comparisons between programs in this
project are internal checks. The manuscript has not been independently
refereed. The external mathematical hypotheses
and the computational trust described above apply throughout.

\Needspace{10\baselineskip}
\phantomsection
\end{document}